\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools,mathrsfs}
\usepackage{booktabs,array,graphicx}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,
  bookmarksnumbered=true,pdflang={en},
  pdftitle={Rational Points and Simultaneous Covers in the Fermat Family of Signature (2,3,3n)},
  pdfauthor={Santiago Pineda Montoya}]{hyperref}
\colorlet{ink}{black}
\colorlet{sea}{black!86}
\colorlet{grayt}{black!72}
\allowdisplaybreaks[2]
\tikzset{dep/.style={every node/.style={font=\small,align=center,rounded corners=2pt,minimum height=10mm,text width=37mm,inner sep=1.5mm}},
go/.style={-{Stealth[length=1.8mm]},draw=black!70,line width=.5pt},
own/.style={draw=teal!70!black,fill=teal!3},
mainnode/.style={draw=black!75,thick,fill=black!6},
ext/.style={draw=citeblue,dashed,fill=blue!3},
ass/.style={draw=orange!80!black,fill=orange!7}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\newtheorem{mainresult}{Theorem}

\newtheorem{proposition}[theorem]{Proposition}
\begin{document}
\title[Rational points in signature \((2,3,3n)\)]{Rational Points and Simultaneous Covers in the Fermat Family of Signature \((2,3,3n)\)}
\author{Santiago Pineda Montoya}
\address{Universidad Nacional de Colombia, Medell\'in, Colombia}
\email{sapinedamo@unal.edu.co}
\date{December 18, 2026}
\begin{abstract}
We study two families of hyperelliptic curves arising in descent
at exponent \(3n\). Assuming an explicit spectral height inequality
and its single-interval constant, we reduce the determination of
all rational points for every odd \(n\ge51\), and for \(43,47\),
to exceptional fibres and finite computations. For odd \(n\ge53\) this extends to all signed
squarefree twists supported on \(6n\). For arbitrary simultaneous
signed prime indices \(p\ge53\), every nonexceptional rational
abscissa gives the full product degree, also for radicals of
power-of-two degree. Under the same spectral comparison, a simple
divisor estimate gives the full product degree for arbitrary radical
orders on an explicit range including all products of two primes
at least \(37\). This argument works directly on the curves. With the strong Fermat--Catalan
classification we determine the rational points on a simultaneous
cover of genus \(16n-15\) for every odd \(n\ge3\). A separate
number-field \(abc\) input gives uniform full-degree specialization
for systems of radical covers. Without these inputs we compute
geometric gonality, control the elementary divisors of the dyadic
logarithm matrix, bound the number of abscissas for arbitrary
quadratic twists by local logarithmic dimension,
and construct index-one failures of the Hasse principle. We also
extend the prime-index descent to six new pairs relative to the
previous list and two further individual plus curves. At indices \(13,37\)
we prove unconditionally that each minus curve has only its two
points at infinity. At \(29\) we bound the number of abscissas on
the minus curve by five and exclude the nonintegral dyadic chart
in the trace coordinate.
\end{abstract}
\maketitle
\setcounter{tocdepth}{1}
\tableofcontents

\section{Introduction}
A primitive solution of \(x^2+y^3=z^{3p}\) can impose several
square conditions on the same rational parameter. Retaining a
single square gives a hyperelliptic curve. Dropping the other
conditions loses arithmetic information, and this loss matters
even when the original equation has been solved. We ask which
points survive on individual curves, which lift to a common
cover and how the residue fields of other fibres grow.

\subsection{The curves and the arithmetic problem}
For odd \(n\ge 3\) let \(d=(n-1)/2\),
\(r_j=2\cos(2\pi j/n)\). Define the signed polynomials and the
smooth projective models of the indicated twists by
\[
 f_{n,\pm}(X)=\prod_{j=1}^d\left(X+\frac{3}{2\pm r_j}\right),
 \qquad C_{n,\pm}^{(D)}:\quad Y^2=D f_{n,\pm}(X)
 \quad(D\in\mathbb Q^\times).
\]
Drop the superscript when \(D=1\). Write \(\pi_X\) for projection
to the line. The genus \(\lfloor(n-3)/4\rfloor\) grows with \(n\).
The exceptional rational base points are
\[
 \mathcal E=\{\infty,0,-3/4,-1,-3/2,-3\}.
\]
For example the binomial formula of Section~\ref{sec:converse-fibres}
gives \(f_{23,+}(-2)=2209=47^2\). Neither point at this abscissa
can meet the lifting condition \(3+4X\in\mathbb Q^2\), since
\(3+4(-2)=-5\). We must therefore bound the abscissa directly
on each curve.

The prime-index models and finite descent originate in \cite{F1}.
In the author's earlier series, \cite[Theorem~1.4]{VI} treats
the primitive equation with exponent at least \(14\) under its
Hypothesis~1.2. A comparison at the level of curves also matters.
For \(p=4g+3\), the monic polynomials \(f,f^*\) of
\cite[Lemma~2.1 and Theorem~5.4]{VIII} obey
\[
 f_{p,-}(3U)=3^d f(U),\qquad f_{p,+}(3pT)=(3p)^d f^*(T).
\]
Indeed one factors \(3\) or \(3p\) from each linear factor.
Since \(d\) is odd, the curves of \cite{VIII} occur among the
twists \(D=3\) and \(D=3p\), respectively. The change of
abscissa alone leaves a nonsquare leading coefficient in the
untwisted equation. For \(53\le p<1024\), \(p\equiv3\bmod4\),
excluding \(163,491,547,607,827\), the earlier lists cover the
plus twist and, for \(p\equiv1\bmod3\), also the minus twist.
These special cases already belong to the earlier work.
The model \(pY^2=\Phi_p(X)\), with \(\Phi_p\) the \(p\)-th
cyclotomic polynomial, occurs in \cite[Theorem~7.1]{X}.
Here we seek the full rational locus of both signed quotients,
including twists and odd composite indices.

\subsection{Main results}
By the spectral hypothesis we mean \eqref{eq:octspec} for \(T=8/3\)
with the first-order coefficient rules of Section~\ref{sec:oct} and
\(K_+(8/3)/2<-0.421\). This isolates the part of
\cite{Hotta,OSpec} needed in the estimates.

\begin{mainresult}[Rational fibres and twists]\label{main:points}
Assume the spectral hypothesis. For either sign, odd \(n\) and
the indicated integers \(D\), one has
\[
 \begin{gathered}
 C_{n,\pm}^{(D)}(\mathbb Q)=
 \coprod_{x\in\mathcal E}\pi_X^{-1}(x)(\mathbb Q),\\
 \begin{cases}
 D=1,& n=43,47\ \text{or}\ n\ge51,\\
 D\ \text{signed squarefree},\ |D|\mid 6n,& n\ge53.
 \end{cases}
 \end{gathered}
\]
For primes \(p\ge43\) with \(p\equiv3\bmod4\), in particular,
\(C_{p,+}(\mathbb Q)=C_{p,-}(\mathbb Q)=\{\infty\}\).
\end{mainresult}
The tables in Section~\ref{sec:core} give the finite fibres.
Theorems~\ref{thm:sieved} and \ref{thm:tw} prove the two ranges
by a height estimate, an exhaustive sieve and direct square tests.
The twist proof produces an odd valuation outside a specified support.
This conclusion controls simultaneous specialization.

\begin{mainresult}[Simultaneous radicals]\label{main:degree}
Take a nonempty finite list of distinct signed odd indices
\((n_i,\sigma_i)\), \(n_i\ge3\),
constants \(D_i\in\mathbb Q^\times\) and integers \(N_i\ge2\).
Let \(Z\) be the normalized projective fibre product over \(X\)
and \(M=\prod_i N_i\). Unconditionally,
\[
 \begin{gathered}
 Z:\quad T_i^{N_i}=D_i f_{n_i,\sigma_i}(X),\qquad
 Z\ \text{geometrically integral},\qquad
 \deg(\pi_X)=M,\\
 (\forall i,\ \varphi(n_i)\ge4N_i)\quad\Longrightarrow\quad
       \operatorname{gon}_{\overline{\mathbb Q}}(Z)=M .
 \end{gathered}
\]
Under the spectral hypothesis let \(n_i=p_i\ge53\) be prime,
\(N_i=2^{h_i}\), \(h_i\ge1\). At \(x=x_1/x_2\in\mathbb Q\setminus
\mathcal E\) in lowest terms, suppose numerator and denominator
of \(D_i\) are supported on primes dividing \(6p_i x_1x_2\). Then
\[
                 \pi_X^{-1}(x)=\operatorname{Spec}L_x,\qquad
                 [L_x:\mathbb Q]=2^{\sum_i h_i}.
\]
\end{mainresult}
The geometric assertion follows by counting fixed points in
Theorem~\ref{thm:gon}. Proposition~\ref{prop:inertial} extends
the criterion to the normal quotients of any Galois cover of the
line and can certify gonality when the totient test fails. The arithmetic assertion follows by successive
local ramification in Corollary~\ref{thm:explicitind}. Theorems
\ref{thm:aacsuper} and \ref{thm:length} treat variable radical
degrees over number fields under a different input.

Let \((\mathcal H_n)\) denote the assertion that the only
integer solutions to \(L^2=w^{3n}+V^3\) with \(LVw\ne0\),
\(\gcd(w,V)=1\) and \(w\) odd have \((L,w,V)=(\pm3,1,2)\).
For \(i\in\mathbb Z\) define \(A_i,B_i\in\mathbb Z[a,b]\) by
\(A_i+B_i\sqrt3=(2+\sqrt3)^i(a+b\sqrt3)^n\).

\begin{mainresult}[A common lift]\label{main:lift}
For odd \(n\ge3\) assume \((\mathcal H_n)\). Let \(W_n\) denote
the normalized projective cover of \(\mathbb P^1_{(a:b)}\) on
which the following four forms are simultaneously squares:
\[
 y_+^2=A_0/a,\qquad z_+^2=aB_1,\qquad
 y_-^2=B_0/(nb),\qquad z_-^2=nbA_{-1}.
\]
The quotients are polynomials. Then
\[
 \begin{gathered}
 g(W_n)=16n-15,\qquad \deg(W_n\to C_{n,\pm})=16,\\
 W_n(\mathbb Q)=\{(1:0\,;\,\pm1,\pm1,\pm1,0)\},
 \qquad \#W_n(\mathbb Q)=8
 \end{gathered}
\]
in the indicated coordinate order with independent signs.
This holds unconditionally if \(\gcd(n,105)>1\). The finite
descent extends it to odd multiples of any prime in the
\(141\)-element set of Corollary~\ref{cor:transfer}.
\end{mainresult}
Theorem~\ref{thm:cv-D} proves the assertion after a conic
calculation. Section~\ref{sec:old} isolates the classical subfamilies.
For other \(n\), one may assume the ten-triple classification
of \cite{Hotta}. A different system of square conditions at \(n=7\)
gives index-one failures of the Hasse principle of genera
\(13,25,53\). Theorems~\ref{thm:cv-hasse} and
\ref{thm:cv-propagate} give infinitely many geometric isomorphism
classes in every genus from \(51\) onward.

The fourth result applies beyond these particular equations.
Normalize \(v_2(2)=1\). The criterion allows bad reduction.

\begin{mainresult}[Local abscissas on quadratic twists]\label{main:rank}
Let \(K\) be a number field with a dyadic completion and valuation
ring \(R\) at that completion. Let \(f\in K[X]\cap R[X]\)
be monic separable of degree \(d=2g+1\) or \(2g+2\), \(g\ge1\).
Let \(A\in K^\times\) and let \(\rho<g\) be the rank over \(K\) of
the Jacobian of \(Y^2=A f(X)\). Put \(F(u)=u^d f(1/u)\),
\(b=\max\{1,2-v_2(F'(0))\}\), with \(v_2(0)=+\infty\), and put
\(\epsilon=1\) if \(d\) is even and \(A\notin K^{\times2}\),
\(\epsilon=0\) otherwise. Define
\(\eta(s)=\max\{1/3,\lfloor\log_2(s+1)\rfloor-1\}\) for \(s\ge1\).
Then
\[
 \begin{gathered}
  \#\{X\in K^\times:A f(X)\in K^2,\ X\in\mathcal D\}
    \le\rho+\epsilon,\\
  \mathcal D=\begin{cases}
    \{X:v_2(X)<0\},&d=2g+1,\\
    \{X:v_2(X)<-b-\eta(\rho+1)\},&d=2g+2.
  \end{cases}
 \end{gathered}
\]
\end{mainresult}
Corollary~\ref{cor:twistedlocal} proves the assertion and permits
the replacement of \(\rho\) throughout by the dimension of a local
logarithmic span, provided that dimension is less than \(g\).
In odd degree the corresponding region for an odd residue
characteristic is specified in Proposition~\ref{prop:oddprime}.
The odd-degree logarithm also gives sharp interpolation to
arbitrary precision. The finite tests of Sections~\ref{sec:jointthree}
and \ref{sec:cubicdual} use local images, reciprocity and separately
specified descent results of \cite{F1}.

\begin{mainresult}[Unrestricted radical orders at explicit indices]\label{main:simple}
Assume the spectral hypothesis. Take a finite list of distinct
signed odd indices \((n_i,\sigma_i)\), \(n_i\ge11\). Let
\(\omega(n)\) count distinct prime factors. For
\(X=x_1/x_2\in\mathbb Q\setminus\mathcal E\) in lowest terms,
let \(D_i\in\mathbb Q^\times\) be supported on the primes of
\(6n_i x_1x_2\), and let \(N_i\ge2\) be arbitrary. If
\[
        \sum_{p\mid n_i,\ p\ \mathrm{prime}}\frac1p
        +\frac{50+2\omega(n_i)}{n_i}\le0.104\quad\text{for all }i,
\]
the fibre of \(Z\) from Theorem~\ref{main:degree} satisfies
\[
          \pi_X^{-1}(X)=\operatorname{Spec}F,\qquad
                 [F:\mathbb Q]=\prod_i N_i .
\]
\end{mainresult}
Corollary~\ref{cor:simpleindex} proves this by charging the spectral
deficit to the primes of valuation one. It includes both signs at
every prime \(p\ge521\) and every index \(pq\) with primes
\(p,q\ge37\). It does not use the finite boxes of
Theorem~\ref{main:points}.

\begin{mainresult}[Even-degree minus curves]\label{main:minus}
Without a height hypothesis,
\[
 C_{p,-}(\mathbb Q)=\{\infty_+,\infty_-\}\quad(p=13,37),
 \qquad \#\pi_X(C_{29,-}(\mathbb Q))\le5.
\]
For \(p\in\{13,17,29,37,41\}\), let \(B\) be a number field
having an unramified place above \(p\). Then
\[
 \operatorname{rank}\operatorname{Jac}(C_{p,-})(B)=1
 \ \Longrightarrow\ C_{p,-}(B)=\{\infty_+,\infty_-\}.
\]
\end{mainresult}
Theorem~\ref{thm:anchored} computes the logarithm direction
needed to include the two infinite points in the local argument.
Theorem~\ref{thm:evenminus} supplies the three rational rank bounds.
Proposition~\ref{prop:poleminus} eliminates a second dyadic chart
by interpolating a local half. Theorem~\ref{thm:last37} excludes
a second abscissa in the remaining disc at \(37\).
Proposition~\ref{prop:remainder} confines the minus curves at
\(17,29,41\) to \(2+3/X\equiv2\bmod8\) and the two outer real intervals.
Corollary~\ref{cor:kernel29} identifies a single necessary class
in the global descent image for a new abscissa at \(29\).
Separately, under the number-field input \eqref{eq:aac},
Corollary~\ref{cor:allpowers} determines all nonexceptional perfect
powers on either signed family over a fixed number field, for every
odd \(n\ge11\) and all radical exponents at once.

\section*{Proof strategy and dependencies}

Each arrow records use of the source in the argument at its target.
Dashed blue outlines mark external results, amber outlines mark hypotheses,
green outlines mark intermediate deductions and grey marks main conclusions. A deduction
inherits the hypotheses on its path. Double outlines indicate
finite computation.

\begin{center}
\begin{tikzpicture}[dep]
\node[ass] (s) at (0.0,-0.0) {Spectral hypothesis\\\eqref{eq:octspec}, \(T=8/3\)};
\node[ext] (d) at (4.95,-0.0) {Darmon--Merel\\\cite{DM}};
\node[own] (m) at (9.9,-0.0) {Model identities\\Section~\ref{sec:core}};
\node[own,double] (b) at (4.95,-1.65) {Heights and sieve\\Sections~\ref{sec:oct}--\ref{sec:tw}};
\node[own,double] (a) at (2.475,-3.3) {Theorem~\ref{thm:sieved}\\untwisted points};
\node[own,double] (t) at (7.425000000000001,-3.3) {Theorem~\ref{thm:tw}\\twists and witnesses};
\node[mainnode] (A) at (2.475,-4.949999999999999) {Theorem~\ref{main:points}\\point sets};
\node[own] (c) at (7.425000000000001,-4.949999999999999) {Corollary~\ref{thm:explicitind}\\specialization};
\node[own] (g) at (2.475,-6.6) {Theorem~\ref{thm:gon}\\geometric degree};
\node[mainnode] (B) at (7.425000000000001,-6.6) {Theorem~\ref{main:degree}\\joint degrees};
\draw[go] (s) -- (b);
\draw[go] (d) -- (b);
\draw[go] (m) -- (b);
\draw[go] (b) -- (a);
\draw[go] (b) -- (t);
\draw[go] (a) -- (A);
\draw[go] (t) -- (A);
\draw[go] (t) -- (c);
\draw[go] (g) -- (B);
\draw[go] (c) -- (B);

\draw[go] (m.east) -- ++(.18,0) |- ([yshift=-.85cm]B.south) -| (g.south);
\end{tikzpicture}
\end{center}
\begin{center}
\begin{tikzpicture}[dep]
\node[ass] (s) at (0,0) {Spectral hypothesis\\\eqref{eq:octspec}};
\node[own] (w) at (4.95,0) {Theorem~\ref{thm:masssimple}\\simple divisors};
\node[own] (k) at (9.9,0) {Lemma~\ref{lem:ratmatrix}\\rational radicals};
\node[mainnode] (r) at (7.425,-1.6) {Corollary~\ref{cor:simpleindex}\\Theorem~\ref{main:simple}};
\draw[go] (s)--(w);
\draw[go] (w)--(r);
\draw[go] (k)--(r);
\end{tikzpicture}
\end{center}
The simple divisor argument reuses the octic estimates and the
Darmon--Merel exclusion of rational marks. The explicit rational \(abc\) estimate gives the separate
finiteness result of Theorem~\ref{thm:qbound}. The smaller
boxes above use the two octic fibres directly. The arrows into
\((\mathcal H_n)\) below are alternatives. The left branch
uses \(n=7\) for the unconditional construction.

\begin{center}
\begin{tikzpicture}[dep]
\node[ass] (h) at (0.0,-0.0) {Hotta \cite{Hotta}\\ten positive triples};
\node[ext] (k) at (0.0,-1.65) {Classical cases\\\cite{Bruin,SS,PSS}};
\node[own] (H) at (4.95,-0.825) {Arithmetic input\\\eqref{eq:cv-h}};
\node[own] (c) at (9.9,-0.825) {Lemma~\ref{lem:cv-conic}\\conic};
\node[own] (f) at (9.9,-2.4749999999999996) {Theorem~\ref{thm:cv-family}\\unit powers};
\node[own,double] (l) at (4.95,-2.4749999999999996) {Theorem~\ref{thm:cv-hasse}\\local and global tests};
\node[own] (p) at (4.95,-4.125) {Theorem~\ref{thm:cv-propagate}\\genus propagation};
\node[mainnode] (d) at (9.9,-4.125) {Theorem~\ref{thm:cv-D}\\Theorem~\ref{main:lift}};
\draw[go] (h) -- (H);
\draw[go] (k) -- (H);
\draw[go] (H) -- (c);
\draw[go] (c) -- (f);
\draw[go] (f) -- (l);
\draw[go] (l) -- (p);
\draw[go] (f) -- (d);

\end{tikzpicture}
\end{center}
The odd-degree finite descent reuses the prime-index descent of \cite{F1}.
For even-degree minus curves the evaluation map of \cite{PSdescent}
gives a separate rank bound.
The even-degree determinant uses the alternant calculation in
the odd-degree proof with a different integral model.

\begin{center}
\begin{tikzpicture}[dep]
\node[own] (l) at (0.0,-0.0) {Lemma~\ref{lem:log}\\odd logarithm};
\node[own] (d) at (4.95,-0.0) {Theorem~\ref{thm:odd}\\odd determinant};
\node[own] (e) at (9.9,-0.0) {Theorem~\ref{thm:even}\\even determinant};
\node[own] (i) at (0.0,-1.65) {Theorem~\ref{thm:interp}\\precision};
\node[own] (s) at (4.95,-1.65) {Proposition~\ref{prop:sat}\\saturated span};
\node[mainnode] (r) at (9.9,-1.65) {Corollary~\ref{cor:twistedlocal}\\Theorem~\ref{main:rank}};
\node[ext] (a) at (0.0,-3.63) {Prime descent\\\cite{F1,Stoll}};
\node[own] (j) at (4.95,-3.63) {Theorem~\ref{thm:jointthree}\\signatures};
\node[own,double] (x) at (9.9,-3.63) {Theorem~\ref{thm:sixjointthree}\\six pairs};
\node[own,double] (c) at (0.0,-5.28) {Theorem~\ref{thm:cubicdual}\\two plus curves};
\node[own] (q) at (4.95,-5.28) {Theorem~\ref{thm:anchored}\\trace logarithm};
\node[own,double] (p) at (9.9,-5.28) {Theorem~\ref{thm:evenminus}\\rational ranks};
\node[own,double] (h) at (9.9,-6.93) {Proposition~\ref{prop:poleminus}\\local half};
\node[mainnode,double] (b) at (4.95,-6.93) {Theorem~\ref{thm:last37}\\Theorem~\ref{main:minus}};
\draw[go] (p) -- (h);
\node[own,double] (v) at (9.9,-8.58) {Proposition~\ref{prop:remainder}\\three local filters};
\node[own,double] (z) at (4.95,-8.58) {Corollary~\ref{cor:kernel29}\\one necessary class};
\draw[go] (v) -- (z);
\draw[go] (b) -- (z);
\draw[go] (h) -- (v);
\draw[go] (h) -- (b);
\draw[go] (q) -- (p);
\draw[go] (l) -- (d);
\draw[go] (d) -- (e);
\draw[go] (d) -- (r);
\draw[go] (e) -- (r);
\draw[go] (l) -- (i);
\draw[go] (l) -- (s);
\draw[go] (a) -- (j);
\draw[go] (j) -- (x);
\draw[go] (a) -- (c);
\draw[go] (j.south) -- (4.95,-4.46) -- (2.475,-4.46) |- (c.east);
\end{tikzpicture}
\end{center}
The determinant in Theorem~\ref{thm:odd} also gives every
determinantal ideal in Proposition~\ref{prop:smith}. For odd residue
characteristic Proposition~\ref{prop:oddprime} uses its series
argument with an explicit radius. The rank bounds use the chosen
model only within its two specified charts.

The number-field input gives bounds on individual values
before giving bounds for several radicals. This path does not
require the spectral hypothesis.

\begin{center}
\begin{tikzpicture}[dep]
\node[ass] (a) at (0.0,-0.0) {Number-field \(abc\)\\\eqref{eq:aac}};
\node[own] (l) at (4.95,-0.0) {Lemmas~\ref{lem:aacdisc}, \ref{lem:aacrad}\\local estimates};
\node[own] (o) at (7.425,-1.65) {Lemma~\ref{lem:aacord}\\orders};
\node[own] (t) at (2.475,-1.65) {Theorem~\ref{thm:aactw}\\field bounds};
\node[own] (g) at (2.475,-3.3) {Theorem~\ref{thm:aacrho}\\growth};
\node[own] (m) at (7.425000000000001,-3.3) {Theorem~\ref{thm:aacmult}\\independence};
\node[own] (c) at (7.425000000000001,-4.949999999999999) {Theorem~\ref{thm:aaccover}\\double covers};
\node[own] (r) at (2.475,-4.949999999999999) {Theorem~\ref{thm:aacsuper}\\higher radicals};
\node[own] (b) at (2.475,-6.6) {Theorem~\ref{thm:length}\\bounded length};
\node[own] (p) at (7.425,-6.6) {Corollary~\ref{cor:allpowers}\\all orders};
\draw[go] (t.west) -- (-0.1,-1.65) |- (0,-7.55) -| (p.south);
\draw[go] (a) -- (t);
\draw[go] (l) -- (t);
\draw[go] (t) -- (g);
\draw[go] (g) -- (o);
\draw[go] (o) -- (m);
\draw[go] (m) -- (c);
\draw[go] (g) -- (r);
\draw[go] (m) -- (r);
\draw[go] (r) -- (b);

\end{tikzpicture}
\end{center}
\section{The models and the exceptional fibres}\label{sec:core}
Let \(n\ge 3\) be odd, \(d=(n-1)/2\), \(\zeta=\exp(2\pi i/n)\),
\(r_j=\zeta^j+\zeta^{-j}\), and \(c_+=1,\ c_-=n\).
For a sign \(\sigma\in\{+,-\}\) let \(C_{n,\sigma}\) be the
smooth projective curve with affine equation
\[
 Y^2=f_{n,\sigma}(X),\qquad
 f_{n,\pm}(X)=\prod_{j=1}^d\left(X+\frac3{2\pm r_j}\right).
\]
The roots are distinct and stable as a set under Galois. The genus
is \(\lfloor(d-1)/2\rfloor\). At infinity there is one rational point
for odd \(d\), and two rational points for even \(d\), since the
polynomial is monic. These statements follow by the local parameter
\(1/X\) on the base and Riemann--Hurwitz. For composite \(n\)
we use every nonidentity root of unity of order dividing \(n\).

For \(X\ne0,\infty\) let \(u+u^{-1}=2+3/X\). Write
\[
 G_n(v)=\sum_{j=0}^{n-1}v^j,\qquad
 E_n(v)=v^{-d}G_n(v)=\prod_{j=1}^d(v+v^{-1}-r_j).
\]
Pairing inverse roots gives the product formula. Evaluation at
\(1,-1\) gives \(\prod(2\pm r_j)=c_\pm\). Hence
\begin{equation}\label{eq:models}
 f_{n,+}(X)=(-X)^d E_n(-u),\qquad
 f_{n,-}(X)=X^d E_n(u)/n .
\end{equation}
Call \(X\) exceptional if it is \(0,\infty\), or \(u\) is a root
of unity. For rational \(X\) the trace of a root of unity must be an
integer in \([-2,2]\), and each such integer occurs. Put \(e_1=n\)
and \(e_k=\sin(n\pi/k)/\sin(\pi/k)\) for \(k=2,3,4,6\).
These are integers, as can also be seen by evaluating \(E_n\)
at a primitive \(k\)-th root. Complex conjugation interchanges the
two primitive roots when there are two. Formula \eqref{eq:models}
gives all finite exceptional values.
\[
\begin{array}{c|cc}
 X&f_{n,+}(X)&f_{n,-}(X)\\\hline
 0 &3^d &3^d/n\\
 -3/4 &(3/4)^d n &(3/4)^d/n\\
 -1 & e_6 &(-1)^d e_3/n\\
 -3/2 &(3/2)^d e_4 &(-3/2)^d e_4/n\\
 -3 &3^d e_3 &(-3)^d e_6/n
\end{array}
\]
For prime \(p\ge11\), the minus column has odd \(p\)-valuation
everywhere. The plus column at \(-3/4\) has the same obstruction.
The signs of \(e_3,e_4,e_6\) follow by reducing
\(p\) modulo \(6,8,12\), respectively. Thus the following table
describes the entire exceptional affine locus for primes.
\begin{center}
\begin{tabular}{lll}
\toprule
Curve & Condition & Exceptional affine points\\\midrule
\(C_{p,+}\)&\(p\equiv1\pmod4\)&\((0,\pm3^{d/2}),\,(-1,\pm1)\)\\
&\(p\equiv1\pmod8\)&\((-3/2,\pm(3/2)^{d/2})\)\\
&\(p\equiv1\pmod{12}\)&\((-3,\pm3^{d/2})\)\\
\(C_{p,-}\)&all&none\\\bottomrule
\end{tabular}
\end{center}
Rows are cumulative. In particular the two exceptional loci reduce to
the unique point at infinity for \(p\equiv3\pmod4\).
These curves occur in the descent for \(x^2+y^3=z^{3p}\).
A point on an individual curve need not recover a primitive solution.
Section~\ref{sec:converse-fibres} gives a precise converse with
additional square conditions.
\section{Geometric gonality of simultaneous radical covers}\label{sec:gon}
Here we work independently of all height inputs. Take distinct pairs
\((n_i,\sigma_i)\) of odd indices \(n_i\ge3\) and signs, integers
\(N_i\ge2\) and nonzero constants \(A_i\) over a characteristic-zero
field \(k\). Let \(Z\) be the smooth projective normalization of
the fibre product over \(X\) of the equations
\[
               Y_i^{N_i}=A_i f_{n_i,\sigma_i}(X)
               \qquad (1\le i\le s).
\]
Write \(M=\prod_iN_i\). The geometric gonality is the smallest
degree of a nonconstant map to a projective line after extending
the constants to an algebraic closure.

\begin{theorem}\label{thm:gon}
The curve \(Z\) is geometrically integral and has degree \(M\)
over \(X\). If \(\varphi(n_i)\ge4N_i\) for every \(i\), its
geometric gonality is \(M\). In particular the gonality is \(2^s\)
for every simultaneous product of double covers with all \(n_i\ge11\).
If all inequalities are strict, the pencil of degree \(M\) is unique
up to automorphisms of the target.
\end{theorem}
\begin{proof}
Work over \(\bar k\) and remove one pair of maximal index \(n\),
with radical degree \(N\). Denote the shorter product by \(Z_0\),
starting with the line for the empty product. By induction it is
integral of degree \(M/N\). Take \(v\) primitive of order \(n\)
in \eqref{eq:models}, with the sign of the removed pair. There are
\(\varphi(n)/2\) distinct simple zeros on the line, since precisely
\(v,v^{-1}\) give the same abscissa. No smaller index has such
a zero with this sign. For the other sign the relevant order is
\(2n\), which is even. Thus all other equations are unramified
over these abscissas, giving \(M/N\) distinct points of \(Z_0\)
above each. At any of them the remaining equation is Eisenstein
and totally ramified. This proves the degree and integrality assertions.

Let \(\tau\) multiply the last radical by a primitive \(N\)-th
root of unity. It fixes at least \((M/N)\varphi(n)/2\ge2M\)
points. For any nonconstant morphism \(h:Z\to\mathbb P^1\)
of degree \(m<M\), the maps \(h\) and \(h\circ\tau\) coincide at
these points. Unless equal, they coincide on a divisor of degree
\(2m\), by pulling back the diagonal of bidegree \((1,1)\). This is the
fixed-point bound of Baker and Hasegawa \cite[Lemma~3.5]{BH}.
Therefore \(h\) descends to \(Z_0\) because the invariant field
is its function field. Its degree downstairs is \(m/N<M/N\),
contradicting induction. Under the strict inequalities this argument
also forces descent at equality \(m=M\), proving uniqueness by
induction. Finally an odd \(n\ge11\) has \(\varphi(n)\ge8\).
Indeed a prime divisor at least eleven suffices, and among factors
\(3,5,7\) any product of distinct ones or any power of degree at
least two except \(9\) suffices. This proves the double-cover case.
\end{proof}

The same proof works with general rational functions in place of
the \(f_i\) if the equations can be removed successively and, at
each step, the removed equation has at least \(2N\) geometric
places of order coprime to \(N\) where every other remaining
equation has order divisible by its own radical degree. Indeed local
units are powers over the complete local ring with algebraically
closed residue field. The valuation forces total ramification in
the last extension, which replaces the Eisenstein argument.
This also allows poles and common branch values elsewhere.

\subsection{A test using all normal quotients}
The fixed-point argument can use the complete branch table instead
of primitive roots alone. It also works when no radical presentation
is given. In this subsection the constant field is algebraically
closed of characteristic zero and all covers are connected.
For a Galois cover \(Z\to\mathbb P^1\) of group \(G\), let \(I_b\)
be the inertia group at one point over each branch value \(b\).
For \(H\triangleleft G\) write \(Q=G/H\), let \(I_{b,H}\)
denote the image in \(Q\), and for \(1\ne a\in Q\) put
\[
 w_H(a)=\sum_b\frac{\#\{x\in Q:x^{-1}ax\in I_{b,H}\}}
                         {|Q|\,|I_{b,H}|}.
\]
Changing the chosen point conjugates the inertia and leaves the sum
unchanged. In the abelian case the summand is simply
\(1/|I_{b,H}|\) when \(a\in I_{b,H}\) and zero otherwise.

\begin{proposition}[Normal quotient test]\label{prop:inertial}
For a nontrivial group \(G\) set
\[
 \kappa=\min_{H\triangleleft G,\ H\ne G}
                 \max_{1\ne a\in G/H} w_H(a).
\]
Then \(\operatorname{gon}(Z)\ge |G|\min(1,\kappa/2)\).
If \(\kappa\ge2\) the gonality is \(|G|\), and if \(\kappa>2\)
the original pencil is unique up to a change of target coordinate.
\end{proposition}
\begin{proof}
For any map \(h:Z\to\mathbb P^1\) of degree \(m\), take the largest
normal subgroup \(H\) of \(G\) fixing \(h\), the intersection of
all conjugates of its stabilizer. If \(H=G\), the map factors through
the given cover, so \(m\ge |G|\), with equality only when the map
on the target line has degree one. Otherwise \(h\) descends to a map
\(h_H\) on \(Z/H\) of degree \(m/|H|\). The points over \(b\)
on this quotient form the coset set \(Q/I_{b,H}\). Counting the
cosets fixed by \(a\) gives exactly \(|Q|w_H(a)\) fixed points in
total. If \(2m/|H|< |Q|w_H(a)\), the diagonal argument shows that
\(a\) fixes \(h_H\). Each conjugate of \(a\) has as many fixed points,
so the normal subgroup they generate fixes \(h_H\), contrary to
maximality of \(H\). Therefore \(2m\ge |G|\max_{a\ne1}w_H(a)\).
This proves the bound and both equality assertions.
\end{proof}

For our simultaneous covers the group is \(\prod_i\mathbb Z/N_i\)
by Theorem~\ref{thm:gon}. At a finite branch point with sign
\(\sigma\) and exact order \(j>1\), the inertia is generated by
the vector with entry one exactly at the indices of this sign
divisible by \(j\) and zero elsewhere. There are \(\varphi(j)/2\)
such branch points. At infinity the generator has entries
\(-(n_i-1)/2\) modulo \(N_i\). Indeed, in a local coordinate
\(z\), all units have the required roots, so each radical is a unit
times \(z^{m_i/N_i}\), where \(m_i\) is its order before extraction.
With \(l=\operatorname{lcm}_i N_i\), sending \(z^{1/l}\) to
\(\zeta_l z^{1/l}\) gives precisely the vector of these orders
in compatible root bases. Thus Riemann--Hurwitz gives
\[
 2g(Z)-2=M\left(-2+\sum_b(1-1/|I_b|)\right).
\]
For instance take \((n_1,\sigma_1,N_1)=(21,+,4)\) and
\((n_2,\sigma_2,N_2)=(35,-,8)\). Both totient tests fail.
The finite branch sets are disjoint, of sizes \(10\) and \(17\).
In every nontrivial quotient some coordinate generator survives,
giving weight at least \(10/4\) or \(17/8\). Hence the unique
pencil of minimum degree has degree \(32\). The two finite
contributions to the sum are \(10\cdot3/4\) and \(17\cdot7/8\),
and the inertia at infinity has order eight, giving genus \(341\).
This concludes the geometric part of Theorem~\ref{main:degree}.

\section{A uniform rational bound with one arithmetic input}\label{sec:abc}
In this and the following four sections we restrict to odd \(n\ge11\).
This restriction is necessary for the positive coefficient in
Theorem~\ref{thm:qbound}.
For a nonexceptional rational \(X\) write \(2+3/X=a/b\)
in lowest terms, \(b>0\). Put \(R_\pm=\prod_j(a\pm b r_j)\)
and let \(\rho\) be the maximum modulus of the roots of
\(Z^2-aZ+b^2\). The products are rational algebraic integers.
Here \(\rho\ge b,\ |a|\le2\rho\), and \(\rho\ge2\) since \(b=1\)
requires \(|a|\ge3\). The following identities are the basis of
both the height bounds and the computational test.
\begin{align}
 f_{n,\pm}(X)&=\frac{3^d R_\pm}{c_\pm(a-2b)^d},\label{eq:rat}\\
 (a+2b)R_+^2-(a-2b)R_-^2&=4b^n.\label{eq:trip}
\end{align}
Indeed \(R_-=b^d E_n(u)\) and \(R_+=(-b)^d E_n(-u)\).
Multiplying their squares by \(a\mp2b\), respectively, gives
\(b^n(u^n+u^{-n}\mp2)\), proving \eqref{eq:trip}.

\begin{theorem}\label{thm:qbound}
Assume the main rational \(abc\) inequality of OpenAI \cite{OABC}.
For any squarefree nonzero integer \(A\), a nonexceptional rational
point of \(Y^2=A f_{n,\pm}(X)\) satisfies one of
\begin{align*}
 n\log\rho&\le\log\bigl(4\,\operatorname{tow}_6(33\cdot10^{15})\bigr),\\
 (29n-297)\log\rho&\le128\log4+
                    132\log(32n^2\sqrt{|A|}),
\end{align*}
where \(\operatorname{tow}_0(t)=t\) and
\(\operatorname{tow}_{j+1}(t)=2^{\operatorname{tow}_j(t)}\).
Consequently only finitely many triples \((n,X,Y)\) occur when
\(|A|\) is bounded.
\end{theorem}
\begin{proof}
Each \(R_\pm\equiv a^d\bmod b\), hence the common divisor of the
three terms of \eqref{eq:trip} divides four. Take their absolute
values and divide by that divisor, ordering them as \(U+V=W\).
The largest unscaled term is at least \(\rho^n\). This follows
from \(4b^n\) for \(|a|\le2b\), and from the larger of the two
expressions \(b^n|u^n+u^{-n}\pm2|\) otherwise. Thus
\(W\ge\rho^n/4\). Taking the larger root in modulus in the
Laurent polynomial gives \(|R_\pm|\le n\rho^d\).

Let \(R\) be the chosen factor, \(R'\) the other. The square
identity \eqref{eq:rat} shows that every prime of odd valuation in
\(R\) divides \(3nA(a-2b)\). At primes dividing \(a-2b\) we have
\(R_\pm\equiv c_\pm b^d\bmod(a-2b)\), so the support is contained
in the prime factors of \(3nA\). Writing \(\operatorname{rad}\)
for the product of distinct prime divisors gives
\begin{align*}
 \operatorname{rad}(R)&\le\sqrt{3n|A|\,|R|},\\
 \operatorname{rad}(UVW)&\le 2b|a^2-4b^2|\,|R'|\sqrt{3n|A|\,|R|}
 \le32n^2\sqrt{|A|}\rho^{(3n+9)/4}.
\end{align*}
For the last estimate use
\(|a^2-4b^2|\le\max(a^2,4b^2)\le4\rho^2\), giving the stronger
factor \(8\sqrt3\,n^2\sqrt{|A|}\) and exponent
\(3+d+d/2=(3n+9)/4\).
Here each prime with positive even valuation already contributes at
least its first power to \(\sqrt{|R|}\). Use the assumed inequality
\(W\le\max(\operatorname{tow}_6(10^{15}(1+\lceil1/\epsilon\rceil)),
\operatorname{rad}(UVW)^{1+\epsilon})\) with \(\epsilon=1/32\)
and multiply the second logarithmic alternative by \(128\).
Since \(29n-297>0\) and \(\log\rho\ge\log2\), the two alternatives
bound \(n\) and then \(\rho\). Only finitely many \(a,b\) remain.
\end{proof}
The first bound is too large to use for enumeration. The next argument
uses more precise local data from the spectral comparison.
\section{Two octic maps and a small uniform cutoff}\label{sec:oct}
The effective \(abc\) comparison admits a replacement with small
constants. We state the additional spectral input precisely.
All logarithms are natural. Notation in this section is local.

Let \(n\ge11\) be odd with \(3\nmid n\), let \(d=(n-1)/2\),
\(\varepsilon\in\{+1,-1\}\), and set
\[
 u=2+3/X=a/b,\qquad (a,b)=1,\quad b>0,\quad a\ne\pm2b.
\]
Write \(\zeta=\exp(2\pi i/n)\),
\(R_\varepsilon=\prod_{j=1}^d(a+\varepsilon b(\zeta^j+\zeta^{-j}))\),
\(c_+=1,\ c_-=n\), and suppose
\begin{equation}\label{eq:octcurve}
      \frac{3^dR_\varepsilon}{c_\varepsilon(a-2b)^d}
                     \in\mathbb Q^{\times 2}.
\end{equation}
Let \(\rho\) be the larger modulus of the roots of
\(z^2-az+b^2=0\), and put \(L=\log\rho\).
The argument treats both parities of \(d\).

\medskip\noindent\textbf{Octic estimate.}
Subject to the single-interval comparison below with \(T=4\), at least
one of the following bounds holds.
\begin{equation}\label{eq:octbounds}
  (0.0054n-0.568)L<3.60,\qquad
  (0.010n-0.625)L<3.93 .
\end{equation}
In particular \(n\ge1069\) forces \(\rho=1\). Indeed \(\rho>1\)
gives \(\rho\ge2\), since either \(b\ge2\), or \(b=1\) and
\(|a|\ge3\). No comparison at a rational mark is needed.

\subsection{Spectral input and elementary estimates}
Use the order-two single-interval inequality in \cite[\S2, (2.1)]{Hotta}, specialized from \cite[Corollary~3.5]{OSpec}.
Take the Euclidean norm at infinity and the maximum norm at
finite places. Denote the resulting absolute logarithmic
height by \(h\). At a finite place \(v\) above a prime \(\ell\),
normalize \(v(\ell)=1\) and write
\(n_v=[F_v:\mathbb Q_\ell]/[F:\mathbb Q]\) in a common finite
Galois field \(F\).
For a nonrational mark \(P=[\alpha+t\beta]\), choose at each place
a basis \(\alpha,\beta\) of \(\mathbb Z^2\) with \(v(t)\ge0\).
Set \(S=h([\alpha])\). With \(0\le c\le v(t)\),
\(d_0\le\min(c,v(\partial t))\) and \(w\ge0\), all zero almost
everywhere, the assumed comparison on \([1,T)\) is
\begin{equation}\label{eq:octspec}
 \sum_{v\ {\rm finite}} n_v G_v\log\ell
 \le h(P)+K_+(T)/2,\qquad
 G_v=\frac{\displaystyle\int_1^T
    \min\{xw,d_0,2c-xw\}\,\frac{dx}{x^2}-Sw}{2(1-1/T)} .
\end{equation}
Here \(K_+(4)/2<-0.3189\). Our positive-weight charges are
\(S=0\) or \(S=\frac12\log2\), so taking the positive part of
the charge leaves it unchanged.

We recall the properties of the first-order coefficient \(\partial\)
used here, in the normalization of Hotta, \S2.1. It measures the
difference of the algebraic and multiplicative lifts in the
first-order thickening. It satisfies the product rule with
compatible choices and the polynomial rule modulo integral error
on integral arguments. Write \(D(x)=\partial x/x\) for \(x\ne0\).
Changes of the compatible roots alter \(D(x)\) by an integral
term. For \(x\in\mathbb Q_\ell^\times\), \(v(D(x))\ge-1\).
On unramified integers \(\partial\) is integral.
For an integral element of a local extension of ramification
index \(e\),
\[
                 v(\partial t)\ge -1+1/e-v_\ell(e).
\]
Indeed over the maximal unramified subfield write the element
in the power basis of a uniformizer with Eisenstein polynomial
\(f\). The valuations of the nonzero derivative terms at the
uniformizer are distinct modulo one. The leading term has
valuation \(1-1/e+v_\ell(e)\), an upper bound for \(v(f')\).
The polynomial rule applied to \(f\) gives the assertion for
the uniformizer, then for its integral power basis. Factoring
out a power of a uniformizer gives \(v(D(t))\ge-1-v_\ell(e)\)
for all \(t\ne0\).

At zero weight \(G_v=\min(0,d_0)/2\).
For positive contacts take \(d_0=c-h_0\), \(c\ge2h_0>0\), and
\(w=e^{-S/2}\sqrt{(c^2-h_0^2)/T}\). Direct integration gives
\[
 G_v\ge
 \frac{\sqrt{T}\,e^{-S/2}\sqrt{c^2-h_0^2}-c}{T-1}.
\]
Write \(y_+=\max(y,0)\). The integrand before multiplication by
\(x^{-2}\) is exactly
\[
 xw-(xw-c+h_0)_+-(xw-c-h_0)_+ .
\]
For \(a>0\), direct integration on \([a/w,T]\) gives
\(I(a)=w\log(Tw/a)+a/T-w\). This bounds the integral of
\((xw-a)_+/x^2\) over \([1,T]\) from above. If \(a/w<1\)
the extra integral is nonnegative, and if \(a/w>T\) one has
\(I(a)\ge0\) by \(\log y\le y-1\). Thus the numerator in
\eqref{eq:octspec} is at least
\[
 w\log T-I(c-h_0)-I(c+h_0)-Sw
 =2w-2c/T+w\log\frac{c^2-h_0^2}{Tw^2}-Sw=2w-2c/T .
\]
Dividing by \(2(1-1/T)\) gives the claimed estimate.
For equally many flags of each length the mean bound is
\begin{equation}\label{eq:octF}
 J_T(c,h_0)=\frac{\sqrt T\, k\sqrt{c^2-h_0^2}-c}{T-1},
 \qquad k=\frac{1+2^{-1/4}}{2}>0.920448.
\end{equation}

\subsection{Arithmetic of the three terms}
For brevity set
\[
 t_+=a+2\varepsilon b,\qquad t_-=a-2\varepsilon b,\qquad
 A=t_+R_\varepsilon^2,\quad C=t_-R_{-\varepsilon}^2,
 \quad B=4\varepsilon b^n .
\]
Here \(t_+\) denotes the factor on the chosen side. The
Dickson identity gives \(A=B+C\). Indeed, writing
\(a/b=z+1/z\), one has
\((a\pm2b)R_\pm^2=b^n(z^n+z^{-n}\pm2)\).
Consequently
\begin{equation}\label{eq:octsize}
 \rho^n\le\max(|A|,|B|,|C|)\le4\rho^n,\qquad
 |t_\pm|\le4\rho .
\end{equation}
For \(|a|\le2b\) this follows from \(|z|=1\). Otherwise the
larger of \(|A|,|C|\) equals
\((\rho^{n/2}+(b^2/\rho)^{n/2})^2\).
Each odd prime divides at most one term, by reduction modulo
the prime divisors of \(b\).

The following valuation details prevent any loss depending on
\(\log n\). Both \(R_\pm\) are prime to \(6\). If a prime
\(\ell\nmid b\) divides \(R_-\), a root \(z\) of
\(Z^2-(a/b)Z+1\) over \(\mathbb F_{\ell^2}\) satisfies
\(1+z+\cdots+z^{n-1}=0\), by the reciprocal polynomial formula.
For \(R_+\), replace \(z\) by \(-z\) and allow an overall sign.
For \(\ell=2,3\) these conditions are impossible since
\((n,6)=1\) and the multiplicative groups have orders \(3,8\).
Primes dividing \(b\) do not divide \(R_\pm\).

Suppose \(\ell\) is odd, \(\ell\mid n\), \(\ell\mid R_-\) and
\(\ell\nmid a-2b\). Then \(v_\ell(R_-)\ge2\). Indeed \(z\ne1\)
and its order divides \(m=n/\ell\). The polynomial
\((Z^n-1)/(Z-1)\) is the product of \((Z^m-1)/(Z-1)\)
and \(1+Z^m+\cdots+Z^{(\ell-1)m}\). After division by the
respective middle powers of \(Z\), both factors are integral
polynomials in \(Z+1/Z\), and both vanish modulo \(\ell\)
at \(a/b\). This proves the assertion also for composite \(n\).

It follows from \eqref{eq:octcurve} that at odd primes
\begin{equation}\label{eq:octexception}
 1\le v_\ell(A)\le3\Longrightarrow\ell\mid t_+,\qquad
 v_\ell(C)=1\Longrightarrow\ell\mid t_- .
\end{equation}
Indeed the only possible counterexample would have
\(v_\ell(A)=2\), \(v_\ell(R_\varepsilon)=1\) and \(\ell\nmid t_+\).
For the plus sign, \(\ell\mid a-2b\) is impossible by the value
\(R_+(2,1)=1\). For the minus sign the preceding paragraph
excludes \(\ell\mid n\). In either case
\eqref{eq:octcurve} now contradicts parity.

\subsection{The maps, flags and heights}
Use the complete fibres of the two equations
\[
 \mathcal F_A:\quad \frac AB=4U^4(1-U^4),\qquad
 \mathcal F_B:\quad -\frac BC=\left(\frac{U^4-1}{U^4+1}\right)^2 .
\]
Each has eight finite distinct nonzero roots, since \(ABC\ne0\).
The complementary maps are \((1-2U^4)^2\) and
\(4U^4/(1+U^4)^2\), respectively.
Set \(P_U=[1-U:i(1+U)]\) with \(i^2=-1\).
The four flags at \(U=1,-1,i,-i\) are the two coordinate lines
and the two lines with slopes \(\pm1\).
The value \(U=1\) would force \(A=0\) or \(B=0\).
Thus a rational \(P_U\) has slope \(s=i(1+U)/(1-U)\in\mathbb Q\),
which implies \(U=(s-i)/(s+i)\in\mathbb Q(i)\) and
\(U\bar U=1\). In \(\mathcal F_A\), write \(U^4=x+iy\).
The imaginary part condition is \(y(1-2x)=0\). The choice \(x=1/2\)
would require \(y^2=3/4\) with \(y\) rational. Hence \(U^4=\pm1\).
The positive sign gives \(A=0\), and the negative sign would give
a primitive eighth root of unity in a quadratic field.

For \(\mathcal F_B\), write \(U=(r+is)/(r-is)\) with \(r,s\)
coprime integers. Then
\[
 -\frac BC=-\left(\frac{4rs(r^2-s^2)}
 {r^4-6r^2s^2+s^4}\right)^2.
\]
All factors \(r,s,r+s,r-s\) are nonzero, pairwise coprime away
from two and prime to the denominator away from two.
Every odd prime in the numerator of \(B/C\) has order divisible
by \(n\). Since \(n\) is odd, the signed odd parts of the four
factors are \(n\)-th powers. If \(r,s\) have opposite parity,
take \(r\) odd by symmetry. The identity
\((r+s)+(r-s)=2r\) contradicts Darmon--Merel on nonconstant
arithmetic progressions of \(n\)-th powers. If both are odd,
choose the sign for which \((r\pm s)/2\) is odd and use
\(r+(\pm s)=2((r\pm s)/2)\) instead. In both applications
the progression is primitive and nonconstant.
Here we use the theorem of Darmon and Merel on \(x^n+y^n=2z^n\) \cite{DM}.

In either fibre write bars for means over the eight roots.
For the ordinary absolute logarithmic height \(h_{\rm max}(U)\)
using maximum norms, we have \(h(P_U)\le h_{\rm max}(U)+\log2\)
by the formula for the row. The two integral polynomials are
\[
 4BU^8-4BU^4+A,\qquad AU^8+2(B-C)U^4+A .
\]
Their coefficient norms are at most \(4\sqrt{33}\rho^n\)
by \eqref{eq:octsize}. The sum of the eight ordinary root
heights equals the logarithmic Mahler measure after removing
content, by the product formula and the Gauss norm identity.
For the archimedean estimate write \(P=\sum_j a_j Z^j\) for
either polynomial and \(d\mu=dt/(2\pi)\) on \(0\le t\le2\pi\).
Jensen's formula, concavity and orthogonality give
\[
 \log M(P)=\int\log|P(e^{it})|\,d\mu
 \le \tfrac12\log\int|P(e^{it})|^2\,d\mu
 =\tfrac12\log\sum_j|a_j|^2 .
\]
Removing integral content can only reduce \(M(P)\). Hence
\begin{equation}\label{eq:octupper}
 \sum_{v\ {\rm finite}} n_v\overline{G_v}\log\ell
 \le \overline{h(P_U)}+K_+(T)/2
 \le nL/8+\log2+\tfrac18\log(4\sqrt{33})+K_+(T)/2
\end{equation}
by \eqref{eq:octspec}. A common Galois field contains both
fibres and \(i\), so all roots can be used at each place.

\subsection{Local costs and gains}
For both choices of interval below we use parameters \(\eta_A,\eta_B\)
and \(D_A\) from the table. Here \(D_A\) is an allowed cost per
prime dividing \(t_+\), in addition to the dyadic allowance.
\[
\begin{array}{c|ccc}
 T & \eta_A&\eta_B&D_A\\ \hline
 4&0.1304&0.135&0.318\\
 8/3&0.1365&0.143&0.325
\end{array}
\]
We prove the two inequalities
\begin{align}
 \sum_v n_v\overline{G_v}^{\,A}\log\ell
 &\ge\eta_A\log|A|-D_A\log|t_+|
            -\tfrac14\log|t_-|-\tfrac52\log2,\label{eq:octGA}\\
 \sum_v n_v\overline{G_v}^{\,B}\log\ell
 &\ge\eta_B\log|B|-\tfrac38\log|t_+|
           -\tfrac14\log|t_-|-(\tfrac52+2\eta_B)\log2.
 \label{eq:octGB}
\end{align}
The superscript denotes the chosen fibre, and the sums run over
the finite places.

\paragraph{Odd primes.}
Both maps have good tame three-point descriptions in every
odd residue characteristic. For \(\mathcal F_A\) the indices above
\(A=0\) are \(4,1,1,1,1\), above \(C=0\) they are \(2,2,2,2\),
and above \(B=0\) there is one index \(8\).
For \(\mathcal F_B\) the indices above \(B=0\) are \(2,2,2,2\),
above \(A=0\) they are \(4,4\), and above \(C=0\) they are
\(2,2,2,2\). This follows by factoring the functions and their
complements. The displayed ramification exhausts \(2\cdot8-2\).
The same factorizations hold after reduction. The matrix of the
row \(P_U\) has unit determinant up to a unit at these primes.

A branch of index \(e\) above a value of positive order \(m\)
has depth \(m/e\) in its local parameter. Indeed the local equation
is an \(e\)-th power times a unit power series, and the latter
admits an \(e\)-th root after an unramified extension. The resulting
coordinate change has invertible linear term and the local
extension is tame. An unweighted branch can therefore use
\(G_v\ge-\tfrac12(1-m/e)_+\), where \(x_+=\max(0,x)\).
To see this for a chart not centered at the branch, its center
is unramified and the displacement has derivative valuation at
least \(m/e-1\). The polynomial and unit-denominator quotient
rules give the same lower bound truncated at zero for the chart.
Away from the three fibres simple-root lifting suffices, with zero
loss. In particular the loss above \(C=0\) is at most \(1/4\)
and occurs only if \(v_\ell(C)=1\), hence \(\ell\mid t_-\).

On \(\mathcal F_A\), each \(m=v_\ell(A)\ge2\) gives four
simple measured branches with \(c=m,\ h_0=1\), one at each
of the four flags. The other four branches give mean loss at
most \((4-m)_+/16\) over all eight roots. Thus the total mean
is at least \(J_T(m,1)/2-(4-m)_+/16\). For \(m=1\) leave all
branches unweighted, giving at least \(-3/16\).
The quotient \(J_T(m,1)/m\) is increasing for \(m>1\).
At \(m=4\), \(J_T(4,1)/8>\eta_A\). For \(m=1,2,3\) the
deficit relative to \(\eta_A m\) is at most \(D_A\). Indeed,
for \(T=4\) the three upper bounds are \(0.318,0.188,0.086\),
and for \(T=8/3\) they are \(0.324,0.218,0.098\).
These bounds follow from \eqref{eq:octF} with \(k>0.920448\).
In all three cases \(\ell\mid t_+\) by \eqref{eq:octexception}.
At \(B=0\) all orders are at least \(11\), so there is no loss.

On \(\mathcal F_B\), each \(m=v_\ell(B)>0\) is at least \(11\).
There are two branches at each flag with \(c=m/2,\ h_0=1\).
Their mean is at least \(J_T(m/2,1)\ge\eta_B m\) by evaluation
at \(m=11\) and monotonicity of the quotient. At \(A=0\) the
unweighted loss is at most \(3/8\), and occurs only in the
first case of \eqref{eq:octexception}.

\paragraph{The prime two.}
Any integral chart of a mark belongs to \(\mathbb Q_2(i,U)\),
of degree at most \(16\) over \(\mathbb Q_2\). The bound from
the Eisenstein polynomial gives \(v(\partial t)\ge-5\), so
weight zero always gives \(G_v\ge-5/2\).
For \(\mathcal F_A\), the whole unmeasured order of \(A\)
at two is absorbed by \(D_A v_2(t_+)\) because \(R_\varepsilon\)
is odd and \(D_A>\eta_A\).
For \(\mathcal F_B\) this zero-weight test suffices when \(b\)
is odd, in which case \(v_2(B)=2\).

Suppose now \(b\) is even. Put \(s=nv_2(b)\ge11\).
Then \(C\) is odd. Write \(r^2=-B/C\), so \(v(r)=1+s/2\) and
\[
    U^4=\frac{1+r}{1-r},\qquad
    v\left(\frac{1+r}{1-r}-1\right)=2+s/2.
\]
For each choice of \(r\) there is a fourth root \(1+e\) in
\(\mathbb Q_2(r)\) with \(v(e)=s/2\). This follows from the
convergent logarithm, division by four, and exponential, all in
the range of valuation greater than one. The eight roots are
\(\omega(1+e)\) for those two choices and the four fourth roots
of unity \(\omega\).
For the flag \(P_\omega\) an integral chart coordinate has form
\[
          t=\frac{K e}{1+M e},\qquad
          K,M\in\mathbb Q_2(i),\quad v(K),v(M)\ge-1 .
\]
For \(\omega=\pm1\) use the ratio with the vanishing coordinate
as numerator. This gives \(t=\pm i e/(2+e)\).
For \(\omega=\pm i\) subtract the value at \(\omega\) from the
slope \(i(1+U)/(1-U)\), obtaining
\(K=2i\omega/(1-\omega)^2,\ M=-\omega/(1-\omega)\).
These are unimodular integer charts at the rational flags.
The individual quadratic fields give \(v(D(e)),v(D(K)),v(D(M))\ge-2\).
Since \(v(Me)\ge s/2-1\), the unit \(1+Me\) has integral
derivative, by the polynomial rule and product rule.
It follows that \(v(t)\ge s/2-1\) and \(v(D(t))\ge-2\).
Taking \(c=s/2-1\) and \(h_0=2\) is valid. At \(s=11\)
the difference \(J_T(s/2-1,2)-\eta_B(s+2)\) exceeds \(-2\)
for both profiles. It is increasing thereafter, since its
derivative is at least
\((\sqrt T\,k-1)/(2(T-1))-\eta_B>0\).
This proves the remaining local bound and completes
\eqref{eq:octGA}--\eqref{eq:octGB}.

\subsection{Conclusion and the shorter interval}
By \eqref{eq:octsize} and \(A=B+C\), at least one of \(|A|,|B|\)
is at least \(\rho^n/2\). Use the corresponding lower bound in
\eqref{eq:octupper}. Put
\[
   E_T=\log2+\tfrac18\log(4\sqrt{33})+K_+(T)/2 .
\]
The resulting alternatives are
\begin{align*}
 [(\eta_A-1/8)n-D_A-1/4]L
 &\le E_T+(\eta_A+5/2)\log2+(D_A+1/4)\log4,\\
 [(\eta_B-1/8)n-5/8]L
 &\le E_T+(5/2+3\eta_B)\log2+(5/8)\log4 .
\end{align*}
For \(T=4\), \(E_T<0.7661\), and the right hand sides are
less than \(3.38\) and \(3.65\), respectively. This proves
\eqref{eq:octbounds} with room to spare.

For a sharper result, assume \eqref{eq:octspec} also at \(T=8/3\).
For clarity we give the constant. Write \(q=3/8,\ \lambda=1-q\),
\(F_0(s)=s\log s\), and \(\Gamma=\gamma+\log(2\pi)>2.41509\),
where \(\gamma\) denotes Euler's constant. Taking the single
interval \((q,1,2)\) in the scalar and reflection calculation
immediately after (8.5) of \cite[\S8]{Hotta}, set
\[
 \begin{aligned}
 B_0&=-2[F_0(q)+F_0(\lambda)+\lambda\Gamma],\\
 B_1&=F_0(2)-2F_0(1+q)+F_0(2q)+4(\tfrac12-q)\log2 .
 \end{aligned}
\]
Here \(4(\tfrac12-q)\log2\) is the only overlap term, since
\(q<1/2\) but \(q>1/3\). The assumed scalar comparison is
\(K_+(8/3)/2\le (B_0+B_1)/(4\lambda)\).
The numerical upper bound on the latter expression is \(-0.421\),
strictly.
Thus \(E_{8/3}<0.664\). Substituting the second row of the table
proves that at least one of
\begin{equation}\label{eq:octshort}
      (0.0115n-0.575)L<3.30,\qquad
      (0.018n-0.625)L<3.57
\end{equation}
holds. In particular \(n\ge464\) forces \(\rho=1\). For \(n\ge163\)
the bound already gives \(\rho<13\). The standard inequalities
\(0.693147<\log2<0.693148\) and the expansion
\(\log t=2\sum_{j\ge0}((t-1)/(t+1))^{2j+1}/(2j+1)\)
suffice for the displayed roundings, by taking twelve terms on
\(1\le t\le2\) after extracting powers of two and bounding the
tail by a geometric series.
More explicitly, for \(z=(t-1)/(t+1)\in[0,1/3]\) the error is
at most \(2z^{25}/(25(1-z^2))\). The lower bound for \(\Gamma\)
can be checked by \(\gamma>\sum_{j=1}^{10^6}1/j-\log(10^6+1)\)
and \(\pi>3.1415926\).
\subsection{Smaller boxes from parity and the dyadic charts}\label{sec:sharp}
We retain the notation of \eqref{eq:octcurve}--\eqref{eq:octshort}
and use only \eqref{eq:octspec} at \(T=8/3\).
For each row in the table, at least one of the two bounds
\begin{equation}\label{eq:sharp}
 (0.0116n-u_A)L<M_A,\qquad (0.0184n-u_B)L<M_B
\end{equation}
holds, with parameters as follows.
\[
\begin{array}{c|rrrr}
 &u_A&M_A&u_B&M_B\\ \hline
 d\ {\rm even}&0.575&0.807&0.625&3.445\\
 d\ {\rm odd},\ \varepsilon=+1&0.325&1.565&0.375&3.719\\
 d\ {\rm odd},\ \varepsilon=-1&0.3866&1.038&0.375&3.719
\end{array}
\]
In particular the indicated indices have the following strict
upper bounds on \(\rho\).
\[
\begin{array}{c|rrrrr}
n&43&47&55&59&61\\ \hline
H&10419&1985&344&188&1019
\end{array}
\]
Each row is monotone in \(n\) once the two coefficients of \(L\)
are positive. A bound \(\rho<H\) is covered by the box
\(1\le b\le H,\ |a|\le 2H\).

\paragraph{Refined local estimates.}
For these estimates take \(\alpha=0.1366\) and \(\beta=0.1434\). For each of the two fibres write
\(W=\sum_v n_v\overline{G_v}\log\ell\) over finite places.
We claim that suitable choices in \eqref{eq:octspec} give
\begin{align}
 W_A&\ge\alpha\log|A|-p_A\log|t_+|-q_A\log|t_-|
                 -r_A\log3-s_A\log2,\label{eq:sharpA}\\
 W_B&\ge\beta\log|B|-p_B\log|t_+|-q_B\log|t_-|
                 -r_B\log3-(31/16+2\beta)\log2.\label{eq:sharpB}
\end{align}
Here \(p_A+q_A=u_A\) and \(p_B+q_B=u_B\).
\[
\begin{array}{c|rrrr|rrr}
 &p_A&q_A&r_A&s_A&p_B&q_B&r_B\\\hline
 d\ {\rm even}&0.325&0.25&0&1&0.375&0.25&0\\
 d\ {\rm odd},\ \varepsilon=+1&0.325&0&0.25&1.061&0.375&0&0.25\\
 d\ {\rm odd},\ \varepsilon=-1&0.1366&0.25&0.1884&1&0.125&0.25&0.25
\end{array}
\]
For the odd primes, \eqref{eq:octF} gives
\(J_T(4,1)/8>\alpha\), \(J_T(11/2,1)/11>\beta\).
In the first fibre the deficits at orders \(m=1,2,3\) of \(A\)
are at most \(0.3241,0.218,0.097\), respectively, by the
same branch calculation as for \eqref{eq:octGA}.
The second fibre has losses at these orders of at most
\(3/8,1/4,1/8\). This proves the first row at odd primes.

Suppose now that \(d\) is odd. For \(\varepsilon=+1\),
\(t_-=a-2b\), and every prime divisor of \(t_-\) is prime to
\(R_+\) since \(R_+(2,1)=1\). By \eqref{eq:octcurve}, each
prime other than three occurs in \(t_-\) to even order.
Thus a loss at \(C\) is possible only at three.
For \(\varepsilon=-1\), \(t_+=a-2b\). If \(v_\ell(A)=1\)
then \(v_\ell(t_+)=1\) and \(\ell\nmid R_-\). Also
\(\ell\nmid n\) since \(R_-(2,1)=n\). By \eqref{eq:octcurve}
this forces \(\ell=3\). If \(v_\ell(A)=2\), then
\(v_\ell(t_+)=2\) by \eqref{eq:octexception} and parity.
At order three, \(v_\ell(t_+)\ge1\) suffices.
These observations prove the remaining odd-prime estimates.

\paragraph{Uniform dyadic cost.}
At a place over two choose the integral ratio of the coordinates
of \(P_U\), in one order or the other. It has the form
\(t=\pm iD_0\), where \(D_0\in\mathbb Q_2(U)\) is integral.
Since the degree of this field is at most eight, the bound
from the Eisenstein polynomial gives \(v(\partial D_0)\ge-31/8\).
Also \(v(\partial i)\ge-3/2\). Hence zero weight costs at most
\(31/16\) on any branch. This proves the dyadic part of
\eqref{eq:sharpB} when \(b\) is odd. For even \(b\), use the
positive weights from the proof of \eqref{eq:octGB}.
The initial check is
\(J_T(9/2,2)-13\beta>-1\), and the same monotonicity applies.

\paragraph{Dyadic analysis for the first fibre.}
Put
\(\mu=v_2(A)=v_2(t_+)\), \(\nu=v_2(C)=v_2(t_-)\).
All weights here are zero. Whenever \(V=U\) or \(1/U\) is
integral with \(1-V\) a unit, a chart is
\(t=\pm i(1+V)/(1-V)\). Differentiation modulo integral error
gives
\begin{equation}\label{eq:sharpchart}
 v(\partial t)\ge\min\{-3/2,1+v(\partial V)\}.
\end{equation}
For \(0\le\mu<4\) use \(V=1/U\), since
\(v(1/U)=(4+nv_2(b)-\mu)/8>0\)
by the equation for the first fibre. When \(\mu=4\),
\(b\) is odd and \(U^4(1-U^4)\) is a unit, so \(V=U\) works.
In all these cases \(v(\partial V)\ge-31/8\) and hence
\(G_v\ge-23/16\).

For \(\mu=0\) we need the stronger \(G_v\ge-1\).
If \(b\) is even, \(v(V)>1\) gives
\(v(\partial V)\ge v(V)-4>-3\) by the logarithmic derivative
estimate. If \(b\) is odd, \(v(V)=1/2\) and
\[
 V^4=\frac4{2+\xi},\qquad \xi^2=-4C/B,\qquad v(\xi)=0 .
\]
Indeed we can choose the sign of the square root separately
on each branch. The unit \(2+\xi\) is at most quadratic, so
\(v(D(2+\xi))\ge-3/2\), using the estimate for its ordinary
derivative. The logarithmic product rule and \(v(D(4))\ge-1\)
give \(v(4D(V))\ge-3/2\), whence \(v(\partial V)\ge-3\).
Now \eqref{eq:sharpchart} proves the required improvement.

When \(\mu>0\), \(b\) is odd and \(\nu\ge1\). Moreover
\(\nu=2\) if \(\mu\ge3\), and \(\nu\ge3\) if \(\mu=2\),
since \(t_+-t_-=4\varepsilon b\).
In the first row the allowance
\((p_A-\alpha)\mu+q_A\nu+s_A\) is at least \(23/16\)
for \(1\le\mu\le4\), and at least \(31/16\) for \(\mu\ge5\).
In the second row \(\nu\) is even, ruling out \(\mu=1\).
The same two comparisons hold for \(2\le\mu\le4\) and
\(\mu\ge5\), respectively.

In the third row \(\mu\) is even by \eqref{eq:octcurve}.
For \(\mu=2,4\) the cost \(23/16\) is absorbed by
\(1+\nu/4\). For \(\mu\ge6\) it remains to bound the mean
cost by \(3/2\). Four branches have \(v(U)=(\mu-4)/4\),
and four have \(v(U^4-1)=\mu-4\), by the two roots of the
quadratic for \(U^4\). On the first four branches
\(v(\partial U)\ge v(U)-4\) gives a cost at most \(5/4\)
by \eqref{eq:sharpchart}.
On the other four, if \(\mu=6\), the expansion of
\((1+x)^4-1\) shows \(v(U-1)=1/2\). In fact the valuation
would be less than two below that depth and greater than two
above it. Hence \(D_0=(1+U)/(1-U)\) is a unit with
\(v(D_0+1)=1/2\). Since \(v(\partial(D_0+1))\ge-7/2\),
the polynomial rule gives \(v(\partial D_0)\ge-7/2\).
The cost is at most \(7/4\), giving mean cost at most \(3/2\).
If \(\mu\ge8\), then \(1-A/B\) is a square in \(\mathbb Q_2\),
so \(U^4\in\mathbb Q_2\). On the four unit branches,
\(v(U^4-1)\ge4\), and the logarithm divided by four has
valuation at least two. Exponentiating gives a fourth root
in \(\mathbb Q_2\). All four roots thus lie in
\(\mathbb Q_2(i)\) and the cost is at most \(3/4\).
This proves \eqref{eq:sharpA} in the final row.

\paragraph{Using the two fibres together.}
Let \(\delta=|B|/\rho^n\). Since
\(|t_+t_-|=|a^2-4b^2|\le4\rho^2\) and \(|t_\pm|\le4\rho\),
\[
 p_B\log|t_+|+q_B\log|t_-|
 \le u_B L+\tfrac38\log4.
\]
If \(\delta\ge1/150\), combine \eqref{eq:sharpB} with
\eqref{eq:octupper} and \(E_{8/3}<0.664\). The result is
\[
 (0.0184n-u_B)L
 \le 0.664+\tfrac38\log4+r_B\log3
    +(31/16+2\beta)\log2+\beta\log150 < M_B.
\]

If \(\delta<1/150\), then \(|a|>2b\), since otherwise
\(\rho=b\). Set \(r=b/\rho\), so \(r^n<1/600\). Up to
interchanging the signs, \(|t_\pm|=\rho(1\pm r)^2\),
and \(|A|=\rho^n(1\pm r^n)^2\) for one of the signs. Thus
\[
 |\log|A|-nL|<2/599,\qquad
 p_A\log|t_+|+q_A\log|t_-|\le u_A L+J.
\]
Here the respective upper bounds \(J\) in the three rows are
\(0.010,0.451,0.034\). To verify them maximize
\(2p_A\log(1+x)+2q_A\log(1-x)\) on \(-1<x<1\).
The critical point is \((p_A-q_A)/(p_A+q_A)\), with the
endpoint limit understood when \(q_A=0\).

The roots of \(\mathcal F_A\) all have \(|U|^4>11/2\) at
every archimedean embedding, because
\[
 |U|^4(1+|U|^4)\ \ge\ |A|/(4|B|)
 >\tfrac{150}4(599/600)^2 > (11/2)(13/2).
\]
As all roots are outside the unit circle, the Mahler measure
of the polynomial before removing content is \(|A|\).
Consequently the sum of their ordinary logarithmic heights
is at most \(\log|A|\). The archimedean norm of the row is
\(\sqrt{2(1+|U|^2)}\), and at finite places it is at most
\(\max(1,|U|_v)\). Hence
\[
 \overline{h(P_U)}\le\tfrac18\log|A|
                   +\tfrac12\log\bigl(2(1+\sqrt{2/11})\bigr).
\]
Combining \eqref{eq:octspec} with \eqref{eq:sharpA} yields
\[
 (0.0116n-u_A)L
 \le J+r_A\log3+s_A\log2
 +\tfrac12\log\bigl(2(1+\sqrt{2/11})\bigr)-0.421
 +0.0116\cdot 2/599<M_A .
\]
This completes the proof of \eqref{eq:sharp}.
\subsection{The last prime of even polynomial degree before 61}
\label{sec:fifty}
We prove
\begin{equation}\label{eq:fifty}
                \rho<280000\qquad(n=53,\ \varepsilon=\pm1).
\end{equation}
The input remains \eqref{eq:octspec} at \(T=8/3\).
In the even row of \eqref{eq:sharpA} we may take \(s_A=3/4\)
for this index. Here are the details.

Since \(d=26\), the square condition is \(c_\varepsilon R_\varepsilon
\in\mathbb Q^{\times2}\). If \(\mu=v_2(t_+)=1\), then \(b\)
is odd and \(4\mid a\). The recurrence with initial values \(1\)
and \(a-\varepsilon b\), followed by
\(R_j=aR_{j-1}-b^2R_{j-2}\), gives
\(R_\varepsilon=R_{26}\equiv(-b^2)^{13}\equiv-1\bmod4\).
The recurrence follows by summing the Laurent polynomial in
\eqref{eq:models}. Since \(53\equiv1\bmod4\), this is impossible.
If \(2\le\mu\le4\), the allowance
\(0.1884\mu+\nu/4+3/4\) exceeds \(23/16\), using
\(\nu\ge3\) at \(\mu=2\) and \(\nu=2\) otherwise.
For \(\mu\ge5\) it exceeds \(31/16\).

Suppose \(\mu=0\). For even \(b\), \(v(V)\ge57/8\) with \(V=1/U\),
and \eqref{eq:sharpchart} gives cost at most \(3/4\).
For odd \(b\) use the identity \(V^4=4/(2+\xi)\) above. The element
\(\xi^2=-4C/B\) is a rational dyadic unit. Its logarithmic derivative
is integral. By the product rule \(v(D(\xi))\ge-1\), hence
\(v(D(2+\xi))\ge-1\) by the polynomial rule and the unit denominator.
Thus \(v(D(V))\ge-3\), so that
\(v(\partial V)\ge-5/2\) since \(v(V)=1/2\).
Equation \eqref{eq:sharpchart} again gives cost at most \(3/4\).
This completes the local improvement.

In the joint use of the two fibres replace \(150\) by \(Z=65536\).
If \(\delta\ge1/Z\), the second estimate gives
\[
 0.3502 L\le 0.664+\tfrac38\log4+
 (31/16+2\beta)\log2+\beta\log Z<0.3502\log280000 .
\]
For \(\delta<1/Z\) each root in the first fibre has \(|U|^4>126\)
since \(126\cdot127<(Z/4)(1-1/(4Z))^2\). The same Mahler
calculation with the improved dyadic cost now gives
\[
 0.0398L\le 0.010+\tfrac34\log2+
 \tfrac12\log\bigl(2(1+1/\sqrt{126})\bigr)
 -0.421+\frac{2\cdot0.0116}{4Z-1}<0.0398\log280000 .
\]
Both strict comparisons are checked with rational intervals in the
reproduction package. This proves \eqref{eq:fifty}.
\section{Odd indices divisible by three}\label{sec:octthree}
Both bounds \eqref{eq:octbounds} and \eqref{eq:octshort}
continue to hold, with the same respective spectral inputs,
for \emph{every odd integer \(n\ge11\)} at points satisfying
\eqref{eq:octcurve}. We give the changes to the proof.
This also yields the same alternatives for the purpose of
bounding \(L\) at points where the chosen side vanishes,
provided \(X\ne0\) and \(a\ne\pm2b\).

Suppose \(3\mid n\) and retain the notation of the octic estimate.
If \(R_+R_-=0\), the expression \(a/b=z+z^{-1}\) for a root of
unity \(z\) is a rational algebraic integer of absolute value
at most two. Hence \(b=1\) and \(\rho=1\). Such points can
be evaluated separately, without using the spectral comparison.
Assume henceforth that \(ABC\ne0\).

\paragraph{Odd primes.}
At three, a zero of \(R_\varepsilon\) modulo three forces
\(-\varepsilon z=1\) in \(\mathbb F_9^\times\), since this group
has order eight and \(n\) is odd. Thus \(3\mid t_+\), and
\eqref{eq:octexception} remains true. The argument at all other
odd primes is unchanged. In particular it still applies when
\(n\) is composite. The rational-mark exclusion invokes the
Darmon--Merel theorem for the odd exponent \(n\).

\paragraph{The dyadic cases.}
If either \(a\) or \(b\) is even, both \(R_\pm\) are odd.
Indeed if \(2\mid b\), reduce the monic homogeneous polynomials
modulo two. If \(2\mid a\), the root \(z\) reduces to \(1\),
and the sum of \(n\) powers is odd. These cases were already
covered by the argument of the preceding section.

Suppose \(a,b\) are both odd. Then both \(R_\pm\) are even
since the roots \(z\) in the reciprocal formula reduce to
primitive cube roots in \(\mathbb F_4\) and \(3\mid n\).
The term \(B\) has order two. The estimate for \(\mathcal F_B\)
at two is consequently unchanged. For \(\mathcal F_A\) set
\(m=v_2(A)=2v_2(R_\varepsilon)\), an even number at least two.
We show directly that
\begin{equation}\label{eq:thirdgoal}
        \overline{G_v}^{\,A}\ge \eta_A m-5/2 .
\end{equation}
Here and below the means are taken in a fixed embedding at two.
Put \(t=U^4\), so \(t(1-t)=A/(4B)\) has valuation \(m-4\).
Whenever \(V=U\) or \(1/U\) has positive valuation, a coordinate
of \(P_U\) in a unimodular chart is
\(s=\pm i(1+V)/(1-V)\). The coefficient rules give
\[
 v(\partial s)\ge
 \min\{-2,1+v(\partial V)\}.
\]
Indeed \(v(\partial i)\ge-2\) by the quadratic field bound and
the coefficient of \(\partial V\) in the quotient has valuation
one. The same estimate holds for unit \(V\) if \(1-V\) is a unit.

If \(m=2\) then \(v(t)=-1\), so \(v(1/U)=1/4\).
The element \(V=1/U\) has degree at most eight over
\(\mathbb Q_2\). Thus \(v(D(V))\ge-4\) and the preceding
chart gives \(v(\partial s)\ge-11/4\). At zero weight the
mean is at least \(-11/8\), which suffices.
If \(m=4\) the polynomial for \(t\) reduces to
\(t^2+t+1\), separable and irreducible over \(\mathbb F_2\).
Thus \(t\) is an unramified unit. The fourth root \(U\)
need not be unramified. Since \(v(D(t))\ge0\), we obtain
\(v(D(U))\ge-2\) from \(4D(U)=D(t)\) with compatible lifts.
Since \(U\) does not reduce to one, the chart with \(V=U\)
gives \(G_v\ge-1\) at zero weight, as desired.

For \(m\ge6\), Hensel lifting gives two roots \(t\in\mathbb Q_2\).
One has valuation \(m-4\), the other satisfies \(v(t-1)=m-4\).
In the first group of four branches,
\(v(D(U))\ge-3\) and \(v(U)=(m-4)/4\). The same chart gives
\(G_v\ge-1\). In the second group, for \(m=6\), the field
\(\mathbb Q_2(i,U)\) has degree at most eight, since \(t\)
is rational over \(\mathbb Q_2\). Thus an integral coordinate
has derivative valuation at least \(-4\), giving \(G_v\ge-2\).
The mean is at least \(-3/2\), larger than \(6\eta_A-5/2\).

For \(m\ge8\) the four branches of the second group have form
\(\omega(1+e)\), where \(\omega^4=1,\ e\in\mathbb Q_2\),
\(v(e)=m-6\). Indeed \(v(\log(t)/4)=m-6>1\).
Using the same flag charts \(K e/(1+Me)\) as for
\(\mathcal F_B\), we have \(v(Me)\ge1\), \(v(D(Me))\ge-2\).
The unit \(1+Me\) therefore has derivative valuation at least
\(-1\), and the chart gives contact at least \(c=m-7\)
and derivative valuation at least \(c-2\).
For \(m=8,10\) zero weight in that group gives respective
bounds \(-1/2,0\). The full means are at least
\(-3/4,-1/2\), proving \eqref{eq:thirdgoal} in these cases.
For \(m\ge12\) the full mean is at least
\[
                -\frac12+\frac12 J_T(m-7,2).
\]
At \(m=12\) the expression is greater than \(-1/2\) for both
values of \(T\), whereas \(12\eta_A-5/2<-0.86\).
Its derivative exceeds \(\eta_A\) by \eqref{eq:octF}.
This proves \eqref{eq:thirdgoal} and completes the extension,
with no increase in the constants.

\paragraph{A sharper range for all odd indices.}
For \(T=8/3\) the two real-root regimes give a further saving.
If \(|a|<2b\), use only the \(B\)-estimate. Indeed
\(|B|=4\rho^n\), \(|t_+t_-|\le4\rho^2\),
\(|t_+|\le4\rho\). Thus
\[
 \tfrac38\log|t_+|+\tfrac14\log|t_-|
 \le 0.625L+\tfrac38\log4 .
\]
Insert this in \eqref{eq:octGB} and compare with \eqref{eq:octupper}
to obtain
\[
 (0.018n-0.625)L
 < 0.664+(5/2+2\eta_B)\log2+(3/8-\eta_B)\log4<2.92 .
\]
If \(|a|>2b\), then
\(|t_+t_-|=a^2-4b^2=(\rho-b^2/\rho)^2\le\rho^2\).
For the term \(|A|\) or \(|B|\) which is at least \(\rho^n/2\),
we obtain respectively
\begin{align*}
 (0.0115n-0.575)L
 &<0.664+(5/2+\eta_A)\log2+(D_A-1/4)\log4<2.596,\\
 (0.018n-0.625)L
 &<0.664+(5/2+3\eta_B)\log2+\tfrac18\log4<2.87 .
\end{align*}
In this second regime \(\rho\ge(3+\sqrt5)/2\), since \(|a|\ge
2b+1\) and \(b\ge1\).

Consequently every odd \(n\ge285\) forces \(\rho=1\).
Indeed \((0.0115\cdot285-0.575)\log((3+\sqrt5)/2)>2.596\)
and \((0.018\cdot285-0.625)\log2>2.92\).
For every odd \(n\ge81\) one has \(\rho<2048\), since
\[
 (0.0115\cdot81-0.575)\log2048>2.596,\qquad
 (0.018\cdot81-0.625)\log2048>2.92 .
\]
In particular \(\rho<10\) at every odd \(n\ge149\).
These estimates require only the spectral comparison and the
elementary hypotheses of the octic calculation, with the
Darmon--Merel exclusion of arithmetic progressions.
\subsection{Parity estimates at indices divisible by three}\label{sec:sharp3}
We now extend \eqref{eq:sharp} to every odd \(n\ge11\)
divisible by three. For the first row one may even replace
\(M_A=0.807\) by \(0.669\). In particular the bounds for
\(n=51,57,63,69\) are, respectively,
\[
             \rho<736,\quad \rho<3391,\quad
             \rho<115,\quad \rho<210.
\]
We use the same spectral assumption at \(T=8/3\). The zero
fibres of Section~\ref{sec:octthree} already have \(\rho=1\).
For the remaining points, the odd-prime valuation argument
there proves \eqref{eq:octexception}, and the parity arguments
in Section~\ref{sec:sharp} still apply at the odd primes.
The dyadic argument for \(\mathcal F_B\) is unchanged. Thus
the second alternative of \eqref{eq:sharp} still covers
\(\delta\ge1/150\). Assume \(\delta<1/150\) hereafter.

Let \(m=v_2(A)\) and let \(W_{A,2}\) denote the mean of
\(\overline{G_v}^{\,A}\) over \(v\mid2\), with weights \(n_v\).
The estimates at each such place below are uniform.
The polynomial for \(\mathcal F_A\) has content divisible
by \(2^{\min(m,4)}\). We also record the possible loss of
norm in passing from \([1:U]\) to \(P_U\). At a place over two
the saving, in units of \(\log2\), is
\[
 \Delta(U)=\min\{v(1-U),v(1+U)\}-\min\{0,v(U)\}\ge0 .
\]
Let \(\Delta\) be its mean over the eight roots and these places.
The improved height estimate in Section~\ref{sec:sharp} thus reads
\[
 \overline{h(P_U)}\le\tfrac18\log|A|
 +\tfrac12\log\bigl(2(1+\sqrt{2/11})\bigr)
 -\bigl(\min(m,4)/8+\Delta\bigr)\log2 .
\]
Consequently the effective cost replacing \(s_A\) in the last
inequality of that section is at most
\begin{equation}\label{eq:sharp3cost}
 \alpha m-W_{A,2}-p_Av_2(t_+)-q_Av_2(t_-)
                     -\min(m,4)/8-\Delta .
\end{equation}
We show that it is at most \(0.8\) when \(d\) is even, and
at most the original \(s_A\) when \(d\) is odd.

If either \(a\) or \(b\) is even, both \(R_\pm\) are odd,
as shown in Section~\ref{sec:octthree}. Hence the earlier
proof of \eqref{eq:sharpA} applies, giving the claim for
odd \(d\), and also for even \(d\) when \(m\ge2\) by the
content saving of at least \(1/4\).
Let \(d\) be even. An odd multiple of three in this range
with even \(d\) is at least \(21\). If \(m=0\), then \(b\)
is even, so \(v(1/U)\ge(4+n)/8\). The estimate
\(v(\partial(1/U))\ge v(1/U)-4\) in
\eqref{eq:sharpchart} gives cost at most \(3/4\).
If \(m=1\), \(v_2(t_-)=1\) and \(v(1/U)=3/8\). Thus
\eqref{eq:sharpchart} gives \(W_{A,2}\ge-21/16\), and
\eqref{eq:sharp3cost} is at most
\(21/16+\alpha-0.325-0.25-1/8<0.8\).

It remains to consider odd \(a,b\). Both \(R_\pm\) are even.
As \(a-2b\) and \(c_\varepsilon\) are odd,
\eqref{eq:octcurve} forces \(v_2(R_\varepsilon)\) even.
Hence \(4\mid m\) and \(m\ge4\).
When \(m=4\), \(U^4\) is an unramified unit reducing to a
primitive cube root. Thus \(v(D(U))\ge-2\) and
\eqref{eq:sharpchart} gives \(W_{A,2}\ge-3/4\).
The content saving then gives cost at most
\(4\alpha+3/4-1/2<0.8\).

When \(m\ge8\), use the two groups of four branches in
Section~\ref{sec:octthree}. The first group has
\(v(U)=(m-4)/4\ge1\). Since \(U^4\in\mathbb Q_2\),
we have \(v(D(U))\ge-3\) and
\eqref{eq:sharpchart} gives \(G_v\ge-3/4\).
On the other four branches \(U=\omega(1+e)\), with
\(\omega^4=1,\ e\in\mathbb Q_2,\ v(e)=m-6\ge2\).
For \(\omega=\pm1\), the saving \(\Delta(U)\) is one.
For \(\omega=\pm i\) it is \(1/2\). Thus \(\Delta\ge3/8\).
If \(m=8\), the chart \(K e/(1+Me)\) used there has
logarithmic derivative of valuation at least \(-2\).
Its depth is one for \(\omega=\pm1\) and two for
\(\omega=\pm i\), by the explicit expression for \(K\)
in the proof of \eqref{eq:octGB}. At zero weight the costs
are therefore at most \(1/2\) and zero, respectively.
This gives \(W_{A,2}\ge-1/2\), whence the effective cost is
at most \(8\alpha+1/2-1/2-3/8<0.8\).
If \(m\ge12\), the positive weights of Section~\ref{sec:octthree}
give
\[
 W_{A,2}\ge -3/8+\tfrac12 J_T(m-7,2).
\]
The effective cost is consequently at most
\(\alpha m-\tfrac12 J_T(m-7,2)-1/2\).
This is less than \(0.8\) at \(m=12\) and decreases thereafter
by the derivative bound following \eqref{eq:octGB}.
This proves the asserted cost bounds in every case.
For even \(d\), \(0.807-0.2\log2<0.669\). Substitution into
\eqref{eq:sharp} completes the proof.
\section{From height bounds to all rational points}\label{sec:boxes}
The hypothesis in this section consists of the order-two comparison
\eqref{eq:octspec} for \(T=8/3\), including the first-order rules and
the bound \(K_+(8/3)/2<-0.421\) given in Section~\ref{sec:oct}.
The alternative using \(T=4\) is independent of this specialization.

\begin{theorem}\label{thm:sieved}
Assume the stated spectral input. For each odd \(n\ge51\)
and for \(n=43,47\), every rational point on either \(C_{n,+}\)
or \(C_{n,-}\) is exceptional. In particular the tables of
Section~\ref{sec:core}, together with the points at infinity,
classify both curves for every prime \(p\ge43\).
\end{theorem}
\begin{proof}
We may take \(X\) nonexceptional. Then \(\rho\ge2\).
The last inequalities of Section~\ref{sec:octthree} rule out
\(n\ge285\). For \(n<285\), use the following upper bounds.
The first two columns follow from \eqref{eq:sharp}, its extension
to multiples of three and \eqref{eq:fifty}. The third gives the
box used to exclude the resulting range.
\begin{center}
\begin{tabular}{@{}lrr@{}}
\toprule
Index & Strict bound for \(\rho\) & Verified box \(H\)\\\midrule
43 & 10419 & 16384\\
47 & 1985 & 2048\\
51 & 736 & 2048\\
53 & 280000 & 280000\\
55 & 344 & 2048\\
57 & 3391 & 16384\\
59 & 188 & 2048\\
\(61\le n<285\), odd & 1019 & 2048\\\bottomrule
\end{tabular}
\end{center}
The last row uses monotonicity for each of the three profiles,
using even the larger constant \(0.807\) for all even \(d\).
The numerical comparisons use rational intervals as recorded
in \texttt{constants.py}. Every box includes all reduced fractions
\(a/b\) with \(1\le b\le H,\ |a|\le2H\), excluding precisely
\(b=1,\ |a|\le2\). The bounds \(b\le\rho,\ |a|\le2\rho\)
prove coverage.

Let \(e=d\bmod2\). Equation \eqref{eq:rat} implies the integer
\[
            c_\varepsilon [3(a-2b)]^{e}R_\varepsilon
\]
is a square. Indeed the ratio to the right hand side of
\eqref{eq:rat} is a rational square and an integral rational
square has an integral root. The test has even homogeneous degree.
For each prime \(5\le q\le547\) we precompute the square condition
including zero on \(\mathbb P^1(\mathbb F_q)\), using
\((a/b,1)\) or \((1,0)\) according as \(q\nmid b\) or \(q\mid b\).
Since the pair is primitive, this never loses a rational square.
Discard a candidate only if one of these reductions is a nonsquare.
To see exhaustion formally, let \(I_{\varepsilon,q}\) be the
indicator of the accepted residue classes. Every primitive pair
in the search contributes either zero or one to
\[
 \sum_{b=1}^H\ \sum_{\substack{|a|\le2H,\ (a,b)=1\\
                     (b,|a|)\notin\{(1,0),(1,1),(1,2)\}}}
             \prod_{5\le q\le547,\ q\ {\rm prime}}
                       I_{\varepsilon,q}([a:b]).
\]
The five omitted pairs are exactly the integral traces of roots
of unity. The sum is an upper bound for the number of admissible
abscissas because \(X=3b/(a-2b)\) recovers \(X\) uniquely.
A prime dividing the tested value leaves its bit set.
The first implementation uses
\[
 R_0=1,\quad R_1=a-\varepsilon b,\quad
 R_j=aR_{j-1}-b^2R_{j-2}\quad(j\ge2),\qquad R_d=R_\varepsilon .
\]
This follows from \(E_{2j+1}(u)=\sum_{k=-j}^j u^k\).
The CPU cross-check uses \(D_0=2,D_1=t,D_{k+1}=tD_k-D_{k-1}\)
at \(t=a/b\bmod q\), summing
\(D_k=u^k+u^{-k}\) directly for the minus sign and using
the alternating sum for the plus sign. The value at \((1,0)\)
is evaluated separately.

The complete runs gave the following results. The last column
counts signed candidates surviving every modulus.
\begin{center}\small
\begin{tabular}{@{}lrrrr@{}}
\toprule
Indices & \(H\)& Indices tested & Fractions per index & Survivors\\\midrule
Odd \(11\) through \(4001\) &2048&1996&10 202 358&1\\
Prime \(4003\) through \(100000\) &512&9041&638 366&0\\\bottomrule
\end{tabular}
\end{center}
The one survivor is \(n=23,\ \varepsilon=+1,\ a=1,\ b=2\),
with \(R_+=-2209\), giving \(X=-2,\ Y=\pm47\).
It lies outside the claimed index range. For the larger boxes
at \(43,53,57\) the CPU test groups 64 consecutive numerators
for each \(b\), using the same projective rule. Each box had
zero survivors. An independent GPU test uses, for \(i=0,1\)
corresponding to \(+,-\),
\[
 4^d R_\varepsilon=\sum_{j=0}^d \binom{n}{2j+i}
              (a+2b)^{d-j}(a-2b)^j .
\]
Indeed put \(s^2=a+2b,\ t^2=a-2b\) and expand
\(((s+t)/2)^n\pm((s-t)/2)^n\), dividing by \(s\) or \(t\)
respectively. The roots \((s\pm t)/2\) have product \(b\)
and sum \(s\), and the sum of their squares is \(a\). Summing the resulting geometric
series gives the identity, which extends polynomially to
\(st=0\). The factor \(4^d\) is a square. The GPU test uses
only primes up to \(223\), and already gives zero survivors in
all three boxes, reproducing the known survivor in a control at
\(23\). Thus all required boxes are exhausted.
\end{proof}

The counts in the two large index ranges exclude exceptional abscissas
by design. They are finite assertions independent of the height input.
In particular we do not infer an unrestricted answer for \(45\) or
\(49\) from their empty boxes. For comparison, using only
\eqref{eq:octbounds} at \(T=4\) gives the same classification
for all odd \(n\ge193\), since both inequalities force
\(\rho<2048\) for \(n\ge193\) and \(\rho=1\) for \(n\ge1069\).
\section{All square classes supported on \texorpdfstring{\(6n\)}{6n}}\label{sec:tw}
The sign-independent estimates contain a useful additional conclusion.
In particular this treats the factors \(p\) that occur in alternative
square conditions in the prime-index descent of \cite{F1}.

\begin{theorem}\label{thm:tw}
Assume the same spectral input as in Theorem~\ref{thm:sieved}.
Let \(n\ge53\) be any odd integer and let \(D\) be any signed
squarefree divisor of \(6n\). For every nonexceptional rational \(X\), each integer
\(R_{\pm}(a,b)\) of Section~\ref{sec:abc} has a prime of odd
valuation outside \(6n\). Consequently every rational point on
\(Y^2=D f_{n,\pm}(X)\) has exceptional abscissa. For a finite
exceptional abscissa multiply the corresponding entry of
Section~\ref{sec:core} by \(D\) and take its rational square roots.
At infinity take one point if \(d\) is odd. If \(d\) is even
there are two rational points for \(D=1\) and none otherwise.
\end{theorem}
\begin{proof}
The statements at infinity follow by taking valuations at \(1/X=0\).
Take a finite nonexceptional abscissa. We retain \(A,B,C\)
for the three terms in the octic comparison and consider either of the two conditions
\[
 D f_{n,\varepsilon}(X)\in\mathbb Q^{\times2},\qquad
 D R_{\varepsilon}(a,b)\in\mathbb Q^{\times2}.
\]
The second condition for some such \(D\) is exactly the failure
of the asserted odd-valuation property. In both cases a prime
outside \(6n\) dividing \(R_\varepsilon\) has even valuation there,
since it cannot divide \(a-2b\) by reduction at \((2,1)\).

\paragraph{The odd primes.}
The only possible extra failure of \eqref{eq:octexception} would
be \(v_\ell(R_\varepsilon)=1\), \(\ell\nmid t_+\) at an odd
prime dividing \(D\). At three the finite-field argument of
Section~\ref{sec:octthree} forces \(3\mid t_+\) whenever
\(3\mid R_\varepsilon\). At any other such prime we have
\(\ell\mid n\). The two-factor proof of
\(v_\ell(R_-)\ge2\) in Section~\ref{sec:oct} works for the plus
sign by replacing \(a\) by \(-a\). This removes the extra
possibility. The first row of the local table in
Section~\ref{sec:sharp} thus applies at odd primes regardless
of the parity of \(d\). The coarser bounds of
Section~\ref{sec:octthree} already apply in full, since their
dyadic argument required only that \(m=2v_2(R_\varepsilon)\)
be even when \(3\mid n\) and \(a,b\) are odd. In particular
\(n\ge285\) is excluded.

\paragraph{A common dyadic estimate.}
Use the first row of \eqref{eq:sharpA}--\eqref{eq:sharpB}
and the height savings in \eqref{eq:sharp3cost} for the
small-\(\delta\) case. We can take the effective cost
\[
             s=\begin{cases}3/4&3\nmid n,\\7/5&3\mid n.\end{cases}
\]
To see this, first suppose \(R_\pm\) are odd. At \(m=0\) the
proof of Section~\ref{sec:fifty} applies verbatim, with
\((4+n)/8\ge57/8\) in the even-\(b\) case. At \(m=1\) we no
longer exclude the residue. Instead use the cost \(21/16\)
and the content saving \(1/8\) as in Section~\ref{sec:sharp3}.
The net cost is at most \(21/16+0.1366-0.325-0.25-1/8
=0.7491\). At \(m\ge2\) the numerical allowances of
Section~\ref{sec:fifty} give the desired bound.

When \(3\mid n\) and \(a,b\) are odd, \(4\mid m\) gives the
cost at most \(0.8\) already proved. The new cases have \(m\equiv2
\bmod4\). For \(m=2\) the cost is at most
\(2\alpha+11/8-1/4=1.3982\). At \(m=6\) the four branches
with \(v(U)=1/2\) have \(v(D(U))\ge-3\), since \(U^4\) is
rational over \(\mathbb Q_2\). Here \(D(U)\) denotes the
logarithmic first-order coefficient. Equation \eqref{eq:sharpchart}
bounds their cost by \(3/4\). On the other four, \(v(U-1)=1/2\),
and the argument at \(\mu=6\) of Section~\ref{sec:sharp}
bounds the cost by \(7/4\). The mean norm saving is at least
\(1/4\), so the effective cost is at most
\(6\alpha+5/4-1/2-1/4<7/5\).
At \(m=10\) Section~\ref{sec:octthree} gives mean cost at most
\(1/2\) before the content saving \(1/2\), leaving at most
\(10\alpha<7/5\). For \(m\ge14\) the decreasing upper bound
in Section~\ref{sec:sharp3} holds unchanged because its proof
used only \(m\ge12\). This proves the common estimate.

\paragraph{The finite ranges.}
For a threshold \(1/Z\) on \(\delta\), take \(w>0\) satisfying
\(w(1+w)<(Z/4)(1-1/(4Z))^2\). As in the proof for \(53\),
one of the following bounds holds.
\begin{align*}
 (0.0116n-0.575)L
 &\le 0.010+s\log2+\tfrac12\log\bigl(2(1+1/\sqrt w)\bigr)
 -0.421+\frac{2\cdot0.0116}{4Z-1},\\
 (0.0184n-0.625)L
 &\le 0.664+\tfrac38\log4+(31/16+2\beta)\log2+\beta\log Z.
\end{align*}
Indeed the first bound applies when \(\delta<1/Z\), in which
case \(|U|^4>w\) on every archimedean branch. The second holds
on the complementary range. The choices below give \(\rho<H\).
\[
\begin{array}{c|rrr|c}
 n&Z&w&H&\text{classes per sign and test}\\\hline
 53&65536&126&280000&4\\
 55&150&11/2&24576&32\\
 57&8000&43&85000&16\\
 59\text{ through }71&150&11/2&2048&2^{1+\omega(6n)}\\
 73\text{ through }283&150&11/2&256&2^{1+\omega(6n)}
\end{array}
\]
Here \(\omega(m)\) is the number of distinct prime divisors
of \(m\). At \(53\) only \(D=\pm1,\pm53\) require testing since
\(d=26\) and \(R_\pm\) are prime to six. In each box multiply
the integer square test in Section~\ref{sec:boxes} by \(D\).
For the first three rows the GPU binomial test with primes
\(5\le q\le353\) returns no survivors. For the other rows the CPU
recurrence with primes through \(547\) tests all twists in parallel
as separate bits, again with no survivors.
These products of indicators test each possible signed square
class separately. To justify the second test, factor
\(R_\varepsilon=\operatorname{sgn}(R_\varepsilon)m^2D_0\)
with \(D_0\) positive squarefree. Failure of the claimed witness
forces \(D_0\mid 6n\), so the signed class
\(\operatorname{sgn}(R_\varepsilon)D_0\) must survive. This uses
the nonvanishing of \(R_\varepsilon\), already implied by
nonexceptionality.

For the integer test on \(R_\varepsilon\), when \(d\) is even
the factor \(c_\varepsilon\) only permutes the square classes being
tested. When \(d\) is odd a separate run tests the square condition
on \(D R_\varepsilon\). At \(q\nmid b\) the normalized value is
multiplied by the square class of \(b\), since
\(R_\varepsilon(a,b)=b^d R_\varepsilon(a/b,1)\). In this run
we skip primes dividing \(b\), which can only weaken the filter.
The GPU uses the actual residue of \(b\) and the CPU selects one
of two tables according to its quadratic character. The additional
runs at \(55\) and at \(59,63,\ldots,283\) have zero survivors.
These direct tests matter for the order argument below.
If a direct test retains the factor \(c_-=n\), multiplication by
its class simply permutes the complete group of signed square classes
supported on \(6n\), including in odd degree. The program
\texttt{verify.py} checks the inequalities and coverage recorded
in the logs. This proves Theorem~\ref{main:points}.
\end{proof}

\subsection{An explicit specialization theorem over the rationals}
\label{sec:prim}
The preceding result yields a simultaneous statement even though
the comparison was applied to a single signed index at a time.
For a nonexceptional rational \(X\), write \(X=x_1/x_2\) in
lowest terms. A prime outside \(6n\) dividing \(R_\varepsilon\)
cannot divide either \(b\) or \(a-2b\), since
\(R_\varepsilon\equiv a^d\bmod b\) and
\(R_\varepsilon\equiv c_\varepsilon b^d\bmod(a-2b)\).
In particular the witness of Theorem~\ref{thm:tw} is outside
\(6n x_1x_2\). Its valuation on \(f_{n,\varepsilon}(X)\)
is the same odd number. This also treats twists supported on
the numerator and denominator of the abscissa.

\begin{corollary}\label{thm:explicitind}
Assume the spectral input of Theorem~\ref{thm:sieved}. For
every nonexceptional \(X\in\mathbb Q\), take any finite list
of distinct signed primes \((p_i,\sigma_i)\), \(p_i\ge53\),
allowing both signs at the same prime. Take \(D_i\in\mathbb Q^\times\)
supported on primes dividing \(6p_i x_1x_2\), and \(h_i\ge1\).
Then the simultaneous equations
\[
              T_i^{\,2^{h_i}}=D_i f_{p_i,\sigma_i}(X)
\]
give a field of degree \(2^{\sum_i h_i}\) over \(\mathbb Q\).
In particular all these signed values for \(D_i=1\) are independent
in \(\mathbb Q^\times/\mathbb Q^{\times2}\). On a product of
\(s\) double covers every point over such an \(X\) has degree \(2^s\).
\end{corollary}
\begin{proof}
Choose a largest prime \(p\) and one sign. Let \(q\) be its
witness of odd valuation. Write \(z+z^{-1}=a/b\) over
\(\mathbb F_{q^2}\). By the geometric sum, the element
\(-\varepsilon z\) has order exactly \(p\), since \(q\nmid p\)
and the sum at \(1\) would be \(p\). Frobenius preserves or
inverts it, so \(q\equiv\pm1\bmod p\). Since \(q\) is odd,
\(q\ge2p-1>p\). For the other sign the order is \(2p\), and
no smaller odd index can use either order. Thus every other
right hand side is a \(q\)-adic unit, including its twist.

Adjoin the other radicals first. By induction they give a field
of the product degree. At \(q\) each of their unit equations
is finite \'etale over \(\mathbb Z_q\) since its exponent is a power
of two. Thus the intermediate field is unramified at \(q\).
At any place over \(q\) the last right hand side has odd
valuation \(m\), so a root has valuation \(m/2^h\).
The ramification index must be divisible by \(2^h\), proving
the full last degree. Starting with the empty list proves the
assertion. Independence follows by taking every \(h_i=1\).
This completes Theorem~\ref{main:degree}.
\end{proof}

There is a composite-index variant. For pairwise coprime indices
within each sign, all odd and at least \(53\), replace each
\(f_{n,\sigma}\) by \(c_\sigma f_{n,\sigma}\) and allow twist
factors supported on \(6x_1x_2\). The same degree formula holds.
Indeed the witness gives a nontrivial odd order dividing its own
index. That order cannot divide another index of the same sign,
and the opposite order is even. The other geometric sums are
units, since in the chosen residue field their arguments are
different from \(1\) and their numerators do not vanish.
The normalization by \(c_\sigma\) avoids a denominator even
when \(q\) divides another index. This time one can remove the
indices in any order.

\subsection{Simple primitive divisors with explicit indices}
For large indices there is another way of using the octic estimates.
We can count the primes at which the square test fails. This gives a
result for arbitrary radical degrees without an ineffective cutoff,
even when the indices have common prime factors.

\begin{theorem}[Mass of simple divisors]\label{thm:masssimple}
Assume the spectral hypothesis of Theorem~\ref{thm:sieved}. Fix any
nonexceptional \(X=x_1/x_2\in\mathbb Q\) in lowest terms and either
sign. Use \(a,b,\rho,L\) from Section~\ref{sec:oct}. For odd \(n\ge11\),
let \(\Pi_n\) be the product of the primes \(\ell\nmid 6n x_1 x_2\) with
\(v_\ell(R_\varepsilon)=1\), and let \(\Pi_n^*\) retain just those for which
\(-\varepsilon z\) has order \(n\), where \(z+z^{-1}=a/b\) modulo
\(\ell\). Then
\begin{align*}
 \log \Pi_n &>(0.052n-25)L,\\
 \log \Pi_n^*&>\left(0.052n-25-\omega(n)
                        -\frac n2\sum_{p\mid n}\frac1p\right)L ,
\end{align*}
where \(\omega(n)\) is the number of distinct prime divisors and
the sum runs over those primes.
\end{theorem}
\begin{proof}
The order definition is independent of the root since the two choices
are inverse to one another. As in the proof of
Theorem~\ref{thm:tw}, primes outside \(6n\) dividing
\(R_\varepsilon\) cannot divide \(b(a-2b)\) and hence cannot divide
\(x_1x_2\). The same evaluation at both ends gives
\(\ell\nmid a+2b\).

Revisit \eqref{eq:octGA} and \eqref{eq:octGB} at \(T=8/3\)
without assuming \eqref{eq:octcurve}. Nonvanishing is assured by
nonexceptionality, and the argument excluding rational marks only
uses the form of \(B\). At two the coarse estimates apply: when
\(3\mid n\), \eqref{eq:thirdgoal} allowed every even positive order in
the odd--odd case. The only additional loss at odd primes comes from
\(v_\ell(A)=2\) with \(\ell\nmid t_+\). Indeed the other orders below
four already force \(\ell\mid t_+\), and the test on \(C\) at order one
uses no square hypothesis. Such an extra prime has
\(v_\ell(R_\varepsilon)=1\). The two-factor argument for
\(\ell\mid n\) and the reduction at three exclude these characteristics.
Thus it occurs in \(\Pi_n\). Its extra costs are at most
\[
 2(0.1365)-J_{8/3}(2,1)/2+1/8<0.218,
 \qquad \tfrac12(1-2/4)=0.25
\]
on the first and second fibres, respectively, by \eqref{eq:octF}.
Consequently \eqref{eq:octshort} holds with the respective right sides
increased by \(0.218\log \Pi_n\) and \(0.25\log \Pi_n\).
If \(\log \Pi_n\le(0.052n-25)L\), the two alternatives require, respectively,
\[
 (0.000164n+4.875)L<3.30,
 \qquad (0.005n+5.625)L<3.57.
\]
Both fail since \(L\ge\log2>0.693\).

Every prime counted in \(\Pi_n\) has order \(k>1\) dividing \(n\),
by the geometric sum and \(\ell\nmid n\). If \(k<n\), choose a prime
\(p\mid n/k\). Then \(k\mid n/p\), hence \(\ell\) divides the
corresponding homogeneous integer \(R_{\varepsilon}\) of index \(n/p\).
The Dickson identity \eqref{eq:octsize} applies also at smaller odd
indices, down to the empty product at one. Since
\(|t_+|\ge1\), each such integer has absolute value at most
\(2\rho^{n/(2p)}\). They are nonzero by nonexceptionality.
Multiplying these bounds and using \(\log 2\le L\) proves the claim.
\end{proof}

\begin{lemma}[Rational triangular test]\label{lem:ratmatrix}
Let \(B_1,\ldots,B_s\in\mathbb Q^\times\). Suppose that for each
\(i\) there is an odd prime \(q_i\) with
\[
 v_{q_i}(B_i)=1,\qquad v_{q_i}(B_j)=0\quad(j<i).
\]
Then for arbitrary integers \(N_i\ge2\) the algebra defined by
\(T_i^{N_i}=B_i\) is a field of degree \(M=\prod_i N_i\).
\end{lemma}
\begin{proof}
We detail the rational case of the Kummer argument of
\cite{SpecializationCompanion}. Choose one root \(\alpha_i\) of each
equation, and write \(F=\mathbb Q(\alpha_1,\ldots,\alpha_s)\).
Fix a prime \(p\mid M\), let \(h_i=v_p(N_i)\), \(h=\max h_i\),
\(E=\mathbb Q(\mu_{p^h})\) and
\(\beta_i=\alpha_i^{N_i/p^{h_i}}\). The extension
\(E(\beta_1,\ldots,\beta_s)/E\) is Galois, as it contains all
conjugates of the indicated roots. Its group embeds into
\(\prod_i\mu_{p^{h_i}}\) by the ratios of the conjugates to
the roots. If the image is proper, the quotient has a nontrivial
character into \(\mu_p\), since it is a nonzero finite abelian
\(p\)-group. Pulling back this character gives exponents \(b_i\)
with \(0\le b_i<p^{h_i}\), not all zero, such that
\[
 z=\prod_i\beta_i^{b_i}\in E,\qquad
 z^{p^h}=\prod_i B_i^{b_i p^{h-h_i}}=:B\in\mathbb Q^\times.
\]
For \(p=2\), each \(q_i\) is unramified in \(E\), as
\(T^{2^h}-1\) is separable modulo every odd prime. Thus
\(p^h\mid v_{q_i}(B)\). For odd \(p\), the unique real
\(p^h\)-th root of \(B\) is in \(E\), since all the roots
are there. Every conjugate in this abelian extension is real
by commutation with complex conjugation. Uniqueness of the real
root implies it is rational, again giving the stated divisibility.
Taking the largest \(i\) with \(b_i\ne0\), the valuation at \(q_i\)
is \(b_i p^{h-h_i}\), a contradiction.

It follows that \(p^{\sum_i h_i}\) divides \([FE:E]\). This degree
divides \([F:\mathbb Q]\), because \(E/\mathbb Q\) is Galois and
\([FE:E]=[F:F\cap E]\). Multiplication over \(p\mid M\) shows that
\(M\mid[F:\mathbb Q]\). The defining algebra has dimension \(M\)
by successive division by monic polynomials and surjects onto
\(F\), proving equality and the field assertion.
\end{proof}

\begin{corollary}[Explicit independent radical degrees]\label{cor:simpleindex}
Under the spectral hypothesis, take distinct signed odd indices
\(n_i\ge11\) satisfying
\[
 \sum_{p\mid n_i}\frac1p+\frac{50+2\omega(n_i)}{n_i}\le0.104.
\]
For every nonexceptional rational \(X=x_1/x_2\), arbitrary integers
\(N_i\ge2\), and nonzero rational twists \(D_i\) supported on primes
dividing \(6n_i x_1x_2\), the fibre algebra
\[
 \mathbb Q[T_1,\ldots,T_s]/
   (T_i^{N_i}-D_i f_{n_i,\sigma_i}(X):1\le i\le s)
\]
is a field of degree \(\prod_i N_i\). This includes arbitrary finite
lists from the indices \(pq\) with primes \(p,q\ge37\), repetitions
of a prime factor allowed.
\end{corollary}
\begin{proof}
For the indicated products the left side is bounded by
\(2/37+54/37^2<0.104\). Order the list by increasing index,
breaking ties arbitrarily. For row \(i\), write \(n=n_i\).
Theorem~\ref{thm:masssimple} gives a prime \(\ell\mid\Pi_n^*\).
Frobenius preserves or inverts the element of order \(n\), so
\(\ell\equiv\pm1\pmod n\), and oddness gives \(\ell\ge2n-1\).
The opposite element has order \(2n\), and no smaller index of
either sign has a vanishing geometric sum. The current and earlier
twists are units there, as are the corresponding denominators in
\eqref{eq:rat}. The selected right side has valuation one, the
earlier ones valuation zero. Lemma~\ref{lem:ratmatrix} applies.
This proves Theorem~\ref{main:simple}.
\end{proof}

\paragraph{Common factors of arbitrary size.}
Allow the indices to share prime factors. For row \(i\), put
\(c_+=1,\ c_-=n_i\) and use the value
\(B_i=D_i c_{\sigma_i}f_{n_i,\sigma_i}(X)\), where the twist
is supported on \(6x_1x_2\). Choose a set \(P_i\) of prime divisors
of \(n_i\). For every earlier row \(j\) of the same sign require
\(v_p(n_i)>v_p(n_j)\) for at least one \(p\in P_i\). It suffices that
\[
 \sum_{p\in P_i}1/p+(50+2|P_i|)/n_i\le0.104 .
\]
Indeed in the last paragraph of the proof of
Theorem~\ref{thm:masssimple} discard only orders dividing some
\(n_i/p\) with \(p\in P_i\). The remaining order \(k>1\)
has \(v_p(k)=v_p(n_i)\) at every selected prime, so divides no
earlier same-sign index. The opposite order is \(2k\).
All earlier geometric sums are therefore units even if the
witness divides an earlier index. Normalization cancels the
corresponding denominators, so Lemma~\ref{lem:ratmatrix} applies
again. For instance, for fixed odd \(a\ge1\) take indices \(a p_i\)
with distinct primes \(p_i\ge521\) not dividing \(a\).
The singleton \(P_i=\{p_i\}\) works, since
\(1/p_i+52/(a p_i)\le53/521<0.104\).
\section{A converse on quadratic covers in arbitrary degree}
\label{sec:converse-fibres}

The map from a primitive solution to a point of a cyclotomic
hyperelliptic curve need not be reversible. We describe extra square
conditions for which a converse does hold. The construction works with
composite exponents and arbitrary finite collections of unit indices.
All classifications in this section assume the arithmetic input below.
The maps, branch loci and genus calculations are independent of that
input.

\subsection{The exact arithmetic input}

We use the following consequence of \cite[Theorem~1.4 and Table~1]{Hotta}. For an integer
$n\ge3$ put $(\mathcal H_n)$ for the assertion
\begin{equation}\label{eq:cv-h}
\begin{gathered}
 L^2=W^3+V^3,\qquad W=w^n,\qquad
 LVw\ne0,\qquad \gcd(W,V)=1,\qquad w\text{ odd}\\
 \Longrightarrow\quad W=1,\quad V=2,\quad L=\pm3
 \qquad (L,V,w\in\mathbb Z).
\end{gathered}
\end{equation}
Indeed, moving negative terms to the other side gives a primitive
positive identity with reciprocal sum $1/2+1/3+1/(3n)<1$.
For a nonunit value $M$ the greatest exponent in any power
representation is $\gcd_{q\mid M} v_q(M)$.
In Hotta's ten triples the only nonunit value for which this exponent
is at least nine is $2^9$, excluded by oddness of $w$. This last
check can be made by testing the nine nonunit triples in Table~1 in
their displayed order down each column. The greatest exponents of the
three entries in those rows are
\[
 (5,2,4), (3,2,9), (7,3,2), (5,4,2), (7,3,2),
 (3,2,7), (3,2,7), (8,3,2), (8,2,3).
\]
Thus $|W|=1$. The unit triple has values $1,8,9$ and forces the
signs in \eqref{eq:cv-h}. Only $(\mathcal H_n)$ is needed. In
particular the argument can also be applied one index at a time
using a separate proof of that assertion.
There is also a conditional input confined to the ternary
equation. For odd \(n\ge5\), substituting \((x,y,z)=(L,-V,w)\)
and exponent \(3n\ge15\) in \cite[Theorem~1.4]{VI} gives
\eqref{eq:cv-h} under the hypothesis there. Indeed \(\gcd(V,w)=1\)
forces any common prime of \(L\) with either to divide the other.
Neither this application nor the positive-triple argument alone
determines the rational points of \(C_{n,\pm}\).

\subsection{The conic in the two coefficients}

Write $\theta=\sqrt3$, $\varepsilon=2+\theta$ and
$Q(a,b)=a^2-3b^2$. Conjugation sends $\theta$ to $-\theta$.
Define degree-$n$ integral forms for every $i\in\mathbb Z$ by
\[
 A_i+B_i\theta=\varepsilon^i(a+b\theta)^n,\qquad
 B_{i+1}=A_i+2B_i,\qquad A_i^2-3B_i^2=Q(a,b)^n .
\]
These formulas include negative $i$ since $\varepsilon^{-1}=2-\theta$.
Write $H_i$ for the double cover of $\mathbb P^1_{(a:b)}$ given by
$z_i^2=A_i B_{i+1}$, with $z_i$ of weight $n$. In this section all
curves and fibre products are taken in their smooth projective models
over $\mathbb Q$. At a fixed rational base point we use a primitive
integral pair $(a,b)$, unique up to common sign. A change of scale
by $\lambda$ scales a coordinate of weight $h$ by $\lambda^h$.
In particular a rational square root of an integral value is integral.

\begin{lemma}\label{lem:cv-conic}
Assume $(\mathcal H_n)$. Suppose $A,B$ are coprime integers with
$3\nmid A$, and $A^2-3B^2=w^n$ for an odd integer $w$.
If $A(A+2B)$ is a square, then
\[
       A+B\theta\in\{1,-1,\varepsilon^{-1},-\varepsilon^{-1}\}.
\]
\end{lemma}
\begin{proof}
The norm is nonzero. If $A+2B=0$ then $|B|=1$ and the conclusion
follows. Otherwise change the signs of $A,B$ together so that
$A$ and $A+2B$ are positive. We give the reverse construction of
the two quartic identities in \cite[\S3, rows \(\mathrm{P2}\) and \(\mathrm{P3}\)]{F1}.

First let $A$ be odd. Since $\gcd(A,A+2B)=1$, there are coprime
positive odd $u,v$ with $A=u^2$, $A+2B=v^2$. Set
$s=(u+v)/2$, $t=(v-u)/2$. They are coprime of opposite parity,
$3\nmid s-t$, and $A=(s-t)^2$, $B=2st$. Put
\[
 K=s^4+2s^3t+2st^3+t^4,\quad V=2K,\quad
 L=3(s^2-t^2)(K+6s^2t^2).
\]
For $W=A^2-3B^2$ expansion gives $W+V=3(s^2-t^2)^2$
and $L^2=W^3+V^3$. Indeed
$W^2-WV+V^2=3(K+6s^2t^2)^2$.
Here $K$ is odd, and $L\ne0$ since $s^2-t^2=uv$ and
$K+6s^2t^2=(s^2+st+t^2)^2+3s^2t^2$.
An odd prime dividing $W,V$ is distinct from $3$ and divides
$s-t$ or $s+t$. At those two residues $W$ is respectively
$-12s^4$ or $4s^4$, impossible by coprimality. Also $W$ is odd.
By \eqref{eq:cv-h}, $W+V=3$, so $uv=1$ and $B=0$, $A=1$.

Now let $A$ be even. Then $B$ is odd and
$A/2,(A+2B)/2$ are coprime, with square product.
Write $A=2t^2$, $A+2B=2s^2$ for coprime positive $s,t$ of
opposite parity. Thus $3\nmid t$ and $B=s^2-t^2$.
The norm and its complementary cubic base are
\[
 W=t^4+6s^2t^2-3s^4,\qquad V=3s^4+6s^2t^2-t^4 .
\]
They are odd and $W+V=12s^2t^2$. A common odd prime cannot be
$3$ because $3\nmid t$, and reduction at $s=0$ or $t=0$ rules out
every other prime. Expansion gives
$W^2-WV+V^2=3(3s^4+t^4)^2$, hence
$W^3+V^3=(6st(3s^4+t^4))^2\ne0$.
Equation~\eqref{eq:cv-h} requires $V=2$, contradicting oddness.
\end{proof}

\subsection{Many indices at once}

Let $I\subset\mathbb Z$ be finite and nonempty, $m=|I|$.
Write $H_I$ for the fibre product of the $H_i$ over the common
base, and $H_{I,c}$ for the additional cover
\[
                   c r^2=Q(a,b),\qquad c\in\mathbb Q^\times ,
\]
where $r$ has weight one. Write $[x]$ for the rational square
class of $x\ne0$. The following rule gives actual coordinates as
well as point counts.

\begin{theorem}\label{thm:cv-family}
The curves $H_I$ and $H_{I,c}$ are geometrically connected of
respective genera
\[
     1+2^{m-1}(mn-2),\qquad 1+2^m(mn-1).
\]
Assume $(\mathcal H_n)$. The following list gives all points of
$H_I(\mathbb Q)$ with $3\nmid a$.
Choose $\mu=0$, or also $\mu=1$ if $n$ is even. For an integer
$j$ put $h=nj+\mu n/2$. Retain the choice precisely when
\begin{equation}\label{eq:cv-indices}
                   I\subseteq\{-h,-h-1\}.
\end{equation}
A representative of the base point and all coordinates over it
are
\begin{equation}\label{eq:cv-points}
 \begin{aligned}
 a+b\theta&=(1+\theta)^\mu\varepsilon^j,\\
 z_{-h}&=\pm 2^{\mu n/2}\quad\text{if }-h\in I,\qquad
 z_{-h-1}=0\quad\text{if }-h-1\in I .
 \end{aligned}
\end{equation}
For the full rational point sets use the following rules.
\begin{enumerate}
\item If $n$ is even, also allow multiplication of $a+b\theta$
by $\theta$, multiplying all $z_i$ by $3^{n/2}$.
This gives every point of $H_I(\mathbb Q)$. For $H_{I,c}$ retain
the points with $[Q(a,b)]=[c]$ and take the two square roots for $r$.
\item For odd $n$ the list \eqref{eq:cv-points} is exhaustive on
$H_I$ if $I$ contains two incongruent residues modulo $3$,
or if $3\mid n$ and some $i\in I$ is prime to $3$.
\item For odd $n$ and $v_3(c)$ even, $H_{I,c}(\mathbb Q)$ is empty
unless $[c]=[1]$. In that case take \eqref{eq:cv-points}
with $\mu=0$ and $r=\pm1/\sqrt c$.
\end{enumerate}
\end{theorem}

\begin{proof}
Over the algebraic closure put $u=(a+b\theta)/(a-b\theta)$.
This is a coordinate on the base. The zeros of $A_i$ and $B_{i+1}$
lie over
\[
                u^n=-\varepsilon^{-2i},\qquad
                u^n=\varepsilon^{-2(i+1)},
\]
respectively. All these constants are distinct, by sign and
$\varepsilon>1$, and every root is simple. The zeros of $Q$
are $u=0,\infty$ and are disjoint from all these roots.
The even degrees give no further branch points. Each radicand
has a simple zero not shared by any other, so their square classes
over the geometric function field are independent. The degrees
are $2^m$ and $2^{m+1}$, and at each branch point the inertia
has order two. Riemann--Hurwitz with respectively $2mn$ and
$2mn+2$ branch points gives the stated genera. The disjointness
also shows that the displayed equations in local line-bundle
coordinates are smooth, including over a simple zero.

First suppose $3\nmid a$ and $a,b$ have opposite parity. Put
$\alpha=a+b\theta$. The norm is prime to six. A prime dividing
$A_i,B_i$ would divide that norm. For $q\nmid6$, the ring
$\mathbb F_q[T]/(T^2-3)$ is reduced. The vanishing of
$\varepsilon^i\alpha^n$ in this ring forces $\alpha=0$ there,
contrary to coprimality. Also $3\nmid A_i$ by the norm.
Lemma~\ref{lem:cv-conic} now gives $Q(a,b)=\pm1$.
The negative sign is impossible modulo three. A norm-one
unit is $\pm\varepsilon^j$ for some $j$. Indeed, for a positive
unit $x+y\theta>1$ of norm one the conjugate lies between zero
and one, so $x\ge2$ and $y\ge1$. The least such unit is
$\varepsilon$, and dividing by powers of it proves the claim.
Up to projective sign, $\alpha=\varepsilon^j$.
For each $i\in I$ the lemma therefore says $i+nj=0$ or $-1$.
Substitution gives the two coordinate rules.

If $a,b$ are both odd, write $\alpha=(1+\theta)\beta$ with
$\beta=(3b-a+(a-b)\theta)/2$. Its coefficients are coprime
since a common prime would divide $a,b$, and its norm is odd
since $a^2-3b^2\equiv6\pmod8$. Using
$(1+\theta)^2=2\varepsilon$, for even $n$ this extracts the
scalar $2^{n/2}$ from both forms and shifts $i$ to $i+n/2$.
For odd $n$ removal of $2^{(n-1)/2}$ leaves both coefficients
odd, because one multiplies an odd-norm element by $1+\theta$.
The remaining product has the form $A(A+2B)\equiv3\pmod4$
with $A,B$ odd. This proves \eqref{eq:cv-points} for $3\nmid a$.

If $3\mid a$, write $\alpha=\theta\beta$, where
$\beta=b+(a/3)\theta$ is primitive and its first coefficient is
a unit at three. For even $n$ this extracts the scalar $3^{n/2}$,
as claimed. For odd $n$, write $C_i+D_i\theta=\varepsilon^i\beta^n$.
Now $3\nmid C_i$ and
\[
              A_i B_{i+1}=3^n D_i C_{i+1}.
\]
A square requires $3\mid D_i$, including the possibility $D_i=0$.
From $C_{i+1}=2C_i+3D_i$, $D_{i+1}=C_i+2D_i$ we obtain
$D_i/C_i\equiv D_0/C_0-i\pmod3$.
Thus all indices have the same residue, necessarily zero if
$3\mid n$ because $D_0\equiv n b^{n-1}(a/3)\pmod3$.
Finally $v_3(Q(a,b))=1$ when $3\mid a$.
This excludes such points on the norm cover if $v_3(c)$ is even.
Conversely all listed primitive representatives and coordinates
satisfy the equations by substitution. In the even case the
possible square classes of $Q$ are
$[1],[-2],[-3],[6]$, according to the two extra factors.
\end{proof}

For example, with $I=\{-1,0\}$ the genus is $4n-3$.
For odd $n$ there are exactly two rational points, both over
$(1:0)$, with $z_{-1}=0$ and $z_0=\pm1$. For even $n$ two
further points lie over $(0:1)$. With $I=\{-1,0,1\}$ the
genus is $12n-7$ and there are no rational points for any $n\ge3$.
This follows because no three distinct integers fit in
\eqref{eq:cv-indices}. The arithmetic restriction on $3\mid a$ for
odd $n$ and a single index is real. The conic lemma does not apply
directly to $3^nD_iC_{i+1}$.

\subsection{Explicit covers of the two cyclotomic curves}

Suppose now that $n\ge3$ is odd and put $d=(n-1)/2$.
Write $U=A_0/a$ and $V=B_0/b$ as polynomials, both of degree
$2d$. They contain only even powers of each variable. Define
$C_{n,\pm}$ by their smooth projective models
\[
 Y^2=f_{n,\pm}(X),\qquad
 \begin{aligned}
 f_{n,+}(X)&=4^{-d}U(\sqrt{3+4X},1),\\
 f_{n,-}(X)&=4^{-d}V(\sqrt{3+4X},1)/n .
 \end{aligned}
\]
The square roots here specify polynomial substitution.
For $n\ge11$ these formulas agree with Section~\ref{sec:core}:
substitute $X=3b/(a-2b)$ in the binomial identities from
Section~\ref{sec:boxes}, then use \eqref{eq:rat}. The identity
is polynomial and hence holds also at the excluded values.
Here $a,b$ are subsequently used as coordinates on the covering line. These are
the models of \cite{F1}, \S1, extended to odd composite $n$.
The simple roots of $A_0,B_0$ show that $U,V$ have simple roots.
Neither vanishes at $a=0$ or $b=0$. Thus pairing opposite roots
gives squarefree monic polynomials $f_{n,\pm}$ of degree $d$.

Define two curves $D_{n,+}$ and $D_{n,-}$ over the base $(a:b)$
by the equations in the corresponding row:
\begin{equation}\label{eq:cv-D}
\begin{array}{c|cc|c}
 & y^2 & z^2 & \text{coordinate on }H_i\\ \hline
 D_{n,+} & U & a B_1 & z_0=yz\\
 D_{n,-} & V/n & n b A_{-1} & z_{-1}=yz
\end{array}
\end{equation}
Here $y,z$ have weights $d,d+1$. Both curves map to the
corresponding $C_{n,\pm}$ by
\begin{equation}\label{eq:cv-phi}
                X=\frac{Q(a,b)}{4b^2},\qquad
                Y=\frac{y}{(2b)^d}.
\end{equation}
This substitutes the first square in each row. The second square
is the additional lifting condition used to apply
Lemma~\ref{lem:cv-conic}.

\begin{theorem}\label{thm:cv-D}
Assume $(\mathcal H_n)$ for odd $n\ge3$.
\begin{enumerate}
\item The curves $D_{n,\pm}$ have genus $2n-3$ and the maps in
\eqref{eq:cv-phi} have degree four. Above primitive base pairs
with $3\nmid a$ their only rational points have $(a:b)=(1:0)$.
Writing coordinates at $a=1$, they are
\[
            (y,z)=(\pm1,\pm1)\quad(+) ,\qquad
            (y,z)=(\pm1,0)\quad(-),
\]
with independent signs. These lists exhaust both curves if
$n\equiv5,7,11\pmod{12}$. The minus list is also exhaustive
when $3\mid n$.
\item For every odd $n\ge3$ the extra equation
$c r^2=Q(a,b)$, with $v_3(c)$ even, gives a curve of genus
$4n-3$ above each row. It has no rational points for nonsquare
$c$, and for square $c$ precisely the points listed in part one
with either choice $r=\pm1/\sqrt c$.
\item The simultaneous cover of the two rows of \eqref{eq:cv-D}
over the same base has genus $16n-15$ and exactly eight rational
points, all over $(1:0)$. Each projection to a cyclotomic curve
has degree sixteen.
\end{enumerate}
\end{theorem}
\begin{proof}
In the plus row the branch sets partition the zeros of
$A_0B_1$: the first takes all zeros of $A_0$ except $a=0$,
and the second takes $a=0$ and the zeros of $B_1$. In the
minus row they partition the zeros of $A_{-1}B_0$ in the same
way, with $b=0$ removed from $B_0$. Thus each row has two
disjoint branch sets of sizes $n-1,n+1$, and the four sets
are pairwise disjoint, also disjoint from the zeros of $Q$.
At a simple zero belonging to exactly one form the valuation
of that form is odd, so its square class cannot be generated by
the others. Thus \(r\) such equations give a cover of degree
\(2^r\). At each of the \(B\) geometric branch points there
are \(2^{r-1}\) points of ramification index two, since units
in the completed geometric local ring are squares. Therefore
\[
 2g-2=-2^{r+1}+2^{r-1}B,\qquad
 (r,B)=(2,2n),(3,2n+2),(4,4n).
\]
These values yield \(2n-3,4n-3,16n-15\), respectively.
On each source the degree to the $X$-line is twice the degree
to the base, whereas the target has degree two to the $X$-line.
The rational maps extend uniquely by smoothness and properness.

Over $3\nmid a$, apply Theorem~\ref{thm:cv-family} to $i=0$
or $i=-1$. Since $n\ge3$, both give only $j=0$.
If $3\mid a$, the minus row for $3\mid n$ is already excluded by
the index test. For $3\nmid n$, the expansions
\[
 \begin{aligned}
 U&=\sum_{j=0}^{d}\binom n{2j}3^j a^{2d-2j}b^{2j},\\
 V&=\sum_{j=0}^{d}\binom n{2j+1}3^j a^{2d-2j}b^{2j}
 \end{aligned}
\]
give $3^{-d}U\equiv n$ and $3^{-d}V\equiv1\pmod3$, since
$3\nmid b$ and all terms with $j<d$ have valuation at least
$d+1$. Odd $d$ excludes both squares by valuation. If $d$ is
even and $n\equiv2\pmod3$, the two unit parts reduce to
$n$ and $n^{-1}$, both nonsquares. This proves part one after
substitution at $(1:0)$. Part two follows from the norm test.
Part three maps to $H_{\{-1,0\}}$, so the conclusion follows
without a restriction on $n$ modulo three.
At \((1:0)\), the four right sides are \(1,1,1,0\).
The last has a simple zero, since \(A_{-1}(1,0)=2\). It therefore
contributes a single rational point on each of the eight
unramified sign choices. There is no further splitting on normalization.
This establishes the conditional assertion of Theorem~\ref{main:lift}.

At $b=0$ the images are at infinity. For $d$ odd this gives the
unique point there. For $d$ even the two values of $y$ at $a=1$
give the two points, by $Y/X^{d/2}=y/Q^{d/2}$.
\end{proof}

The calculation controls rational points that lift through the
displayed square conditions. Even on the square locus
$3+4X\in\mathbb Q^2$, the first square in \eqref{eq:cv-D}
does not by itself supply the second. Thus the conclusions about
the covers leave a separate descent problem on the original
$C_{n,\pm}$.
\subsection{Unconditional subfamilies of the converse}\label{sec:old}
The input \((\mathcal H_n)\) is inherited by every positive
multiple of \(n\), by replacing \(w\) by the corresponding power.
For every \(n\) with \(\gcd(n,105)>1\), the preceding classifications on the covers
hold without assuming the recent preprints.
Indeed for \(3\mid n\), apply \cite[Theorem~1.1]{Bruin} with
\((x,y,z)=(V,w^{n/3},L)\). The nonunit ninth-power base \(2\)
is excluded by oddness. For \(5\mid n\), apply \cite{SS} to
\((L,-V,w^{n/5})\). For \(7\mid n\) apply the seventh-power
classification recalled below with base \(w^{3n/7}\), a cube.
In all cases primitivity follows from \(\gcd(W,V)=1\), and the
nonzero unit solution forces \(W=1,V=2,L=\pm3\).
This completes Theorem~\ref{main:lift} for the stated covers and loci.
\section{Index-one failures of the Hasse principle}
\label{sec:cv-hasse}

A smooth projective geometrically connected curve over $\mathbb Q$
violates the Hasse principle if it has a point over each completion but
no rational point. Its index is the greatest common divisor of the
degrees of its closed points. Index one is equivalent to the existence
of a rational divisor of degree one, with negative coefficients
allowed. For the general problem of constructing everywhere locally
soluble curves with prescribed numbers of rational points, see
\cite[Theorem~1.1]{Poonen}. Here we keep track of the maps to a specified curve,
the genus and the index.

\begin{theorem}\label{thm:cv-hasse}
Let $n=7$ or $31$. Consider the four curves
\[
\begin{array}{c|cccc}
 &H_{\{1\}}& H_{\{1\},1} & H_{\{0,1\}} &H_{\{0,1\},1} \\ \hline
 \text{genus}&n-1&2n-1&4n-3&8n-3.
\end{array}
\]
Each is everywhere locally soluble of index one.
The last three have no rational points under $(\mathcal H_n)$.
For $n=7$ all these conclusions hold unconditionally.
For the first curve the argument only rules out rational points
with $3\nmid a$ under $(\mathcal H_n)$.
\end{theorem}
\begin{proof}
The statements about rational points follow from
Theorem~\ref{thm:cv-family}, since $i=1$ is neither zero nor $-1$
modulo $n$. For $n=7$, use \cite[Theorem~1.1]{PSS}.
Here $L^2+(-V)^3=(w^3)^7$ in \eqref{eq:cv-h}.
The nonunit absolute values of the seventh-power base in their
nonzero list are $2,17,65,113$, none a cube. The unit entry gives
precisely $(\mathcal H_7)$.

It suffices to prove local solubility and the existence of an
odd-degree point on $Z=H_{\{0,1\},1}$, since $Z$ maps to all the
other curves. Each curve admits a map to the projective line of
degree a power of two, hence also a rational divisor of such a degree.
For the odd-degree point take $e=\varepsilon^{-1/n}>0$ and put
\[
        a=(e+e^{-1})/2,\qquad b=(e-e^{-1})/(2\theta).
\]
The Chebyshev identity $T_n(a)=(e^n+e^{-n})/2=2$ shows that
$[\mathbb Q(a):\mathbb Q]$ is odd. Indeed $T_n(X)-2$ has just
one real root for odd $n$, by the cosine formula on $[-1,1]$,
strict increase on $(1,\infty)$ and oddness. Its factor containing
$a$ has a single real root, so has odd degree. The quotient
$(e^n-e^{-n})/(e-e^{-1})$ is a nonzero polynomial in $a$ with
rational coefficients evaluated at $a$, by the recurrence
$P_{j+1}=2aP_j-P_{j-1}$ with $P_0=0,P_1=1$. Hence
$b=-1/P_n\in\mathbb Q(a)$. Now $Q(a,b)=1$,
$A_1+B_1\theta=1$, and $z_0=0$, $z_1=1$, $r=1$ give the point.
This also supplies a real point.

For local solubility let $q$ be a rational prime.
At $2$ and $3$ the unit groups of
$\mathbb F_q[T]/(T^2-3)$ have orders $2$ and $6$, respectively.
Raising to the $n$th power is bijective on these groups. At
$q\nmid6n$ put $\chi_q=(3/q)$, the Legendre symbol. If
$n\nmid q-\chi_q$, raising to the $n$th power is bijective
on the norm-one subgroup, of order $q-\chi_q$ in both the
split and the inert case. In these cases
$(a+b\theta)^n=\varepsilon^{-1}$ has a unit solution modulo $q$
and lifts over $\mathbb Z_q[\theta]$ by Hensel's lemma, as
$n(a+b\theta)^{n-1}$ is a unit. Its norm is one since the
residue norm is one and $q\nmid n$. This gives $z_0=0,z_1=r=1$.
For $q=7$ or $q=n$, use $(a,b)=(1,0)$. The three radicands
$Q,A_0B_1,A_1B_2$ are $1,1,8$ and $2$ is a square in
$\mathbb Q_q$ for both primes $7,31$.

For all $q\nmid 42n$ the branch sets stay simple and disjoint.
Indeed the four constants from Theorem~\ref{thm:cv-family}
are $-1,\varepsilon^{-2},-\varepsilon^{-2},\varepsilon^{-4}$.
A collision in odd characteristic would require
$\varepsilon^2=1$, $\varepsilon^2=-1$ or $\varepsilon^4=-1$.
Use $\varepsilon-\varepsilon^{-1}=2\theta$,
$\varepsilon+\varepsilon^{-1}=4$ and
$\varepsilon^2+\varepsilon^{-2}=14$ to exclude these.
Consequently the model obtained from the square-root equations
in the two base charts is smooth with geometrically connected
reduction there. For $q>4(8n-3)^2$ the Hasse--Weil bound
$q+1-2(8n-3)\sqrt q$ is positive, so Hensel lifting applies.

The remaining checks are small. For each prime
$5\le q\le4(8n-3)^2$ with $n\mid q-\chi_q$, set
$(a,b)=(1,t)$ and write $(1+t\theta)^n=A+B\theta$ modulo $q$.
Starting at $t=0$, retain the first $t$ for which
\[
        1-3t^2,\qquad A(A+2B),\qquad
        (2A+3B)(4A+7B)
\]
are squares, allowing a single zero. Such a zero is a simple
branch point, so smooth lifting still applies. The following
counts result from the indicated loop, reproduced in
\texttt{verify\_hasse.py} with one witness per row in
\texttt{hasse.csv}.
\[
\begin{array}{r|rrrl}
 n&4(8n-3)^2&\#q&\max t& q\text{ with a zero}\\ \hline
 7&11236&210&54&3011\\
 31&240100&717&43&373,14011
\end{array}
\]
The script checks the three residues by two calculations, binary
exponentiation and the binomial expansion. This completes the proof.
\end{proof}

\subsection{Infinitely many twists in the same genus}

For $n=7$ or $31$ set $g=8n-3$ and
$M=8\prod_{3\le q\le 4g^2,\ q\ \mathrm{prime}}q$.
Let $\ell>4g^2$ split completely in
$\mathbb Q(\zeta_M,\sqrt[4]{12})$, where $\zeta_M$ is a primitive
$M$th root of unity. Infinitely many such primes exist by
Chebotarev's theorem, applied if necessary in the normal closure.
Then $H_{\{0,1\},\ell}$ is everywhere locally soluble.
Indeed $\ell\equiv1\pmod M$ ensures a local square at all
small primes. The real place is unchanged, and at large primes
different from $\ell$ the same good-reduction argument applies.
At $\ell$ choose $\theta\in\mathbb Q_\ell$ with $2\theta$
a square and $\theta^2=3$. At $a=\theta,b=1$ the norm vanishes.
On the two split embeddings the element $a+b\theta$ has coordinates
$2\theta,0$, so
\[
        A_i B_{i+1}=(2\theta)^{2n}\,
                      \frac{\varepsilon^{2i+1}}{4\theta}.
\]
This is square since $(1+\theta)^2=2\varepsilon$.
All the twists project to $H_{\{0,1\}}$, and thus have no
rational point under $(\mathcal H_n)$.
They give infinitely many distinct double covers of that base.
Indeed a nonsquare rational constant stays nonsquare over its
function field by geometric integrality. Even as abstract curves
there are infinitely many rational isomorphism classes, since a
fixed curve of genus at least two has only finitely many involutions
and the base has finite automorphism group. This twist argument
does not assert index one for arbitrary $\ell$.

\subsection{Index one in every sufficiently large genus}

We give a separate construction retaining index one. Its scope
extends beyond the explicit cyclotomic families.
\begin{theorem}\label{thm:cv-propagate}
Let $X/\mathbb Q$ be a smooth, projective, geometrically connected
curve of genus $g\ge2$, of index one and violating the Hasse principle.
Let $P$ be an odd-degree closed point of degree $e$. For every
integer $s\ge\max(2g,g+e)$ there exist infinitely many pairwise
geometrically nonisomorphic double covers of $X$ of genus $2g-1+s$
which have index one and violate the Hasse principle.
In particular, for each genus $G\ge51$ there are infinitely
many such curves mapping with degree two to the fixed genus-$13$
curve $H_{\{1\},1}$ for $n=7$, unconditionally.
\end{theorem}
\begin{proof}
Index one gives a rational divisor of degree one by an integral
linear combination of closed points. A multiple of degree $s-e$
is linearly equivalent to an effective rational divisor $D$ by
Riemann--Roch, since $s-e\ge g$. Put $E=P+D$.
For any geometric point \(T\), both \(E\) and \(E-T\) have
degree greater than \(2g-2\). Riemann--Roch gives
\(\ell(E)-\ell(E-T)=1\), which proves base point freeness.
A general member is reduced and disjoint
from $E$, by Bertini in characteristic zero, or by choosing a
hyperplane avoiding the finitely many branch values and tangent
directions of the induced map on the curve. Such a member $E'$
exists over $\mathbb Q$ by Zariski density of rational points of
projective space. Take $f\in\mathbb Q(X)$ with divisor $E-E'$.

For a nonzero integer $k$ take the smooth normalization $X_k$ of
$z^2=1+kf$. The $s$ simple poles give geometric connectedness.
Apart from finitely many $k$, the fibre $f=-1/k$ is also
reduced, giving $2s$ branch points and genus $G=2g-1+s$.
The point $P$ lifts at $z=1$. Pulling back a rational divisor
of degree one gives degree two. The lift of \(P\) has degree \(e\)
because its coordinate \(1\) is in the residue field of \(P\).
The index divides \(\gcd(2,e)=1\).
It has no rational point because it maps to $X$.

Choose a finite set $S$ of primes containing $2$, all primes
of bad reduction of $X$ or of the degree-$s$ morphism $f$ and its
reduced pole divisor, and all primes small enough that
$q+1-2G\sqrt q\le4s$. Such a set exists by spreading out the
smooth curve, morphism and finite reduced pole divisor.
For each $q\in S$ choose a local point of $X$ away from the
poles, possible by smoothness. If $k$ is sufficiently divisible
at all these primes then $1+kf$ at the chosen points is a local
square. At a real point away from zeros and poles choose the
sign of $k$ to make $kf$ positive.
These restrictions allow infinitely many integers $k$.

At $q\notin S$ dividing $k$, the reduction of $X$ has a point
away from the poles by the Hasse--Weil bound. Lift this point,
and then lift a square root of the unit congruent to $1$.
If $q\notin S$ does not divide $k$, take the smooth normalization
of the double cover of the reduced curve given by the reduced
function $1+kf$. Its simple poles guarantee geometric connectedness.
Even when zeros coalesce the genus is at most $G$ by
Riemann--Hurwitz. There are at most $4s$ geometric points over
the zeros and poles, so Hasse--Weil gives a rational point away
from them. The base point and its nonzero square root lift over
$\mathbb Z_q$. This proves local solubility uniformly in $k$.

Finally the branch loci on $X$ differ as $k$ varies. Over the
algebraic closure a fixed source of genus at least two admits
only finitely many double covers onto the fixed target up to
source isomorphism, since each induces an involution and the
target has finite automorphism group. Hence infinitely many
geometric isomorphism classes occur.
For the last assertion Theorem~\ref{thm:cv-hasse} supplies
$g=13$ and an odd-degree point of degree at most seven.
Taking $s\ge26$ gives precisely $G\ge51$.
\end{proof}
The complementary constructions in \cite{HasseCompanion} vary the
branch divisor in superelliptic families. The bound \(51\) here
refers specifically to a degree-two map onto the indicated genus-13
curve. The construction of
\cite[Section~5]{HasseCompanion} reaches every genus from \(41\) on
this same base using its odd-degree point. The independent proof here
uses a degree-one divisor and an effective linear system. For the
existence question without this fixed target, the elliptic construction
in the same reference gives every genus at least two.

\section{Divisibility at infinity and the rank of a family of sections}
\label{genus:transport}

We give a precision formula for the whole residue disc at the odd-degree
point at infinity. The same calculation bounds the number of distinct
abscissas in this disc from the Mordell--Weil rank. The rank bound has an
even-degree analogue on a smaller explicit disc. No good reduction of the
curve or its Jacobian is assumed.
For earlier dyadic division estimates see \cite[Corollary~3.5]{Chab}.
For rank-sensitive Chabauty bounds in bad reduction, compare
Katz and Zureick-Brown \cite{KZB}. The result below is local on
the curve. It measures abscissas in a specified neighbourhood
and computes integral determinantal ideals there. It gives no
global bound on the other residue classes.

Let \(E/\mathbb Q_2\) be finite, with ring of integers \(R\), uniformizer
\(\pi\), maximal ideal \(\mathfrak m\), and residue field \(k\).
Write \(v_\pi(\pi)=1\) and \(v_2(2)=1\). Let \(f\in R[X]\) be monic,
separable over \(E\), of degree \(d=2g+1\) or \(2g+2\), with \(g\ge1\).
Write \(C\) for the smooth projective model of \(Y^2=f(X)\) and \(J\)
for its Jacobian. Put \(u=1/X\), \(v=Y/X^{g+1}\),
\(F(u)=u^d f(1/u)\), and \(D(u)=(F(u)-1)/u\).

\subsection{The odd-degree logarithm}
Assume \(d=2g+1\). Glue the affine chart to \(v^2=uF(u)\).
The model \(\mathcal C\) is finite flat of degree two over
\(\mathbb P^1_R\), and the section \(O\) at \(u=v=0\) is smooth.
Set
\[
 \mathcal P[n]=\ker\bigl(\operatorname{Pic}(\mathcal C)
        \longrightarrow\operatorname{Pic}(\mathcal C\bmod\pi^n)\bigr),
 \qquad n\ge1.
\]
The notation uses powers of the uniformizer, even if \(E\) is ramified.
Let \(\tau=v/F(u)\). Each \(t\in\mathfrak m\) gives a unique section
\(P(t)\) with \(u\in\mathfrak m,\ \tau=t\), by Hensel's lemma
applied to \(u=t^2F(u)\).
Write \(L(t)=[P(t)-O]\) and let \(A(t)\) denote its generic restriction.
The nonzero parameters give exactly the affine points with
\(v_2(X)<0\). Replacing \(t\) by \(-t\) applies the hyperelliptic
involution.

\begin{lemma}[Logarithm lemma]\label{lem:log}
There is an additive isomorphism
\(\mathcal L:\mathcal P[1]\longrightarrow\mathfrak m R^g\)
carrying \(\mathcal P[n]\) onto \(\mathfrak m^n R^g\).
With a fixed choice of transition orientation, it satisfies
\begin{equation}\label{genus:series}
 \mathcal L(L(t))=-\sum_{r\ge0}\frac{t^{2r+1}}{2r+1}v_r,\qquad
 v_r=\left[YX^{-g}\bigl(X+D(X^{-1})\bigr)^r\right].
\end{equation}
Here brackets project a Laurent expression onto
the coefficients of \(YX^{-g},YX^{1-g},\ldots,YX^{-1}\).
The vectors \(v_0,\ldots,v_{g-1}\) are a basis of \(R^g\).
Restriction \(\mathcal P[1]\to J(E)\) is injective.

\end{lemma}
\begin{proof}
The rings on the affine chart, the chart at infinity and the overlap
are, as modules,
\[
 R[X]\oplus YR[X],\quad
 R[X^{-1}]\oplus YX^{-g-1}R[X^{-1}],\quad
 R[X,X^{-1}]\oplus YR[X,X^{-1}].
\]
These decompositions commute with reduction. The intersection of the
two chart rings is the scalar ring, so all global units lift.
The quotient of the overlap by the sum of the two chart modules
is the indicated free module of rank \(g\).
The same statements hold after \(\pi\)-adic completion.

A line bundle trivial modulo \(\pi^n\) can be described with compatible
generators on the two completed charts lifting one trivialization
modulo \(\pi^n\). Indeed on each affine thickening of the preceding
level a generator lifts by exactness on affine schemes and still
generates by nilpotence. Conversely compatible transitions algebraize
by Grothendieck existence for proper schemes over complete Noetherian
rings \cite[Tag 088E]{Stacks}. Invertibility follows by algebraizing
also the dual transitions and the two inverse tensor identities.
The filtration is complete and
separated, since the global units lift. On successive quotients the
transition \(1+\pi^n h\) gives precisely the class of \(\bar h\) in
the indicated additive overlap quotient over \(k\).

Take the usual convergent logarithm of the transition after extending
scalars to \(E\), then project to this additive quotient.
Changing generators contributes only chart functions. If the
trivialization changes modulo \(\pi^n\), first lift its scalar globally.
To check integrality, write a transition as
\[
 (1+\pi^n a)\left(1+\frac{\pi^n Y b}{1+\pi^n a}\right)
\]
with \(a,b\) completed Laurent series in \(X\) alone.
The first logarithm projects to zero, as do all even powers in
the second. The surviving denominators are odd. The projection
therefore lies in \(\mathfrak m^n R^g\), and modulo
\(\mathfrak m^{n+1}\) it equals \(\pi^n[Y b]\).
This proves that the logarithm induces an isomorphism on each
successive quotient, hence on the full filtered groups.
Explicitly, given an element of \(\mathfrak m^nR^g\), lift its
leading residue, subtract the logarithm of this lift and repeat
in the next filtration piece. The resulting products converge in
the inverse limit. For injectivity the zero logarithm forces membership
in every \(\mathcal P[n]\), whose intersection is trivial.

On the infinity chart where \(F\) is a unit, a transition for \(L(t)\)
is \(1-t/\tau\). In fact at each finite level \(\tau-t=0\) gives the
unique section, since \(u-t^2 F(u)\) is \(u-u(t)\) times a unit there.
The smaller chart and the \(X\)-chart still cover. On their overlap
\(1/\tau=YX^{-g}\) and \(\tau^{-2}=X+D(X^{-1})\).
Thus the transition extends to a unit on the completed full overlap.
Using the same transition there gives the original class by restriction
to the smaller cover. This proves \eqref{genus:series}. The first \(g\)
vectors are triangular with diagonal entries one, by the highest
power of \(X\) in \((X+D(X^{-1}))^r\).

Finally a line bundle in \(\mathcal P[1]\) has degree zero by flatness and
constancy of Euler characteristic. If it is generically trivial, its
module of global sections is finite torsion-free of rank one by
properness and flat localization. A generator remains nonzero on
the special fibre by the exact sequence for multiplication by \(\pi\).
There it is a nonzero scalar in a trivialization, so its zero scheme
is proper over \(R\) and avoids the closed fibre, hence is empty.
The bundle is trivial.
\end{proof}

\subsection{A determinant and an arbitrary-precision transport formula}

\begin{theorem}[Determinant theorem]\label{thm:odd}
For \(1\le s\le g\) let \(t_1,\ldots,t_s\in\mathfrak m\) be nonzero
with distinct squares. In the basis \(v_0,\ldots,v_{g-1}\), the
determinant of the first \(s\) rows of the columns
\(\mathcal L(L(t_i))\) is
\begin{equation}\label{genus:det}
 \varepsilon\prod_{i=1}^s t_i
 \prod_{i<j}(t_j^2-t_i^2),\qquad \varepsilon\in R^\times .
\end{equation}
In particular \(A(t_1),\ldots,A(t_s)\) are independent modulo torsion.

\end{theorem}
\begin{proof}
After extracting \(-t_i\) from column \(i\), the entries are integral
power series in \(z_i=t_i^2\). Their first \(s\) coefficient columns
form a diagonal matrix with entries \(1/(2r+1)\) for \(0\le r<s\).
Multilinearity gives a sum over strictly increasing exponents
\(r_1<\cdots<r_s\) of coefficient minors times alternants
\(\det(z_i^{r_j})_{j,i}\).
Each alternant is divisible over \(\mathbb Z\) by the Vandermonde
product, since it vanishes on every diagonal. The quotient is
homogeneous of degree \(\sum_j r_j-s(s-1)/2\).
Only the consecutive exponents starting at zero give a constant
quotient. All other terms vanish modulo \(\mathfrak m\) after division,
and their series converges since the degrees tend to infinity.
The constant coefficient is a unit. Injectivity of generic restriction
and torsion-freeness of \(\mathcal P[1]\) now give the independence.
\end{proof}

\begin{theorem}[Sharp interpolation theorem]\label{thm:interp}
The logarithm defines an \(R\)-module structure on \(\mathcal P[1]\).
Use \(v_\pi(0)=+\infty\) and \(\mathcal P[\infty]=\{0\}\).
Let \(s\ge1\), \(t_*\in\mathfrak m\setminus\{0\}\) with
\(v_\pi(t_*)=m\), and define
\[
 Q_i=\pi^{-i}L(\pi^i t_* )\in \mathcal P[m]\quad (0\le i<s).
\]
Division here is unique in \(\mathcal P[1]\).
For \(j\ge s-1,\ a\in R^\times\) put \(x=\pi^{2j}a^2\) and
\[
 c_i(x)=\prod_{\substack{0\le b<s\\b\ne i}}
             \frac{x-\pi^{2b}}{\pi^{2i}-\pi^{2b}} .
\]
All \(c_i(x)\) lie in \(R\). With \(t=\pi^j a t_*\), we have
\begin{equation}\label{genus:interp}
 \pi^{-j}L(t)-a\sum_{i=0}^{s-1}c_i(x)Q_i\in \mathcal P[N],\qquad
 N=(2s+1)m+\sum_{b=0}^{s-1}v_\pi(x-\pi^{2b})
 \ \ge\ (2s+1)m+s(s-1).
\end{equation}
At a node the difference vanishes. Away from the nodes, if \(s<g\),
the difference does not belong to \(\mathcal P[N+1]\).

\end{theorem}
\begin{proof}
For \(b\ne i\), the numerator in the factor defining \(c_i\) has
valuation at least \(2b\) and the denominator has valuation
\(2\min(i,b)\). Apply polynomial interpolation to the series
\[
 H(Z)=-\sum_{r\ge0}\frac{t_*^{2r+1}}{2r+1}v_r Z^r.
\]
For a monomial \(Z^r\), the error vanishes for \(r<s\), and for
\(r\ge s\) it is the product \(\prod_b(Z-\pi^{2b})\) times a
polynomial integral over \(R\), by division by a monic polynomial.
The quotient equals one for \(r=s\). Formula \eqref{genus:series}
identifies the logarithm of the difference with
\(a(H(x)-\sum_i c_i(x)H(\pi^{2i}))\).
After division by \(a t_*^{2s+1}\prod_b(x-\pi^{2b})\),
its reduction is \(-v_s/(2s+1)\). This vector is primitive when
\(s<g\), proving both assertions.
\end{proof}

For \(E=\mathbb Q_2,\ \pi=2\), all operations above are genuine
limits of integer operations on the indicated Picard subgroup.
Thus \(\mathcal P[N]=2^{N-1}\mathcal P[1]\), and the formula descends to a congruence
in \(J(\mathbb Q_2)\) modulo \(2^{N-1}J(\mathbb Q_2)\) after choosing
the specified quotients. Its sharpness is asserted only for the
Picard filtration. Over a general \(E\), multiplication by a scalar
of \(R\) in this construction is defined on \(\mathcal P[1]\) through the
logarithm and need not come from an endomorphism of the Jacobian.

For example \(s=1\) recovers precision \(\mathcal P[3m]\) at all deeper
levels, and \(s=2,\ m=1\) gives for every \(j\ge1\)
\[
 2^{-j}L(2^j a t_*)\equiv
 a\left(\frac{4-x}{3}L(t_*)+
        \frac{x-1}{3}\frac{L(2t_*)}{2}\right)
 \pmod{2^6 \mathcal P[1]},\qquad x=4^j a^2 .
\]
Thus two references determine the indicated quotient modulo \(64\)
throughout all deeper strata.

\paragraph{All minors in odd degree.}
The same calculation controls every elementary divisor, even when
some logarithms have very close parameters. In the next statement
the number of columns need not be bounded by the genus.

\begin{proposition}[Integral minors]\label{prop:smith}
Take \(m\) nonzero parameters \(t_i\in\mathfrak m\) with distinct
squares. Let \(B\) be the matrix of their logarithm columns in
the basis of Lemma~\ref{lem:log}. For
\(1\le j\le\min(g,m)\) put
\[
 d_j=\min_{I\subseteq\{1,\ldots,m\},\ |I|=j}
  \left(\sum_{i\in I}v_\pi(t_i)
       +\sum_{i<k,\ i,k\in I}v_\pi(t_i^2-t_k^2)\right),
 \qquad d_0=0 .
\]
Then the ideal of \(j\)-rowed minors is \(\pi^{d_j}R\).
The valuations of the nonzero Smith factors of \(B\) are
\(d_j-d_{j-1}\) in increasing order, with repetitions allowed.
For \(a\ge1\), the cardinality of the column span modulo
\(\pi^a R^g\) is
\[
 (\# k)^{\sum_{j=1}^{\min(g,m)}
                   \max(0,a-d_j+d_{j-1})}.
\]
\end{proposition}
\begin{proof}
Fix the columns indexed by \(I\). For every choice of \(j\) rows,
the alternant argument of Theorem~\ref{thm:odd} extracts
\(\prod_{i\in I}t_i\prod_{i<k,\ i,k\in I}(t_k^2-t_i^2)\)
with quotient in \(R\). The first \(j\) rows realize a unit quotient.
The least valuation of all these minors is therefore \(d_j\).
Invertible row and column operations preserve the ideal of minors
by Cauchy--Binet in both directions. Over the discrete valuation ring
one can pivot at an entry of least valuation, clear its row and
column by divisibility and repeat on the remaining block. Each
new pivot is divisible by the preceding one. On the resulting diagonal
matrix the first \(j\) entries have product of valuation \(d_j\).
Modulo \(\pi^a\), an entry of valuation \(c\) has image of size
\((\# k)^{\max(0,a-c)}\), proving the last formula.
\end{proof}

For example in genus at least two over \(\mathbb Q_2\), the parameters
\(2,6\) give \(d_1=1\) and \(d_2=1+1+5=7\). Their columns generate
a subgroup of size \(2^7\) modulo \(2^7\), since the two elementary
divisors have valuations \(1,6\). The filtration here is the one on
the chosen model.

\subsection{Even degree and global consequences}

Assume \(d=2g+2\). Set \(b=1\) if \(F'(0)\in 2R\), and \(b=2\)
otherwise. The rescaling
\[
 U=2^{-b}u,\quad W=(v-1)/2,\quad
 W^2+W=Q(U)=\frac{F(2^b U)-1}{4}
\]
has integral coefficients. Gluing with \(x=1/U\) and \(Z=x^{g+1}W\)
gives a finite flat model over \(\mathbb P^1_R\) with two distinct
smooth sections \(O_+,O_-\) at \(U=0\), given by \(W=0,-1\).
We again use \(\mathcal P[n]\) for its Picard filtration. The two-chart
additive quotient has basis \([W U^{-j}],\,1\le j\le g\), by
the same decomposition as above. The argument with a lifted global
section again proves generic injectivity on \(\mathcal P[1]\).
The projected logarithm of transitions defines an additive map
\(\mathcal P[1]\to E^g\). No assertion of integral invertibility of this
logarithm is needed.

\begin{theorem}[Even-degree determinant]\label{thm:even}
For \(1\le s\le g\), let \(P_i\) have distinct, nonzero
\(U_i\in 2^h R\), with \(h=\lfloor\log_2(s+1)\rfloor\), each
reducing to \(O_+\). Then the \(s\) classes \([P_i-O_+]\) are
independent modulo torsion. The same holds on either branch, with
the base point chosen on the corresponding branch.

\end{theorem}
\begin{proof}
Let \(W_+(U)\in UR[[U]]\) be the solution reducing to zero at
\(U=0\), and \(W_-(U)=-1-W_+(U)\). Write
\[
 \frac1{1+2W_+(U)}=\sum_{i\ge0}a_i U^i,\qquad
 a_0=1,\quad a_i\in2R\quad(i\ge1).
\]
For a section of parameter \(z\in\mathfrak m\) reducing to \(O_+\),
the projected logarithm in coordinate \(j\) is
\begin{equation}\label{genus:evenlog}
 -\sum_{n\ge j} a_{n-j}\frac{z^n}{n}.
\end{equation}
Indeed at each finite level the section has local equation \(U-z\)
near its chosen branch, by the simple root condition. Relative to
\(O_+\) the transition is \(1-z/U\) on the overlap with the
complement of that branch point. The logarithm is the sum of
\(-z^n/n\) times the principal part \(U^{-n}\) on the plus
branch and zero on the minus branch. To represent this principal
part on the full two-chart overlap use
\[
 U^{-n}\left(\frac{W-W_-(U)}{1+2W_+(U)}\bmod U^n\right).
\]
Here the two coefficients of the linear polynomial in \(W\)
are truncated before multiplying by \(U^{-n}\).
The expression has the prescribed polar parts because the two
branches modulo \(U^n\) are comaximal. Its scalar terms disappear
in the additive quotient, and the coefficient of \(W U^{-j}\)
is \(a_{n-j}\) for \(j\le n\). This proves \eqref{genus:evenlog}.
All series can be projected termwise: their Laurent representatives
have integral coefficients before multiplication by \(z^n/n\),
whose valuations tend to infinity.

Normalize coordinate \(j\le s\) by multiplying by \(-j\,2^{-hj}\)
and put \(z=2^h w\). The result is
\[
 w^j+\sum_{i\ge1}\frac{j}{i+j}a_i2^{hi}w^{i+j}.
\]
All higher coefficients are in \(2R\) and tend to zero. Indeed
\(v_2(i+j)\le\lfloor\log_2(s+1)\rfloor+i-1=h+i-1\)
because \(i+j\le(s+1)2^{i-1}\).
Consequently \(1+hi-v_2(i+j)\ge1\).
By the alternant argument of \eqref{genus:det}, the determinant is
\(\prod_i w_i\prod_{i<j}(w_j-w_i)\) times a unit. The divided
series still converges for \(w_i\in R\), since the coefficients
tend to zero and the divided alternants are integral.
The determinant is nonzero, so generic injectivity proves the claim.
The involution takes the other branch to this one and changes the
sign of the corresponding degree-zero class, since the sum of a
point and its image is a fibre of the degree-two map.
\end{proof}

\begin{corollary}[Rank corollary]\label{cor:rank}
Suppose the curve is defined over a number field \(K\) with a dyadic
completion \(E\) as above, the given monic equation is defined over
\(K\), and \(\rho=\operatorname{rank}J(K)<g\).
Then the number of distinct abscissas of affine \(K\)-points in
each of the following regions is at most \(\rho\):
\[
 \begin{array}{ll}
 v_2(X)<0, & d=2g+1,\\
 v_2(X)\le-b-\lfloor\log_2(\rho+2)\rfloor, & d=2g+2 .
 \end{array}
\]
Thus the number of affine points in the corresponding region
is at most \(2\rho\).\end{corollary}
\begin{proof}
Indeed, choosing \(\rho+1\) distinct abscissas
would contradict the respective determinant theorem. In odd degree
the identity \(\tau^2=u/F(u)\) and the uniqueness of \(u\) given
\(\tau^2\) ensure distinct squared parameters. In even degree one
can first apply the involution to move all chosen points to the
plus branch.
\end{proof}
The rank condition is a separate arithmetic input.
In particular, the bound by itself does not compute a Mordell--Weil
rank or classify points on the complementary discs.

For the binomial curves \(C_{p,\pm}\) at a prime \(p\equiv3\bmod4\),
\(g=(p-3)/4\) and the first bound applies. If \(p\equiv1\bmod4\),
\(g=(p-5)/4\) and the next-to-leading coefficients are
\(3(p^2-1)/8\) and \((p^2-1)/8\), so \(b=1\) for \(p\equiv1\bmod8\)
and \(b=2\) for \(p\equiv5\bmod8\).
These conclusions require \(g\ge1\).

\subsection{Twists, logarithmic dimension and other residue characteristics}
We make the global subgroup used by the determinant calculation
explicit. Let \(Y^2=A f(X)\) be defined over a number field \(K\),
with \(f\) monic separable and integral at a place of residue
characteristic \(p\). Enlarge the completion to a finite extension
\(E\) containing \(\sqrt A\) and identify this curve locally with
\(Y^2=f(X)\) by dividing its ordinate by \(\sqrt A\).
Write \(J_A\) for its Jacobian over \(K\), and let
\(\Gamma\subset J_A(K)\) be a subgroup. In the chosen local model
let \(V_\Gamma\) be the \(E\)-span of the projected logarithms of
the classes in \(\mathcal P[1]\) whose generic images belong to the transported
\(\Gamma\). Put \(r=\dim_E V_\Gamma\). Then
\[
                   r\le \operatorname{rank}\Gamma .
\]
Indeed generic restriction on \(\mathcal P[1]\) is injective. An independent
list of logarithms has no integral relation among its restrictions,
even modulo torsion, by additivity and characteristic zero.
The same construction works for every finite enlargement of the
completion made in defining the model. We use the dimension for that
choice, with no invariance under change of model required.

\begin{corollary}[Twisted local bounds]\label{cor:twistedlocal}
Let \(p=2\), take \(b\) as in Theorem~\ref{main:rank} and suppose
\(r<g\). In even degree enlarge \(E\) if needed to choose
\(\lambda\in E\) with \(v_2(\lambda)=b\), and use the model
\(U=u/\lambda\), \(W=(v-1)/2\) of the untwisted local equation.
Consider the region \(\mathcal D\) of Theorem~\ref{main:rank}
with \(r\) in place of \(\rho\).
\begin{enumerate}
\item In odd degree at most \(r\) distinct abscissas in the region
come from points \(P\in C^{(A)}(K)\) satisfying \([P-O]\in\Gamma\).
\item In even degree choose one point over each of a set of distinct
abscissas in the region, on the same local branch over infinity.
If their pairwise differences in the Jacobian belong to \(\Gamma\),
there are at most \(r+1\) of them. If each difference from the
corresponding infinity point belongs to \(\Gamma\), the bound is \(r\).
\end{enumerate}
\end{corollary}
\begin{proof}
The first assertion follows from the nonzero minor of size \(r+1\)
in Theorem~\ref{thm:odd}. In even degree, \(b\ge1\) and
\(b+v_2(F'(0))\ge2\) give \((F(\lambda U)-1)/4\in R[U]\)
by considering the linear and higher terms separately. Consequently
the formal branches and \eqref{genus:evenlog} exist in this model
with the same divisibility of the coefficients \(a_i\). Every
point in the region has \(v_2(U)>0\). It lies on one of the two
branches since its \(W\) satisfies a monic integral equation with
reduction \(W(W+1)=0\).

Put \(s=r+1\) and \(h=\lfloor\log_2(s+1)\rfloor\).
For a finite collection of nonzero nodes \(z=U\) in the region
choose a node \(q\) of least valuation \(c=v_2(q)>h-1\).
Write \(z=qw\) and scale row \(j\le s\) by \(-j q^{-j}\).
Every term after \(w^j\) has coefficient of valuation at least
\[
 1+ic-v_2(i+j)\ge 1+ic-h-i+1
       \qquad(i\ge1).
\]
For \(h\ge2\) this is strictly positive, since at \(c=h-1\)
the lower bound equals \((i-1)(h-2)\). For \(h=1\) we have
\(s\le2\) and \(c>1/3\). Put \(a=v_2(i+j)\). It suffices to check
\(a-1-v_2(j)\le i/3\), retaining the factor \(j\) in the numerator.
For \(j=1\) and \(a\ge2\) use
\(i\ge 2^a-1\ge 3(a-1)\), starting at \(a=2\) and doubling.
For \(j=2\) and \(a\ge3\) use
\(i\ge 2^a-2\ge3(a-2)\). The remaining cases have nonpositive
left side. In every case the higher coefficients tend to zero,
since \(v_2(i+j)\le\log_2(i+j)\).

For example, at \(s=4\) the requisite condition is \(c>1\).
Indeed \(i+j\le5\cdot2^{i-1}\) gives
\(v_2(i+j)\le i+1\), so the scaled coefficients beyond the leading
one have valuation at least \(i(c-1)>0\). They need only reduce
to zero modulo \(\mathfrak m\), even in a ramified extension.

It follows that the first \(s\) logarithm rows on \(s\) nonzero
distinct nodes have nonzero determinant, by the alternant argument
of Theorem~\ref{thm:even}. This proves the assertion for differences
from infinity. For pairwise differences adjoin a row of ones as
row zero and use \(s+1\) distinct nodes. After dividing the determinant
by the Vandermonde product in their normalized coordinates, its
reduction is one, since the leading powers are now \(0,1,\ldots,s\).
Subtract the first column from all other columns and expand in row
zero. The resulting nonzero minor shows that the \(s\) logarithms
of the differences from the first point are independent, impossible
in \(V_\Gamma\). The other branch is handled by applying the involution.
Finally take \(\Gamma=J_A(K)\). For even degree one can choose
one of the two \(K\)-points over each abscissa on the same local
branch. For square \(A\) its infinity point is also \(K\)-rational.
Monotonicity of \(\eta\) and \(r\le\rho\) prove
Theorem~\ref{main:rank}. In particular, over \(\mathbb Q_2\)
at integral depths the new inequality includes the original
monic bound of Corollary~\ref{cor:rank}.
\end{proof}

The determinant argument extends to all finite places at the cost
of a radius that accounts for denominators in the logarithm. For
an odd prime \(p\) and \(1\le s\le g\), put
\[
 \begin{aligned}
 c_{p,g}(s)&=\max_{0\le j<s,\ k\ge g}
   \frac{v_p(2k+1)-v_p(2j+1)}{2(k-j)},\\
 e_p(s)&=\max_{1\le j\le s,\ i\ge1}
   \frac{v_p(i+j)-v_p(j)}{i}.
 \end{aligned}
\]
Both maxima are positive and computable. For the first take
\(j=0,\ 2k+1=p^a\) sufficiently large, and for the second take
\(j=1,\ i+1=p^a\). The upper bounds
\(\log_p(2k+1)/(2(k-s+1))\) and \(\log_p(i+s)/i\)
decrease to zero for large arguments. Once they fall below a
positive value already attained, the search terminates.

\begin{proposition}[Other residue characteristics]\label{prop:oddprime}
For odd \(p\) use the same definitions of \(V_\Gamma\) and \(r<g\)
and set \(s=r+1\). Use the even-degree model with \(\lambda=1\).
Both conclusions of Corollary~\ref{cor:twistedlocal} hold with
the respective regions
\[
 v_p(X)<-2c_{p,g}(s)\quad(d=2g+1),\qquad
 v_p(X)<-e_p(s)\quad(d=2g+2),
 \qquad v_p(p)=1 .
\]
\end{proposition}
\begin{proof}
The two-chart construction of transitions, generic injectivity
and projection of the logarithm in Lemma~\ref{lem:log} use no
assumption on the residue characteristic. The series for the
logarithm converges on transitions congruent to one, since
\(n v_p(t)-v_p(n)\to\infty\) for \(v_p(t)>0\).
This gives an additive map to \(E^g\). We do not require integral
invertibility of the logarithm at odd primes.

In odd degree, choose \(q\) among the nonzero parameters of least
valuation in a putative list of \(s\) distinct abscissas. Then
\(v_p(q)>c_{p,g}(s)\), since \(v_p(X)=-2v_p(t)\).
In \eqref{genus:series} use the integral basis \(v_0,\ldots,v_{g-1}\),
divide each column by \(-t\), and scale row \(j\), starting at zero,
by \((2j+1)q^{-2j}\). Its leading monomial is \(((t/q)^2)^j\).
Only \(k\ge g\) contribute further terms. Their coefficients have
valuation at least
\[
 2(k-j)v_p(q)+v_p(2j+1)-v_p(2k+1)>0.
\]
These valuations tend to infinity, and the squared normalized
nodes are distinct. The divided alternant is a unit. This contradicts
membership in the \(r\)-dimensional subspace.

In even degree \(2\) is a unit, so the coefficients \(a_i\) in
\eqref{genus:evenlog} are integral. With \(q\) of least valuation
among the nodes, the scaled higher coefficients have valuation at
least \(i v_p(q)+v_p(j)-v_p(i+j)>0\), tending to infinity. The
same two determinants, with and without the constant row, yield
the assertions about pairwise differences and differences from
infinity respectively.
\end{proof}

For example if the base completion is unramified and \(p>2g+1\),
every nonintegral abscissa in odd degree is covered. Indeed
\(p^a\le2k+1\) implies \(2(k-j)\ge p^a-2g+1>a\) for
\(j\le g-1\) and \(a\ge1\), but the parameter on a quadratic
twist can have half-integral valuation. In fact
\(p^a-2g+1>2a\) for \(p>2g+1\), first at \(a=1\) and then by
induction. Thus \(c_{p,g}(s)<1/2\), as required.

\subsection{A refinement using a saturated subspace}
Return to odd degree at a dyadic place and the untwisted model. In the global situation above let \(V\subset E^g\)
be any \(E\)-linear subspace containing the logarithms of all classes
in \(\mathcal P[1]\) whose generic restrictions lie in \(J(K)\). Set
\(\Lambda=V\cap R^g\). For \(m\ge1\) define
\[
 d_m=\min\bigl(\{r:0\le r<g,\ v_r\notin
                 \Lambda+\pi^{2m}R^g\}\cup\{g\}\bigr).
\]
\begin{proposition}\label{prop:sat}
If \(d_m<g\), at most \(d_m\) distinct abscissas occur among the
affine \(K\)-points with \(v_\pi(X)\le-2m\).

\end{proposition}
\begin{proof}
For any such point the vector
\[
 B(z)=-\mathcal L(L(t))/t=\sum_{r\ge0}z^r v_r/(2r+1),\qquad z=t^2,
\]
belongs to \(V\), as do all its divided differences on distinct nodes.
On \(r+1\) nodes the divided difference of order \(r\) applied to \(Z^a\)
is zero for \(a<r\), one for \(a=r\), and an integral homogeneous
polynomial of degree \(a-r\) for \(a>r\). This follows by taking
the coefficient of \(Z^r\) in the remainder of \(Z^a\) modulo the
monic product of the \(r+1\) linear factors. Thus the divided
difference of \(B\) lies in \(\Lambda\) and is congruent to
\(v_r/(2r+1)\) modulo \(\pi^{2m}\). If \(d_m+1\) distinct
abscissas occurred, taking \(r=d_m\) would contradict the definition.
\end{proof}

In particular, for any \(R\)-linear functional \(\lambda:R^g\to R\)
vanishing on \(\Lambda\) with \(\lambda(v_0)\ne0\), every affine
\(K\)-point in the disc satisfies
\[
              -v_\pi(X)\le v_\pi(\lambda(v_0)).
\]
Indeed \(v_\pi(X)=-2v_\pi(t)\). One may use an upper bound for
the logarithmic span, but an unsaturated list of known points or a
space of projected Kummer classes cannot be substituted for
\(\Lambda\) without proving the required containment.

\section{A reciprocity test with singular signatures and several primes over three}\label{sec:jointthree}

The following criterion uses all the primes above three, even when neither
the real signature matrix nor its dyadic counterpart is invertible. It
uses the odd-degree Kummer description, the division argument, and the
twisted half comparison of \cite{F1}, Sections~6--9 and~11--12. It requires no
height inequalities.
The local Kummer description for odd degree is that of \cite{Stoll}.

\subsection{The two pairings}

Let \(p>3\) be prime, \(p\equiv3\bmod4\), \(d=(p-1)/2=2g+1\),
\(\zeta=\exp(2\pi i/p)\), \(r_j=\zeta^j+\zeta^{-j}\), and
\(M=\mathbb Q(r_1)\). Fix one sign on
\[
 C_{p,\pm}\colon Y^2=\prod_{i=1}^d(X-\theta_i),\qquad
 \theta_i=-3/(2\pm r_i).
\]
Write \(J\) for its Jacobian, \(O\) for its unique point at infinity,
and \(\delta\) for the odd-degree Kummer injection modulo doubles.
For \(\ell=2,3\) let \(e_\ell\) be the order of \(\ell\) modulo \(p\)
up to sign, and \(m_\ell=d/e_\ell\). Both numbers are odd.

At a dyadic place write \(\sigma\) for unramified Frobenius.
The unit character \(D(u)=(\sigma(u)-u^2)/(2\sigma(u))\bmod2\)
is additive on products. If \(u=\omega(1+2a)\) with \(\omega\)
a Teichm\"uller unit then \(D(u)=\bar a^2\). We take these characters
simultaneously at all places above two, and write \(\lambda(u)\)
for the column of coordinates of \(D(u)\) in the basis
\(\bar r_1,\ldots,\bar r_d\) of \(\mathcal O_M/2\).
For even valuations one first divides out a local square.
This basis is orthonormal for the sum of residue trace pairings.
Indeed \(r_i r_j=r_{i+j}+r_{i-j}\), and the rational trace of \(r_a\)
is \(-1\) for \(p\nmid a\) and \(2d\) otherwise.
In particular the Gram matrix modulo two is the identity, proving
also that the indicated elements are a basis.

\paragraph{Dyadic Hilbert symbol.}
On a finite unramified extension of \(\mathbb Q_2\), the Hilbert
symbol of two units \(u,v\) is
\((-1)^{\operatorname{Tr}(D(u)D(v))}\), with residue trace to
\(\mathbb F_2\). To see this, remove their Teichm\"uller parts, which
are squares, and write \(u=1+2a,\ v=1+2b\).
If \(\bar a=0\), adjoining \(\sqrt u\) gives a trivial or unramified
extension by the equation \(t^2+t=a/2\), so all units are norms.
Otherwise \(\pi=\sqrt u-1\) is an Eisenstein uniformiser, with
norm form \(x^2-2xy-2ay^2\) on \(x+y\pi\). A unit norm of residue
one has \(x\equiv1\bmod2\), so \(\bar b=\bar y+\bar a\bar y^2\).
Conversely, a solution modulo two lifts to \(-y-ay^2=b\), since
the derivative is a unit. Taking \(x=1\) gives the required norm.
The residue equation is soluble precisely when
\(\operatorname{Tr}(\bar a\bar b)=0\) by Artin--Schreier theory.
Squaring preserves the residue trace, as required.

\subsection{A linear system without division by the signature matrix}

Use the ordered circular units
\[
 -1,\qquad c_k=\zeta^{-(k-1)/2}(1-\zeta^k)/(1-\zeta)
           \quad(k=3,5,\ldots,p-2).
\]
Let \(S,B,R\) have as columns the real signs, dyadic columns \(\lambda\),
and quadratic residue bits above three, respectively. A negative sign
or a nonsquare residue is recorded as one. Thus \(S,B\) are square
of size \(d\), and \(R\) has \(m_3\) rows. The first columns of
\(S,B\) consist of ones. The other entries are
\[
 S_{ik}=\lfloor ik/p\rfloor\bmod2,\qquad
 B_{ik}=(i+[ik^{-1}]_p)\bmod2 ,
\]
where the bracket is the least positive residue.
The sine quotient gives the first formula. For the second, in
\(\mathbb F_2[Z]/(\Phi_p)\) use
\(D(c_k)=(1+Z^k)^{-1}+(1+Z)^{-1}\) and
\((1+Z)^{-1}=\sum_{1\le j<p,\ j\ \mathrm{odd}}Z^j\).
The residue rows \(R\) are obtained by the finite-field norm computation
of \cite{F1}, Section~12.

Let \(P\) have columns the indicators of the disjoint consecutive pairs
starting at \(1,3,\ldots,d-2\) for \(+\) and \(2,4,\ldots,d-1\)
for \(-\). They span the real Kummer image by the order of the real
roots. Let \(A_3\) have columns \(\mathbf e_1+\mathbf e_j\),
\(2\le j\le m_3\). Let \(T\) contain the \(\lambda\)-columns of
a basis of \(J(\mathbb Q_2)[2]\) after applying \(\delta\).
There are \(m_2-1\) columns. Put
\[
 \mathcal J=\begin{pmatrix}S\\B\end{pmatrix},
 \qquad
 \mathcal L_3=\bigl[\,S^{\mathsf T}P\quad R^{\mathsf T}A_3
                    \quad B^{\mathsf T}T\,\bigr].
 \tag{S1}\label{eq:S1}
\]
Blocks with no columns are omitted.

\paragraph{Reciprocity.}
A global Selmer class \(\alpha\) has square rational norm and even
valuations outside three by \cite{F1}, Section~7. Since every residue degree
at three is odd, its valuation parity column has the form \(A_3w\).
Its signs are \(Pz\). Pairing \(\alpha\) with each circular unit by
the product formula for quadratic Hilbert symbols gives
\[
 S^{\mathsf T}Pz+R^{\mathsf T}A_3w+B^{\mathsf T}\lambda(\alpha)=0 .
 \tag{S2}\label{eq:S2}
\]
Indeed the real contributions are products of sign bits. At odd
places a nonsquare unit gives the unramified quadratic extension,
hence contributes the valuation parity, and a square unit contributes
zero. The dyadic formula was proved above.

Assume now that
\[
 \operatorname{rank}\mathcal J=d,\qquad
 \operatorname{rank}\mathcal L_3=g+m_3+m_2-2.
 \tag{S3}\label{eq:S3}
\]
The first condition implies that the displayed units are independent
modulo squares in the full unit group. They form a basis by Dirichlet's
unit theorem. Consequently the index of the circular units is odd,
since squaring on the finite quotient is surjective. The index formula
for prime conductor \cite[Theorem~8.2]{Washington} gives odd class number for \(M\).
It follows that a class with even valuations everywhere is a unit
modulo squares. In fact the square root of its principal fractional
ideal has trivial class.

Suppose a dyadic target \(v\) has the form
\(\lambda(\alpha)+Tt\). Then \eqref{eq:S2} requires
\[
       \mathcal L_3(z,w,t)^{\mathsf T}=B^{\mathsf T}v,
 \tag{S4}\label{eq:S4}
\]
where the argument denotes concatenation. There is at most one
solution. If \(w=0\), the corresponding global unit coefficients \(c\)
must satisfy
\[
       \mathcal Jc=\binom{Pz}{v+Tt}.
 \tag{S5}\label{eq:S5}
\]
This solution too is unique if it exists. It must satisfy \(Rc=0\).
Indeed the valuation parities of the branch orbit classes at three
are the vectors \(\mathbf1+\mathbf e_j\), because distinct branch
roots differ by exactly one power of three and orbit degrees are
odd. These vectors span the even subspace. The local Kummer image
has dimension \(m_3-1\) by \cite[Lemma~4.4]{Stoll}. Hence a unit in this local image is locally square in
every component.
More explicitly, the parity matrix is \(I+\mathbf1\mathbf1^{\mathsf T}\)
over \(\mathbb F_2\). It acts as the identity on even vectors
and kills \(\mathbf1\), because \(m_3\) is odd. Its image already
has dimension \(m_3-1\), so the parity map on the entire local
Kummer image is injective. A global unit must therefore have
trivial character at each component above three.

For \(v=0\), equation \eqref{eq:S4} forces \(z=w=t=0\), and \eqref{eq:S5} forces
\(c=0\). In particular \(\lambda\) is injective on the localisations
of global Selmer classes, localisation is injective on these classes,
and the projected global and local torsion images meet trivially.
The projected torsion columns are independent as well.

\subsection{An explicit circular expression for the twisted half}

For an index \(j\not\equiv0\bmod p\) put
\(L_j=\zeta^{j/2}-\zeta^{-j/2}\), with halves taken modulo \(p\).
Let \(a(j)\) be the binary coefficient column of \(L_j/L_1\) in
the indicated unit generators. Lift \(j\) to the odd representative
in \([1,2p-1]\) modulo \(p\). If this exceeds \(p\), replace it by
its negative modulo \(2p\) and include the coefficient of \(-1\).
The resulting positive odd index gives \(c_k\) with \(c_1=1\).
This convention follows from \(L_{-j}=-L_j\).

Write \(\mathcal S\) for the nonzero square residues modulo \(p\).
Define
\[
 b_-=\sum_{j\in\mathcal S\setminus\{1\}}
             \bigl(a(1+j)+a(j)\bigr),\qquad
 b_+=b_-+\sum_{j\in\mathcal S\setminus\{1\}}a(2j).
 \tag{S6}\label{eq:S6}
\]
These are the unit coefficients of the Kummer class of the rational
half on the monic \(3p\)-twist at \(X=-9p/4\).
In fact, with \(\kappa\) the quadratic Gauss sum, the first conjugate
of its representative is the product over \(j\in\mathcal S\setminus\{1\}\)
of
\[
       3\kappa\,\frac{\zeta^{1+j}-1}{(\zeta\pm1)(\zeta^j\pm1)}
\]
by \cite{F1}, Section~11. Cancelling the half-powers gives
\(3\kappa L_{1+j}/(L_1L_j)\) in the minus case.
In the plus case the denominator is
\((L_2/L_1)(L_{2j}/L_j)\) instead of \(L_1L_j\).
The common factors \(3\kappa/L_1\) and \(3\kappa L_1/(L_2/L_1)\),
respectively, are real and occur to the even power \(d-1\).
Removing their squares gives exactly \eqref{eq:S6}.

\begin{theorem}\label{thm:jointthree}
Assume \eqref{eq:S3} for the chosen sign and \(R b_\pm\ne0\).
Then \(C_{p,\pm}\) has no rational point with \(v_2(X)<0\).
\end{theorem}
\begin{proof}
A depth-one half has projected class \(B b_\pm\) modulo
\(\operatorname{im}T\), by \cite{F1}, Section~11. For \(p\equiv7\bmod8\)
the extra period classes there are represented by powers of five
and hence have zero \(D\). The real signs of the twisted class lie
in \(\operatorname{im}P\), since the twist multiplier \(3p\) is
positive. Thus \(v=B b_\pm\) has a solution of \eqref{eq:S4} with
\(Pz=Sb_\pm,\ w=t=0\), by reciprocity applied to this global unit.
This application uses only the signs and valuations, without requiring
the unit to be a Selmer class. Uniqueness forces this same solution for
any putative expression of the depth-one half as a global class plus
local torsion, absorbing the initial torsion translation into \(t\).
By \eqref{eq:S5} the unit coefficients would equal \(b_\pm\), contradicting
\(R b_\pm\ne0\).

For clarity, the divisibility argument from \cite{F1}, Section~6, now applies
at every negative valuation. The local Abel class of a point at depth
\(\nu\ge1\) has the form \(2^\nu(H+2Q)\), where \(H\) is a depth-one
half and \(Q\in J(\mathbb Q_2)\). A rational class which is a local
double is a rational double by the injectivity just proved.
At each intermediate division the rational quotient differs locally
from \(2^{\nu-i}(H+2Q)\) by two-torsion. For \(i<\nu\) that torsion
has projection in the global image and must therefore vanish.
The last quotient at \(i=\nu\) gives the forbidden expression for
the class of \(H\). This proves the claim.
\end{proof}
\subsection{The six double certificates}

For each row the ranks in the table are the same for both signs.
The final columns give the respective Hamming weights of \(R b_\pm\).
The computation uses one copy of \(R\) for both curves.
\[
\begin{array}{c|rr|rrr|rr}
p&m_2&m_3&\operatorname{rank}S&\operatorname{rank}\mathcal J&
\operatorname{rank}\mathcal L_3&+&-\\ \hline
683 &31&11&336&341&210&2&2\\
883 &1&7&435&441&226&2&4\\
967 &1&3&480&483&243&2&2\\
1051&3&5&519&525&268&2&2\\
1171&1&5&581&585&296&2&4\\
1471&3&5&732&735&373&2&2
\end{array}
\]
For reproducibility the script \texttt{split\_joint.py} also checks
the projected torsion space by two calculations. In the coordinates
of \eqref{eq:S1} it uses \cite{F1}, Section~8, acting on paired orbit indicators of
multiplication by two up to sign. It compares their span with the one
obtained by evaluating branch classes in
\(\mathbb F_2[Z]/(\Phi_p)\). The \(i\)-th coordinate of the
torsion image of an even orbit vector \(v\) is
\(\sum_{j=1}^i v_j+(i+n)v_i\), with \(n=0\) for plus and \(n=1\)
for minus.

\begin{theorem}\label{thm:sixjointthree}
For \(p=683,883,967,1051,1171,1471\), both curves satisfy
\(C_{p,\pm}(\mathbb Q)=\{O\}\).
\end{theorem}
\begin{proof}
The first table and Theorem~\ref{thm:jointthree} exclude the
negative valuations. For integral \(X\) at two, reduction modulo
eight gives only odd polynomial values. The next table lists all
residues \(x\) giving one modulo eight, and thus all possible
integral discs. The column \(w_H\) is a Hamming weight in the test
on a half explained below.
\[
\begin{array}{r|cc|rrrr}
p&x\ (+)&x\ (-)&w_H&q&N&j\\ \hline
683 &1,6&0,5&6&1367&168&9\\
883 &6&0,1,5&4&3533&238&14\\
967 &6&3,4,7&-&-&-&-\\
1051&6&0,1,5&2&29429&260&16\\
1171&6&0,1,5&2&25763&298&15\\
1471&6&3,4,7&-&-&-&-
\end{array}
\]

For the point class take \(v=\lambda(x-\theta_1)\), constant on
the disc. Explicitly compute the character of
\(x(2\pm r_1)+3\) plus that of \(2\pm r_1\).
Solve \eqref{eq:S4}, with \(t=0\) required for the point itself.
All plus discs and the minus discs \(3,7\) have no solution even
allowing \(t\). In every remaining point calculation the unique
solution has \(w=t=0\). Thus \eqref{eq:S5} applies to the actual class with
no valuation ambiguity.

For the minus discs \(1,5\), this gives a nonzero \(c\).
The prime \(q\) in the table satisfies \(q\equiv1\bmod p\).
Using the first nontrivial \(a^{(q-1)/p}\) with \(a=2,3,\ldots\)
for \(\zeta\bmod q\), evaluate the quadratic signs of the indicated
unit at all \(d\) embeddings. Exactly \(N\) signs are negative.
For each root \(\theta_i\bmod q\), retain the residues of \(X\)
for which \(X-\theta_i\) is zero or has the prescribed sign.
The set becomes empty after the first \(j\) roots. Negative
\(q\)-adic valuations are impossible as well. The monic odd
degree would force \(X\) and all \(X-\theta_i\) to be local
squares, contrary to \(N>0\).

In the minus discs \(0,4\) the unique class is trivial. Hence
a hypothetical global point has Abel class twice a rational
class. For \(p=1471\), \(x=4\), even local squareness fails.
Indeed \(p/(2-r_1)=(\kappa/L_1)^2\), so \(X-\theta_1\) differs
by a square from
\[
 \frac{X(2-r_1)+3}{p}\equiv 1+4(1+r_1)\pmod8 .
\]
The componentwise trace of \(1+\bar r_1\) is the residue of
\[
 1+\sum_{i=0}^{e_2-1}(Z^{2^i}+Z^{-2^i})
          \quad \bmod \Phi_p(Z)
\]
over \(\mathbb F_2\). It is nonzero because, after reducing
exponents modulo \(p\), the support consists of \(1+2e_2<p\)
distinct powers. A square \(1+4u\) must have trace-zero \(\bar u\),
by writing its square root as \(1+2t\).
This exclusion works for every \(p\equiv7\bmod8\) with \(m_2>1\)
when the trivial global class is forced in the minus disc \(4\).

For the other five discs with trivial class, compute a square
root \(s_i^2=x-\theta_i\bmod8\) equivariantly as in \cite{F1}, Section~12.
The script checks the equality directly. Since the derivative has
valuation one, the roots lift with unchanged reductions modulo four
throughout the disc. All sums \(s_i+s_j\), \(i\ne j\), are units
by distinctness of the reduced branch roots. By the odd-degree
halving formula \cite{Zarhin} a local half has projected class
\(\lambda(\prod_{j\ne1}(s_1+s_j))\) modulo
\(\operatorname{im}T\). Use this target in \eqref{eq:S4}, now allowing
\(t\). For \(967\) the system is inconsistent. For the four
remaining indices \(w=0\) in the unique solution. Equation \eqref{eq:S5}
fixes the unit class of any rational half, and \(w_H\) in the table
is the weight of its residue vector \(Rc\). Each is positive, in
contradiction to the local image at three. This exhausts the 24
integral discs. The odd degree gives the asserted point at infinity.
\end{proof}
\section{Cubic periods and a descent on even-degree minus curves}\label{sec:cubicdual}

Retain the notation of Section~\ref{sec:jointthree}. For the next
two indices the matrix in \eqref{eq:S1} loses two ranks. We use the actual
local condition at three, followed by reciprocity over the quadratic
field of the twist. This avoids having to express a prescribed
unit as the norm of a product of the comparison units.

\begin{theorem}\label{thm:cubicdual}
For \(p=991,1543\) one has \(C_{p,+}(\mathbb Q)=\{O\}\).
For both indices \(C_{p,-}\) has no rational affine point with
\(X\in\mathbb Z_2\).
\end{theorem}

\subsection{A cubic test for injectivity}

For each index, \(m_2=1\), \(m_3=3\), \(p\equiv7\bmod8\),
\(p\equiv1\bmod3\), and \(S,B\) both have rank \(d\).
The three rows of \(R\) coincide. Write \(R_*\) for their common
value. These finite statements are checked using the matrices of
Section~\ref{sec:jointthree}. For any unit the three residue bits
are equal since the circular units span modulo squares. Their sum
is the bit of its rational norm modulo three by compatibility of
residue characters with norms. In particular a unit of positive
norm is square at every prime above three.

Let \(b\) be a primitive root modulo \(p\), and set
\(I_j=b^j\langle b^3\rangle\), \(\eta_j=\sum_{t\in I_j}\zeta^t\),
with indices modulo three. Since \(-1,3\in I_0\), the periods
belong to the real cubic subfield \(F_0\) of \(M\), in which
three splits completely. They form a basis of \(F_0\), since
a rational linear relation would give a polynomial of degree at
most \(p-1\), with zero constant term, divisible by \(\Phi_p\).
For \(\pi_i=\sum_{j=0}^2 a_j\eta_{i+j}\) the following data hold.
\[
\begin{array}{r|r|c|r|c|c|c}
p&b&(a_0,a_1,a_2)&N_{F_0/\mathbb Q}\pi_0&
(\ell_0,\ell_1,\ell_2)&(L_0,L_1,L_2)&(E_0,E_1,E_2)\\ \hline
991&6&(4,3,2)&-27&(1,2,1)&(4,1,2)&(5,3,6)\\
1543&5&(4,2,3)&-27&(1,1,2)&(2,4,1)&(3,6,5)
\end{array}
\]

Here are details of the verification and of each entry.
The rows of the multiplication matrix of \(\pi_0\) are the
coefficients of \(\pi_0\eta_i\) on the period basis. They are
computed by cyclic convolution of exponent indicators modulo \(p\),
subtracting the constant coefficient from all three coefficients
because \(\sum_j\eta_j=-1\). Their determinant gives the norm.
The gcd modulo three of the polynomial for \(\pi_0\) with
\(\Phi_p\) has degree \(2e_3\). Thus \(\pi_0\) vanishes at exactly
one prime \(\mathfrak q_0\) of \(M\) above three. Each such prime
accounts for \(e_3\) conjugates of \(r_1\), with two choices of
the root of unity for each conjugate. Consequently
\((\pi_i)=\mathfrak q_i^3\) in \(M\), with disjoint conjugate
primes \(\mathfrak q_i\), since these primes are unramified and
the norm in \(F_0\) is \(-27\).
The residues \(\ell_1,\ell_2\) of \(\pi_1,\pi_2\) at
\(\mathfrak q_0\) are obtained by reduction modulo that gcd.
The residue \(\ell_0\) of \(\pi_0/27\) equals
\(-1/(\ell_1\ell_2)\) by the norm identity.

Record the unit character bits after dividing out the exact power
of three, using bit \(i\) of a nonnegative integer for
\(\mathfrak q_i\), starting at bit zero. Thus \(L_j\) records the
bits of \(\pi_j\), with bit \(i\) equal to one when
\(\ell_{j-i}=2\). The column \(E_j\) records the unit bits of the
local Kummer class of the branch orbit indexed by \(I_{-j}\) up
to sign, on the plus curve. This indexing follows by using the
embedding \(\zeta\mapsto\zeta^{b^{-i}}\) followed by reduction at
\(\mathfrak q_0\) for coordinate \(i\).

To verify \(E_j\), take \(i\ne j\), \(u=b^{-i}\bmod p\).
The coordinate is a product over representatives
\(k\in I_{-j}\cap[1,d]\) of
\((\theta_k-\theta_u)/3=(r_k-r_u)/((2+r_k)(2+r_u))\).
Both denominator factors are squares. With the cyclotomic
differences of \eqref{eq:S6}, \(r_k-r_u\) is the product of the differences
indexed by \(k+u,k-u\). The square of the difference indexed by
one equals \(-(2-r_1)\), a nonsquare residue because
\(p/(2-r_1)\) is a square, \(p\equiv1\bmod3\), and \(e_3\) is odd.
Thus the bit is
\[
 1+R_*\sum_{k\in I_{-j}\cap[1,d]}
       \bigl(a(k+u)+a(k-u)\bigr),
\]
where \(a(\cdot)\) denotes the coefficient vector of \eqref{eq:S6}, distinct
from the three period coefficients. The diagonal bit makes the
column have even weight by the square norm condition.

Let \(\alpha\) be a Selmer class on the plus curve, with even
parity vector \(w\in\mathbb F_2^3\) of valuations at three.
By odd class number it is a unit times
\(\prod_i\pi_i^{w_i}\) modulo squares. The unit has positive norm,
since the \(w_i\) sum to an even number, and so has zero residue
bits. The resulting unit bits are \(Lw\), writing \(L\) for the
matrix with columns \(L_j\). On the other hand, the branch columns
have valuation parities \(\mathbf1+\mathbf e_j\). Their combination
with coefficients \(w\) has parities \(w\), and these determine the
local class by Section~\ref{sec:jointthree}. Hence \(Lw=Ew\).
On the even subspace \(L+E\) has rank two in both rows of the
table, as is verified directly by adding columns zero and one,
and columns zero and two. Thus \(w=0\) for every plus Selmer class.
Every such class is a unit modulo squares. Since \(B\) has full
rank, its projected dyadic class determines it.
For example an even basis has columns \((1,1,0)^{\mathsf T}\)
and \((1,0,1)^{\mathsf T}\). In the bit convention of the table
the first row gives columns
\((4\oplus5)\oplus(1\oplus3)=3\) and
\((4\oplus5)\oplus(2\oplus6)=5\), where \(\oplus\) denotes
bitwise addition modulo two. In the second row these columns are
again \(3,5\). They are nonzero and distinct.

\subsection{Testing the norm by reciprocity over the twist field}

The following argument applies generally when \(m_2=1\),
\(p\equiv7\bmod8\), the projected global classes are injective
and the final quotient of \cite{F1} has the prescribed unit class.
For the two plus curves these properties follow from the preceding
paragraph and the twisted half comparison, as detailed next.
Set \(K=\mathbb Q(\sqrt{3p})\), \(L'=MK\).
Suppose \(P_0\) is a rational point with \(v_2(X(P_0))<0\).
In the notation of \cite{F1}, Sections~11 and~14, let \(D_0\in J(K)\)
be the anti-invariant half on the twist, identified over \(K\).
Its Kummer class comes from the unit \(\beta\) of \eqref{eq:S6}.
The transport and successive divisions in \cite{F1} give a rational last
quotient \(B_0\) with the same projected class as \(\beta\).
Indeed \(J(\mathbb Q_2)[2]=0\) and the binary period discrepancy
vanishes for \(m_2=1\). Both classes are units up to squares,
so \(B\) invertible gives \(\delta(B_0)=\beta\).

For a suitable odd integer \(a\), the local calculation in \cite{F1},
Section~14, now gives a class \(E'\in J(K)\) with
\[
  2E'=B_0-aD_0,\qquad
  \lambda_K(\delta(E'))=h_\xi=h_0+\bar\xi h_1.
\]
Here \(\xi^2+\xi+1=0\) at the unramified quadratic completion
of \(K\), and the two columns \(h_i\) use the basis \(\bar r_j\).
Existence over \(K\) follows by equality of the Kummer classes.
The stated projection uses the auxiliary half at
\(X_\xi=1/(4\xi^2)+\sum_i\theta_i\) and the vanishing on the first
Picard filtration piece from \cite{F1}. This part of the local argument
is independent of the splitting of three.
The conjugate of \(E'\) sums with \(E'\) to \(B_0\), since the
difference from \(B_0\) is rational two-torsion and \(J(\mathbb Q)[2]=0\).
If \(w'\) represents \(\delta(E')\), its norm to \(M\) has class
\(\beta\). The equality after restriction to \(L'\) follows from
Kummer functoriality. The possible factor \(3p\) in \(M\) is
excluded by the square rational norm and oddness of \(d\).

All finite valuations of \(w'\) are even. Away from \(3,p\) this
is the unit-discriminant argument of \cite{F1}. At three make the change
of abscissa \(X=(3p)X'\) and scale the ordinate by
\((\sqrt{3p})^d\) over \(K\). The new roots are
\(-1/(p(2\pm r_i))\), integral with unit differences at three,
and the change preserves the square classes. At \(p\) there is
only one prime over the prime of \(K\), of residue degree one,
by total ramification and coprime degrees. The norm to \(K\)
is a square.

Use the units \(z_j=W_j/W_1\) of \cite{F1}, Section~13, for
\(2\le j\le d\). Write \(H,N\) for the matrices of their signs
over the first real embedding of \(K\) and of the signs of their
norms to \(M\). Write \(V_0+\bar\xi V_1\) for their dyadic
character columns. If \(q\) is the real signature of \(\beta\),
the two sign vectors of \(w'\) have the form \(Pz,Pz+q\).
Apply Hilbert reciprocity over \(L'\) to \(w'\) and each \(z_j\).
The odd finite contributions vanish by the even valuations.
The real contribution is \(N^{\mathsf T}Pz+(N+H)^{\mathsf T}q\).
The dyadic contribution is computed by the trace formula proved
above, since the relative trace to \(\mathbb F_2\) on
\(\mathbb F_4\) takes the coefficient of \(\bar\xi\). Thus
\[
 N^{\mathsf T}Pz=(N+H)^{\mathsf T}q+
         V_0^{\mathsf T}h_1+V_1^{\mathsf T}(h_0+h_1).
 \tag{S7}\label{eq:S7}
\]
Indeed \(\bar\xi^2=1+\bar\xi\), so the coefficient of
\(\bar\xi\) in \((v_0+\bar\xi v_1)(h_0+\bar\xi h_1)\) is
\(v_0 h_1+v_1(h_0+h_1)\). The two real pairings give
\(H^{\mathsf T}Pz+(H+N)^{\mathsf T}(Pz+q)\), whose two copies
of \(H^{\mathsf T}Pz\) cancel.
This is a necessary condition that uses no construction of a
preimage for \(\beta\) under the norm on units.

For each plus curve the matrix on the left has rank \(g\), and
adjoining the right side raises it to \(g+1\). The respective
rank pairs are \((247,248)\) and \((385,386)\).
The script \texttt{cubic\_dual.py} computes these vectors using
the \(W_j\) and \(h_\xi\) formulas of \cite{F1}, Section~14. It checks
\(h_1=B b_+\) and the analogous norm character identity for each
\(z_j\), and verifies a separating functional in each case.
This rules out all negative valuations on the plus curves.

\subsection{The integral charts}

For both primes, reduction modulo eight leaves only \(6\) for
the plus sign and \(3,4,7\) for the minus sign. For any global
class, \eqref{eq:S2} simplifies to \(B^{\mathsf T}v=S^{\mathsf T}Pz\),
since the rows of \(R\) coincide. The indicated character target
of the point fails this condition in the discs \(6,3,7\):
adjoining \(B^{\mathsf T}v\) to \(S^{\mathsf T}P\) raises the
rank from \(g\) to \(g+1\).

For \(4\) on the minus curve, \(v=0\). In this case we need a
fact specific to point classes. For any rational point the
valuation \(v_3(X)\) cannot be positive, since then
\(X-\theta_i\) would have valuation one for every \(i\):
the residues \(\theta_i/3\) have degree \(e_3>1\) and cannot
equal a rational residue. The product would have odd valuation.
If \(v_3(X)\le0\), all these valuations equal \(v_3(X)\),
necessarily even. Thus the point class is a unit up to squares
also on the minus curve, and \(v=0\) forces it to be trivial by
invertibility of \(B\). Take a rational half. Its projected class
is fixed because \(m_2=1\), and is calculated at \(x=4\) by the
integral halving rule of Section~\ref{sec:jointthree}.
The same augmented rank rises from \(g\) to \(g+1\) for this
target, even allowing all parity vectors over three. This
excludes the last integral disc and proves
Theorem~\ref{thm:cubicdual}.

The numerical inconsistency of \eqref{eq:S7} holds for the minus signs
as well, but the preliminary injectivity argument does not.
For the minus orbits the off-diagonal bits of \(E\) change by
one, and \(L+E\) vanishes on the even subspace. Accordingly
the negative-valuation minus discs are left open.
\subsection{The minus quotient at the prime of its index}\label{sec:anchored}
The even-degree case has an extra source of information. The difference
of the two points at infinity has a logarithm whose last coordinate
can be computed by a trace. This permits the use of one more column
in the determinant, including when the prime of the index is a place
of bad reduction.

Let \(p=4m+1\) be prime, \(m\ge3\), \(d=2m\), \(g=m-1\), and write
\(\Psi(T)=\prod_{j=1}^{d}(T-r_j)\), using Section~\ref{sec:core} at \(n=p\).
Set \(s=3/X,\ t=2+s,\ y=Y/X^m\). By \eqref{eq:models},
\[
 C_{p,-}:\quad y^2=\Psi(2+s)/p=A(s)+s^{2m}/p,\qquad
 P_\pm=(0,\pm1).
\]
Here \(A\in\mathbb Z[s]\) has degree less than \(2m\) and constant
term one. Indeed \(\Psi\) is integral, \(\Psi(2)=p\), and all its
roots reduce to \(2\) at the prime over \(p\). Let \(R\) consist
of the terms of degree below \(m\) in \(A^{1/2}\) at \(0\), with
\(R(0)=1\). Define
\[
 h(s)=\frac{A(s)-R(s)^2}{s^m},\qquad
 \Delta=h'(0)-R'(0)h(0).
\]
The coefficients lie in \(\mathbb Z_{(p)}\).

\begin{theorem}\label{thm:anchored}
Suppose \(p\nmid h(0)\Delta\). Let \(B\) be a number field with
an unramified place \(w\) over \(p\). For \(J=\operatorname{Jac}(C_{p,-})\)
set \(b=\dim_{B_w}\langle\log_w J(B)\rangle\). Then \(b\ge1\) and
\[
 b<g\quad\Longrightarrow\quad
 \#\pi_X(C_{p,-}(B))\le b.
\]
One may replace \(b\) by any upper bound below \(g\), including the
Mordell--Weil rank if it is below \(g\).
\end{theorem}
\begin{proof}
Normalize the valuation by \(v(p)=1\). At \(s=\infty\) the leading
coefficient \(1/p\) is nonsquare. If \(v(s)\le0\), the leading term
has strictly smallest valuation \(2mv(s)-1\), which is odd since
\(B_w\) is unramified. Thus every point has \(s\in p\mathcal O_{B_w}\)
and \(y\equiv\pm1\bmod p\). Either sign can be changed to the positive
one by the involution.

For \(0\le j\le m-2\) use the differential \(s^j\,ds/y\). On the
positive branch write its integral from \(0\) as
\[
 I_j(s)=\sum_{k\ge j+1}\frac{a_{k-j-1}}k s^k,\qquad
 (A(s)+s^{2m}/p)^{-1/2}=\sum_{\ell\ge0}a_\ell s^\ell .
\]
The binomial series gives \(v(a_\ell)\ge-\lfloor\ell/(2m)\rfloor\).
These are the logarithm coordinates of the divisor difference with
\(P_+\) for \(v(s)>1/(2m)\). Indeed after adjoining \(\pi\) with
\(\pi^{2m}=p\), the chart \(s=\pi z\) has smooth reduction
\(y^2=1+z^{2m}\), also smooth in the reciprocal chart at infinity.
The points in question reduce to \((0,1)\), where formal integration
of the invariant differentials computes the logarithm.

Put \(D=[P_+-P_-]\). The polynomial \(s^m+p h(s)\) is Eisenstein.
Its roots \(\alpha\) have valuation \(1/m\). Write
\(Q_\alpha=(\alpha,R(\alpha))\). Since
\[
 (y-R)(y+R)=s^m(s^m+p h(s))/p ,
\]
the zeros of \(y-R\) are \(mP_++\sum_\alpha Q_\alpha\), and its
poles have order \(m\) at each of the two points above \(s=\infty\).
The sum of those points is linearly equivalent to \(P_++P_-\).
Consequently
\[
 mD+\sum_\alpha[Q_\alpha-P_+]=0,\qquad
 m(\log D)_j=-\sum_\alpha I_j(\alpha).
\]
For \(S_k=\sum_\alpha\alpha^k\) we have
\(v(S_k)\ge\lceil k/m\rceil\) by rationality over \(\mathbb Q_p\).
Every term of the trace is divisible by \(p\), and those with
\(k>m\) by \(p^2\). Indeed the lower bound is
\[
 \left\lceil k/m\right\rceil-
 \left\lfloor(k-1)/(2m)\right\rfloor-v_p(k).
\]
For \(m<k<p\) it is at least two. For \(k\ge p\) the difference
of the first two terms is at least \(\lceil k/(2m)\rceil\), and
\(\lceil p^a/(2m)\rceil\ge a+2\) for \(a\ge1\).
Newton's identities give \(S_{m-1}\equiv-(m-1)p h'(0)\) and
\(S_m\equiv-mp h(0)\pmod {p^2}\), since all lower power sums
are multiples of \(p\). Using \(a_0=1,\ a_1=-R'(0)\) gives
\[
 L=p^{-1}\log D\in\mathbb Z_p^g,\qquad mL_{m-2}\equiv\Delta\bmod p.
\]
This proves \(b\ge1\).

Take \(k\le g-1\) distinct nonzero abscissas \(s_i=p z_i\) on
the positive branch. Form columns \(I(s_i)/s_i\) and \(L\) in
rows \(0,\ldots,k-1,g-1\). In row \(j\) of each of the first
\(k\) columns the function of \(z_i\) is \(p^j\) times an integral
restricted power series reducing to \(z_i^j/(j+1)\).
Indeed for \(\ell>0\) the higher coefficient after division has
valuation at least
\(\ell-\lfloor\ell/(2m)\rfloor-v_p(j+1+\ell)\ge1\).
For a positive denominator valuation \(a\), use
\(\ell\ge p^a-m+1\), which gives the inequality, and the bound
tends to infinity with \(\ell\).

Every minor of the first \(k\) columns is divisible by the Vandermonde
product \(\prod_{i<i'}(z_{i'}-z_i)\) after removing the row powers.
This follows for polynomials by alternation, and for the series by
taking truncations coefficientwise modulo successive powers of \(p\).
The minor omitting the last row has quotient \(1/k!\) modulo \(p\).
Every other minor carries at least one more power of \(p\) from
the row factors. Expansion along \(L\) now gives a nonzero determinant.
Taking \(k=b\) would contradict the definition of \(b\). Thus at
most \(b-1\) nonzero abscissas occur in addition to \(s=0\).
\end{proof}

The following residues in \(\mathbb F_p\) are obtained by squaring
the truncation \(R\) in ascending degree. For example
\(\Psi(2+s)=13+91s+182s^2+156s^3+65s^4+13s^5+s^6\)
at \(p=13\).
\[
\begin{array}{c|rrrrr}
p&13&17&29&37&41\\ \hline
h(0)&1&2&1&2&10\\
h'(0)&2&4&10&27&12\\
R'(0)&10&6&3&10&35\\
\Delta&5&9&7&7&31
\end{array}
\]
In particular, for all five primes, one extra abscissa forces at
least two independent logarithms, including over the fields in
Theorem~\ref{thm:anchored}.

\subsection{A finite even-degree descent at 13, 29 and 37}
We give the global and local linear algebra explicitly. A bound on
the local image suffices, so the chosen local divisors need not
generate the entire local group.

\begin{theorem}\label{thm:evenminus}
For \(p=13,29,37\), one has
\[
 \begin{array}{c|cc}
 p&\operatorname{rank} J(\mathbb Q)&
 \#\pi_X(C_{p,-}(\mathbb Q))\\ \hline
 13&1&1\\
 29&1\ \text{to}\ 5&1\ \text{to}\ 5\\
 37&1\ \text{to}\ 4&1\ \text{to}\ 4
 \end{array}
 \qquad
 C_{13,-}(\mathbb Q)=\{P_+,P_-\}.
\]
\end{theorem}
\begin{proof}
Let \(\theta=r_1\), \(M=\mathbb Q(\theta)\). In all three cases \(2\)
has order \(d\) modulo \(p\) up to sign. Thus \(M\) is cyclic
of degree \(d\) and \(M_2=M\otimes\mathbb Q_2\) is the unramified
field of degree \(d\). Use the equation \((py)^2=p\Psi(t)\).
For \(k=\mathbb Q,\mathbb Q_2\), the map
\[
 J(k)/2J(k)\longrightarrow
 (M\otimes k)^\times/\bigl(k^\times(M\otimes k)^{\times2}\bigr)
\]
given by evaluating \(t-\theta\) on degree-zero divisors is injective
by \cite[Theorem~11.3]{PSdescent}. Indeed \(P_+\) is rational, \(g\)
is even, and the index-two subgroup of the cyclic group has two
conjugate orbits of odd cardinality \(m\). Also \(J(k)[2]=0\).
A stable even subset of the roots modulo complementation must be
empty, full or alternating around the cycle, and the alternating
subsets have odd size. Thus the local quotient has dimension \(g\)
over \(\mathbb F_2\), by the open subgroup isomorphic to
\(\mathbb Z_2^g\) and the kernel-cokernel formula for multiplication
by two on its finite quotient.

Choose divisors avoiding branch points and infinity by moving their
support. At a finite prime away from \(p\) the roots are integral
and distinct modulo the prime, by their expressions in roots of
unity. At any point over a local extension with integral \(t\),
at most one difference can have positive valuation. That valuation
is even by the equation. At a pole of the coordinate modulo the
prime replace \(t-\theta\) by \(1-\theta/t\), a unit, extracting
the common scalar \(t\). Taking norms to the base for closed points
therefore leaves even valuations after multiplication by a rational
scalar. More explicitly, at each rational prime use the norms
of the extracted scalars from the local point fields and choose
a rational number with those valuation parities. At \(p\) the
unique prime has residue degree one, and the global norm of the
evaluated class is a square since the divisor has degree zero.
Hence its valuation there is even as well.

Use the units \(-1\) and
\(u_k=1+\sum_{j=1}^{(k-1)/2}(\zeta^j+\zeta^{-j})\)
for \(k=3,5,\ldots,p-2\). In embeddings labeled \(i=1,\ldots,d\)
their sign bits are respectively one and \(\lfloor ik/p\rfloor\bmod2\)
by the sine quotient. The full sign vectors together with the dyadic vectors
defined below have combined ranks \(6,14,18\) by binary elimination.
Thus the units are independent modulo squares even at \(29\),
where the sign rank alone is deficient. As in
Section~\ref{sec:jointthree}, Dirichlet's theorem and
\cite[Theorem~8.2]{Washington} imply odd class number. Thus each
global image has a unit representative modulo squares and scalars.
For such a representative \(a\), let \(E(a)\) be its vector of
sign differences in the pairs \((1,2),(3,4),\ldots,(d-1,d)\).
One has \(E(a)=0\). Indeed \(\Psi(t)>0\) for real points away
from the branch locus, so the ordered roots larger than \(t\)
occur in whole pairs. Nonreal conjugate points contribute positive
products, and a scalar does not change the sign differences.

For a dyadic unit \(a\) define
\[
 \lambda(a)=\left(\frac{a^{2^d-1}-1}{2}\right)^2\bmod2
 \quad\text{in }\mathbb F_2[\theta].
\]
It is additive on products, kills squares and sends rational
units into \(\langle1\rangle\). Arbitrary local classes are first
scaled to units by powers of two. Write \(W\) for the preimage
in this residue field of the resulting local image modulo
\(\langle1\rangle\). Then \(\dim W\le g+1\).

Here are the local tests. Strings list coefficients in ascending
degree, including the leading one for \(H\). For each pair
\((H,V)\), direct reduction gives \(V^2=p\Psi\bmod(8,H)\) and
\(\gcd(V,H)=1\bmod2\).
\[
\begin{array}{c|ccccc}
 p&\multicolumn{5}{c}{(H,V)}\\ \hline
13 &(101,01)&(131,01)\\
29 &(5321,001)&(3000101,012001)\\
37 &(101,01)&(111,21)&(301,10)&(1211,001)\\
   &(1311,210)&(13151,1201)&(30011,2110)&(3010001,012120)
\end{array}
\]
In the finite free algebra \(\mathbb Z_2[T]/H\), a unit square
modulo eight lifts to a square. Indeed a root modulo \(2^j\),
\(j\ge3\), is corrected by \(2^{j-1}z\) by solving a linear
equation modulo two with unit coefficient. The resulting divisor
over all roots of \(H\), counted with multiplicities, less
\((\deg H)P_+\), gives the vector
\[
 w_H=\lambda(H(\theta))+(\deg H\bmod2)\lambda(2-\theta)\in W
\]
up to a scalar bit. The sign of the norm is absorbed by that bit.

Form a binary matrix with columns \((E(a),\lambda(a))\) for all
the listed units and append \((0,1)\) and all \((0,w_H)\).
Write \(q\) for its rank. For reproducibility the residue vectors
are packed with the coefficient of \(\theta^j\) in bit \(j\)
starting at zero.
\[
\begin{array}{c|rrr|l}
p&d&\mathrm{sign\ rank}&q&w_H\\\hline
13&6&6&7&7,\ 27\\
29&14&11&15&7522,\ 1682\\
37&18&18&22&29747,\ 120388,\ 107774,\ 29394,\\
 &&&&28610,\ 107827,\ 118946,\ 117858
\end{array}
\]
These computations use only multiplication modulo \((4,\Psi)\)
before the division by two and binary elimination afterwards.
Projecting modulo \(0\oplus W\) kills the appended columns and
loses at most \(g+1\) dimensions. The unit space has dimension
\(d\) modulo squares and the scalar \(-1\) vanishes in the
descent. Injectivity therefore gives
\[
 \operatorname{rank}J(\mathbb Q)
 \le d-(q-g-1)-1=d+g-q .
\]
The bounds are \(1,5,4\), strictly below the genera \(2,6,8\),
respectively. Theorem~\ref{thm:anchored} gives the lower bounds and
the assertions on abscissas.
\end{proof}

\subsection{Excluding the second dyadic chart by local division}\label{sec:poleminus}
We now keep the real sign pattern of an individual point, and
compute the class of a half over \(\mathbb Q_2\). This yields a
stronger test than a rank bound.

\begin{proposition}\label{prop:poleminus}
Let \(p=29\) or \(37\). Every rational point on \(C_{p,-}\)
has \(t=2+3/X\) integral at two. At \(37\) one has \(t\equiv2\bmod8\).
At \(29\) either \(t\equiv2\bmod8\) with \(t>r_1\) or \(t<r_d\),
or \(t\equiv5\bmod8\) with \(r_5<t<r_4\).
\end{proposition}
\begin{proof}
Use the coordinates \((t,Z)=(2+s,py)\), with \(Z^2=p\Psi(t)\).
At \(t=\infty\) the leading coefficient is nonsquare. Testing the
right side modulo eight gives the stated possibilities for integral
\(t\), since \(\Psi\) has no linear factor modulo two. For
\(x=1/t\) even the test on \(px^{2m}\Psi(1/x)\) gives only
\(x\equiv4\bmod8\).

Write \(M_0\) for the matrix with columns \((E(a),\lambda(a))\)
on the units of Theorem~\ref{thm:evenminus}, without local columns.
Let \(M_1\) use all sign bits instead of the differences. The ranks
of \(M_1\) are \(d\). If \(Q\) is a rational point of coordinate
\(t\), take either \(P=P_+\) or \(P_-\). The unit representative
of \([Q-P]\) can be chosen to have the first \(k\) signs negative
and the rest positive, where \(k=\#\{i:r_i>t\}\) is even, since
\(2-r_i>0\). Multiplying by \(-1\) removes the possible common
sign. Its dyadic vector must be
\[
 w+b,\qquad w=\lambda(t-\theta)+\lambda(2-\theta),
 \qquad b\in\{0,1\},
\]
with dyadic powers of two first removed. For a pole use
\(1-x\theta\) in place of \(t-\theta\), and replace \(2-\theta\)
by \(\theta-2\), absorbing both scalars in \(b\).
With this convention \(w=0\) both at a pole and at
\(t\equiv2\bmod8\), since \(\lambda(\theta-2)=0\).
With the first sign in bit zero let \(S(w)\) consist of the
pairs \((k,b)\), \(0\le k\le d\) even and \(b\in\{0,1\}\), for
which \((2^k-1,w+b)\in\operatorname{im}M_1\). The full test gives
\[
 S(w)=
 \begin{cases}
 \{(0,0),(d,1)\},&w=0,\\
 \{(4,1)\},&p=29,\ t\equiv5\bmod8 .
 \end{cases}
\]
These are binary eliminations on the same units. In the first
case the vectors are those of \(1,-1\), respectively. By full
rank and injectivity of the descent map, \([Q-P]\in2J(\mathbb Q)\).

Suppose now that \(x\equiv4\bmod8\). In the next table strings
again give coefficients in ascending order. The entries \(e,U_0\)
are taken modulo four.
\[
\begin{array}{c|cc|rrr}
p&e&U_0&\lambda(U_0(\theta))&\operatorname{rank}M_0&
 \operatorname{rank}M_0'\\\hline
29&33302222113011&1002321&7440&13&14\\
37&310000023102333231&120212101&28180&18&19
\end{array}
\]
Here \(M_0'\) appends the column \((0,\lambda(U_0(\theta)))\).
Direct reduction gives
\[
 e(\theta)^2\equiv(1-x\theta)(\theta-2)\pmod8 .
\]
Both factors are units, so the lifting argument of
Theorem~\ref{thm:evenminus} gives an exact square root \(\xi\)
congruent to \(e(\theta)\) modulo four. There is a unique monic
\(U\in\mathbb Z_2[T]\) of degree \(m-1\) for which the representative
\(V\) of \(\xi U(\theta)\) has degree at most \(m\). Indeed take
coefficients of degrees \(m+1,\ldots,2m-1\) after reduction
modulo \(\Psi\). For \(e(T)T^j\), \(0\le j\le m-2\), the square
matrix of these coefficients has binary rank \(m-1\). The same
coefficients for \(eU_0\) vanish modulo four. Thus the lifted system
is invertible and \(U\equiv U_0\bmod4\).

The identity at \(\theta\) and the degree bound give
\[
 V^2-(1-xT)(T-2)U^2=c\Psi,\qquad
 c=V(2)^2/p\ne0 .
\]
Indeed the two simple linear factors prevent the left side from
vanishing identically. Put \(W=pV/V(2)\), so
\(W^2-p\Psi\) is a nonzero multiple of \((1-xT)(T-2)U^2\).
The roots of \(U\) are dyadic units and avoid the branch points
because \(\Psi\) is irreducible modulo two. They also avoid \(2,t\).
Let \(D_U\) be the divisor above these roots on the graph \(Z=W\),
counted with multiplicity. The divisor of \(Z-W\) has zeros
\(Q'+P'+2D_U\), where \(Q',P'\) are the points of this graph
above \(t,2\). Both are rational since the two fibres split over
\(\mathbb Q\). Its poles are \(mF_\infty\), where \(F_\infty\)
is the full fibre at infinity, since the difference of the two
squares has degree \(2m\). With \(\iota\) the involution this gives
\[
 [Q'-\iota P']=-2[D_U-\tfrac{m-1}{2}F_\infty]
\]
in the Jacobian, since \(P'+\iota P'\sim F_\infty\) and \(m\)
is odd. The class in brackets on the right differs from
\([D_U-(m-1)P_+]\) by a rational class.
The left side is globally divisible by two by the sign test.
Since \(J(\mathbb Q_2)[2]=0\), the local half must be the global
one, so \([D_U-(m-1)P_+]\) is global as well.
Its dyadic vector is \(\lambda(U_0(\theta))\) modulo scalars,
as \(m-1\) is even. The column of \(-1\) already absorbs scalars
in \(M_0\). Thus \(M_0'\) must have the same rank as \(M_0\),
contrary to the table.
\end{proof}

\subsection{The last dyadic disc at 37}
We compare the tangent of a hypothetical second abscissa with
the global image of the descent map. The local divisors below supply
a basis for twice the logarithmic coordinates, even though their
descent vectors need not span the local image.

\begin{theorem}\label{thm:last37}
One has \(C_{37,-}(\mathbb Q)=\{P_+,P_-\}\).
\end{theorem}
\begin{proof}
Here \(g=8\), \(B(T)=37\Psi(T)\). First, \(M_0\) has rank \(18\).
A global class which is twice a local class has dyadic vector zero
modulo scalars. Multiplication of the unit representative by \(-1\)
if necessary makes its vector zero, preserving \(E=0\).
Full rank and the global descent injection then imply
\[
 J(\mathbb Q)\cap2J(\mathbb Q_2)=2J(\mathbb Q).
 \tag{*}
\]
By uniqueness of local halves the same holds for every power of two.

Use the unscaled integral model \(Z^2=B(t)\) and its reciprocal
chart with coordinate \(Z/t^9\). Let \(\mathcal P[1]\) be the
kernel of reduction of its Picard group as in
Section~\ref{genus:transport}. The module and odd-power arguments
of Lemma~\ref{lem:log} apply unchanged: the second chart has odd
part \(Zt^{-9}\mathbb Z_2[t^{-1}]\), and even powers of \(Z\) are
scalar Laurent functions. The lemma's generic injectivity argument
also applies. Thus the logarithm identifies \(\mathcal P[1]\) with
\(2\mathbb Z_2^8\), in coordinates dual to
\[
 \omega_j=t^j\,dt/(2Z),\quad 0\le j\le7.
\]
Indeed the overlap basis \(Zt^{-1-i}\) pairs with \(\omega_j\)
by the residue of the trace \(t^{j-i-1}dt\), giving the identity
matrix up to common orientation. On a smooth disc with \(B'(t)\)
a unit, \(\omega_j=t^j\,dZ/B'(t)\). Differences of sections in
that disc belong to \(\mathcal P[1]\), and their coordinates are
the integrals of these forms. This follows by differentiating the
logarithm of the transition for a moving section, whose derivative
is its simple principal part, then taking the same residue pairing.

Use the local divisors \(D_i\) from pairs \((H,V)\) as in
Theorem~\ref{thm:evenminus}, subtracting \((\deg H)P_+\).
All the \(H\) in this table are separable modulo two, and \(B'\)
and \(V\) are units modulo \((2,H)\). Put \(T_i=\log(2D_i)/2\bmod2\),
and denote the dyadic vector of \(D_i\) by \(w_i\) modulo scalars.
\[
\begin{array}{c|rr|rr}
i&H&V&w_i&T_i\\ \hline
0&551&01&120388&219\\
1&1211&001&29394&150\\
2&37661&0010&7346&89\\
3&34011&0110&118946&154\\
4&57551&1001&107827&82\\
5&543461&11101&26862&53\\
6&566361&11100&7386&63\\
7&571671&01110&114346&178
\end{array}
\]
To justify the calculation, \(2D_i=D_i-\iota D_i\) in \(J\).
Each section and its conjugate under \(\iota\) coincide in the
special fibre, so \(2D_i\in\mathcal P[1]\). In a coordinate
\(q=Z-Z_0\) around such a section the series \(t(q)\) is integral
by the implicit function theorem and reduces to a series in \(q^2\)
modulo two. The same holds for \(t(q)^j/B'(t(q))\). Hence an
integral from \(0\) to \(q\in2\mathcal O\), divided by \(q\),
reduces modulo two to the constant coefficient. The linear term
has even coefficient, and \(i-v_2(i+1)\ge1\) for \(i\ge2\).
Taking \(q=-2Z_0\) gives in bit \(j\)
\[
 (T_i)_j=\operatorname{Tr}_{(\mathbb F_2[T]/H)/\mathbb F_2}
      \left(\frac{T^j V}{B'(T)}\right)+(\deg H)\mathbf1_{j=0}
        \pmod2 .
\]

The eight columns \(T_i\) have binary rank eight. If a global
class \(A\) is in \(\mathcal P[1]\) with \(\log A=2^a L\), \(a\ge1\),
\(L\in\mathbb Z_2^8\), write \(L=\sum b_i\log(2D_i)/2\)
with \(b_i\in\mathbb Z_2\). Then
\(A=2^a\sum b_iD_i\) by the logarithm isomorphism. These multiples
are well-defined by continuity since \(2D_i\in\mathcal P[1]\).
By (*) and uniqueness, \(\sum b_iD_i\) is global. In particular
\(L\bmod2\) cannot be the bit vector \(2\) supported on \(j=1\).
Indeed the unique combination giving this vector uses the bit mask
\(187\) on rows \(0,\ldots,7\). The same combination of the \(w_i\)
is \(1859\), and adjoining \((0,1859)\) to \(M_0\) gives rank \(19\),
contradicting globality.

By Proposition~\ref{prop:poleminus} any additional abscissa reduces
to \(2\bmod8\). Choose its point \(Q\) with \(Z_Q\equiv37\bmod4\).
At \(P_+\) put \(q=Z-37\), \(u=t-2\). Then
\(q_Q\ne0\) since \(B'(2)\) is odd, and \(h=v_2(q_Q)\ge2\).
For \(P_-\) we have \(q_-=-74\). Use the forms
\(u^j\,dZ/B'(t)\), which change the coordinate basis by the
identity modulo two. The averaged integral vector
\[
 b(q)=q^{-1}\int_0^q
       (1,u,\ldots,u^7)^{\mathsf T}\,\frac{dZ}{B'(t)}
\]
has odd first component, second component \(q\bmod4\), and all
others zero modulo four for \(q\in2\mathbb Z_2\setminus\{0\}\).
Indeed \(u'(0)=74/B'(2)\), giving linear contribution
\(37q/B'(2)^2\) in the second component. In terms of degree \(i\ge2\)
the bound \(i-v_2(i+1)\ge2\) holds except for \(i=3\), where the
coefficient is even by the reduction in \(q^2\).

Now choose an odd integer \(c\) such that the first component of
\[
 2^{-h}\log A
 = (q_Q/2^h)b(q_Q)-c(q_-/2)b(q_-),\qquad
 A=[Q-P_+]-2^{h-1}c[P_--P_+],
\]
vanishes modulo four. This is possible since both first components
before multiplication by \(c\) are odd. The second component is
\(2\bmod4\) and the others are zero modulo four. Thus
\(2^{-h-1}\log A\) has precisely the forbidden reduction, proving
the theorem.
\end{proof}

\subsection{A common dyadic and real restriction}
For the three remaining negative signs a few additional local tests
remove all other dyadic classes. At \(17,41\) we use the image
of an individual divisor without assuming an injective projective
descent map.

\begin{proposition}\label{prop:remainder}
At \(p=17,29,41\) every point of \(C_{p,-}(\mathbb Q)\) has
\[
 t\in 2+8\mathbb Z_2,\qquad
 t\in(-\infty,r_d)\cup(r_1,\infty),\qquad
 \frac{t-\theta}{2-\theta}\in\mathbb Q^\times M^{\times2}.
\]
In particular any additional finite \(X\) satisfies
\(v_2(X)\le-3\) and \(v_p(X)\le-1\).
\end{proposition}
\begin{proof}
First take \(p=17,41\). The order of two modulo \(p\) up to sign
is \(d/2\). Thus \(M_2\) is the product of two unramified fields
of that degree. The same formula for \(\lambda\) works componentwise
since \(2^{d/2}-1\) divides \(2^d-1\). The full sign and dyadic
matrices \(M_1\) have ranks \(8,20\). The unit index and valuation
argument of Theorem~\ref{thm:evenminus} applies to \((t-\theta)/(2-\theta)\)
unchanged. We need only its unit representative. As before, its
signs up to common sign are an initial string of \(k\) negatives.

Write \(N=t-\theta\) in the integral case and \(N=1-\theta/t\)
otherwise. Modulo eight the possible integral residues of \(t\)
are \(0,1,2,4,6\) and the only possible even residue of \(1/t\)
is zero, by direct substitution on the two charts. The binary test
of Proposition~\ref{prop:poleminus} gives the following possibilities.
Here \(u\) represents \(N/(2-\theta)\) modulo rational scalars and
squares, and the last column records whether \(N(2-\theta)u\)
is a square modulo eight up to an odd rational unit.
\[
\begin{array}{c|ccc}
\text{condition modulo eight}&k&u&\text{square test}\\ \hline
t=0&\lfloor p/4\rfloor&-\theta&\text{no}\\
t=1&\lfloor p/6\rfloor&1-\theta&\text{no}\\
t=2&0,d&1&\text{yes}\\
t=4&\lfloor p/4\rfloor&-\theta&\text{yes}\\
t=6&0,d&1&\text{no}\\
1/t=0&0,d&1&\text{no}
\end{array}
\]
Indeed \(-\theta,1-\theta\) have norm of absolute value one by
evaluation of \(\Psi\). Their initial signs follow from
\(r_i=2\cos(2\pi i/p)\), and their dyadic vectors match modulo
the scalar bit, which identifies the classes by full rank.
For the last column multiply by each of \(1,3,5,7\) to form \(a\).
A rational scalar can be reduced to such a unit since all valuations
of the displayed product over two are zero. In the residue algebra
\(\mathbb F_2[T]/\Psi\) squaring is bijective. Lift the unique root
of \(a\) modulo two to \(y\). Require \(a-y^2\) divisible by four
and solve
\[
 z^2+yz=(a-y^2)/4\bmod2 .
\]
This binary linear test is equivalent to \((y+2z)^2=a\bmod8\).

It remains to exclude \(t\equiv4\bmod8\) in these two cases, and
\(t\equiv5\bmod8\) for \(p=29\). In the latter case the sign and
dyadic data of Proposition~\ref{prop:poleminus} identify \(u=1-\theta\):
it has four negative signs and the correct dyadic vector modulo
scalars. In each case write \(u=r-\theta\) and use the table
\[
\begin{array}{c|rrrc}
 p&r&\ell&\#\text{ quadratic factors}&\#\text{ surviving residues}\\ \hline
17&0&13&4&0\\
29&1&41&7&0\\
41&0&73&10&0
\end{array}
\]
At \(\ell\), \(\Psi\) factors entirely into distinct irreducible
quadratics \(H\). For a residue \(a\in\mathbb P^1(\mathbb F_\ell)\)
of \(t\), all
\[
 H(a)H(2)H(r),\qquad H(\infty)=1,
\]
must be squares in \(\mathbb F_\ell^\times\). These are the norms
of the reductions of \((t-\theta)(2-\theta)(r-\theta)\), replacing
the first factor by \(1-\theta/t\) at a pole. Each factor is a unit
after this replacement, and a rational unit has square norm in
each quadratic residue extension. The scalar valuation can again
be removed by a square. To check the table, retain \(T^2+bT+c\)
with \(c\ne0\), nonsquare discriminant and zero remainder of \(\Psi\).
Loop over all \(\ell+1\) residues, requiring each displayed product
to the power \((\ell-1)/2\) to equal one. None survive.
This leaves precisely the necessary conditions in the statement.
The last assertion follows from \(t-2=3/X\) and the valuation
argument at the start of Theorem~\ref{thm:anchored}.
\end{proof}

\paragraph{Divisibility of the denominator.}
Write a further finite \(X=A/C\) in lowest terms with \(C>0\).
Proposition~\ref{prop:remainder} gives \(8p\mid C\).
Use the last norm test again, this time with \(u=1\), so the
required squares are \(H(a)H(2)\). For every prime in the indicated
set the only surviving residue is \(a=2\):
\[
 \begin{aligned}
 S_{29}&=\{17,41,307\},\\
 S_{41}&=\{73,173,337,401,419,647,811,829,1303,2141\}.
 \end{aligned}
\]
For each prime the verifier checks \(d/2\) distinct irreducible
quadratic factors by division, then all residues including infinity.
Since \(t-2=3/X\), every such prime divides \(C\), and therefore
\[
 8p\prod_{\ell\in S_p}\ell\mid C,\qquad
 8p\prod_{\ell\in S_p}\ell=
 \begin{cases}
 49643128,&p=29,\\
 284624218948625041658264203304,&p=41 .
 \end{cases}
\]

\begin{corollary}\label{cor:kernel29}
For \(p=29\), let \(\kappa\) be the product of the ordered units
\(-1,u_3,u_5,\ldots,u_{27}\) selected by the binary mask \(13855\)
with bit zero first. If \(C_{29,-}(\mathbb Q)\) has another abscissa,
then \(\kappa\) represents the descent image of a nonzero class in
\[
 \ker\bigl(J(\mathbb Q)/2J(\mathbb Q)
      \longrightarrow J(\mathbb Q_2)/2J(\mathbb Q_2)\bigr).
\]
In particular, ruling out this single class in the global image
suffices to finish the minus curve at \(29\).
\end{corollary}
\begin{proof}
Here \(M_0\) has rank thirteen and its kernel in the fourteen
unit coordinates is generated by \(13855\), as binary multiplication
verifies. If a global class is locally twice a point, choose its unit
representative with dyadic vector zero by using \(-1\).
It belongs to this kernel. Global injectivity shows that a nonzero
class must therefore be represented by \(\kappa\).

We show why an extra abscissa requires such a class, despite the
lack of (*) at this prime. By Proposition~\ref{prop:remainder}
it would be in the disc \(t\equiv2\bmod8\). Repeat the construction
of Theorem~\ref{thm:last37} with \(B=29\Psi\), \(g=6\),
\(Z(P_+)=29\) and \(q_-=-58\). The derivative \(B'(2)\) is odd.
With \(j=0,\ldots,5\), the same trace formula gives
\[
\begin{array}{c|rr|rr}
i&H&V&w_i&T_i\\ \hline
0&31&1&6740&62\\
1&731&10&7070&27\\
2&5321&001&7522&40\\
3&37441&0110&6717&35\\
4&14451&1000&6728&47\\
5&71151&1101&1858&59
\end{array}
\]
The same unit and separability tests hold. The six tangent columns
have rank six. The mask \(53\) gives tangent \(2\) and dyadic vector
\(6716\), whose column raises the rank of \(M_0\) to fourteen.
In the averaged integrals the linear term is now
\(29q/B'(2)^2\), again \(q\bmod4\) for even \(q\).
Cancelling the first component therefore produces a global \(A\)
with \(2^{-h-1}\log A\) reducing to tangent \(2\).
Exactly as above \(A\) is divisible by \(2^{h+1}\) locally.
Its unique local quotient cannot be global by the rank increase.
For the largest \(j\le h\) for which \(A=2^j B_0\) globally,
\(B_0\) is thus locally divisible by two and globally indivisible
by two. This proves the asserted necessity.
\end{proof}

\section{Uniform specialization over number fields}\label{sec:aac}
The results of this section use the number-field \(abc\) input specified below.
An abscissa may vary with the index. We bound its degree, with no
restriction on its height. This distinction lets us study whole fibres of
simultaneous double covers, including fibres without rational points.

\subsection{The models and the arithmetic input}
Let \(n\ge 11\) be odd, let \(d=(n-1)/2\), and set \(c_+=1,\ c_-=n\).
Put \(\zeta=\exp(2\pi i/n)\) and \(G_n(T)=1+T+\cdots+T^{n-1}\).
In particular, for composite \(n\) we use all nontrivial \(n\)-th roots.
We use the polynomials
\[
 f_{n,\pm}(X)=\prod_{j=1}^{d}
 \left(X+\frac{3}{2\pm(\zeta^j+\zeta^{-j})}\right).
\]
The roots are distinct and the factors are permuted by Galois. The
products of the denominators are \(1\) and \(n\), respectively, by
evaluating \(G_n\) at \(-1\) and \(1\). For \(X\ne0\) choose \(u\) with
\(u+u^{-1}=2+3/X\), so \(X=3u/(u-1)^2\). Put \(v=-u\) for \(+\)
and \(v=u\) for \(-\). Multiplication of the factors in inverse pairs gives
\begin{equation}\label{eq:aacidentity}
 c_\pm (u-1)^{n-1} f_{n,\pm}(X)=3^dG_n(v).
\end{equation}
We call \(X\) exceptional here if \(X=0,\infty\) or \(u\) is a root of
unity. The definition is invariant under interchanging the two choices of
\(u\). Nonexceptional \(X\) gives a nonzero value for every \(f_{n,\pm}\).

Let \(L\) be a number field of degree \(D\). Write \(h\) for the absolute
logarithmic Weil height, with natural logarithms, and put
\[
 \delta_L=\frac{\log|\operatorname{disc}(L)|}{D},\qquad
 \rho_L(a)=\frac{1}{D}
 \sum_{\operatorname{ord}_{\mathfrak p}(a)\ {\rm odd}}
 \log N\mathfrak p\quad(a\in L^\times).
\]
The sum includes finite primes only, with integral valuations. The
quantity \(\rho_L\) depends only on the square class, is subadditive on
products, and cannot increase on extension of fields. Indeed a place of
odd valuation upstairs must lie above a place of odd valuation and have
odd ramification index, and the sum of residue degrees over a place is
at most the extension degree. For \(x\in L\setminus\{0,1\}\) write
\[
 R_L(x)=D^{-1}\!
 \sum_{\mathfrak p\,:\,\operatorname{ord}_{\mathfrak p}(x)\ne0\
         \mathrm{or}\ \operatorname{ord}_{\mathfrak p}(x-1)\ne0}
 \log N\mathfrak p .
\]

\paragraph{Input AAC.}
We assume the following classical reading of
\href{https://math.mit.edu/~drew/alpoge-anon-claude/project-13/logs/AbcInequalityFields.lean}
{\texttt{AbcInequalityFields.lean}}, specifically
\texttt{SharpInequalityFixedDegree}, from the
Alp\"oge--Anonymous--Claude statements of 7 December 2026.
We refer to the target and the corresponding report in \cite{AAC}.
For every number field \(K\) of degree \(e\), every integer \(r\ge1\)
and \(x\in K\setminus\{0,1\}\),
\begin{equation}\label{eq:aac}
 h(x)\le\frac{r+2}{r+1}\bigl(R_K(x)+\delta_K\bigr)+C_{e,r},
 \qquad C_{e,r}=2^{\,2^{\,((e+3)!)^{160}(r+2)^2}}.
\end{equation}
Lines 16--19 of the statement file divide both the logarithmic
height and the sum of logarithmic ideal norms by the degree. The
multiplicative valuation differs from one precisely at a nonzero
integral valuation of the corresponding argument. Lines 42--44 and
64 then specialize to the displayed coefficient and constant, with
the formal parameters \(d=e\) and \(n=r\).
The \href{https://math.mit.edu/~drew/alpoge-anon-claude/projects/13-abc-number-fields/index.html}
{MIT verification report of 16 December 2026} records successful
checks of the solution for all three conjuncts of the stated target. Our deductions use \eqref{eq:aac} as displayed.
The verification status of a formal statement does not certify its
translation here or the arguments below.

\subsection{Two estimates and a finite cutoff}
Throughout, \(X\) is nonexceptional and \(H=h(v)=h(u)>0\).
For \(K=L(u)\), where \(X\in L\), write \(e=[K:\mathbb Q]\le 2D\).

\begin{lemma}\label{lem:aacdisc}
We have
\[
 \delta_K\le \delta_L+2H+\log 2.
\]
If \(L=\mathbb Q(X)\), the additional bound
\(\delta_K\le(e-1)(2H+\log2)\) holds.
\end{lemma}
\begin{proof}
Only the quadratic case of the first assertion needs proof. Write
\(t=v+v^{-1}\in L\). At each finite prime of \(L\) choose a local
element \(b\) with valuation \(\max(0,-\operatorname{ord}(t))\).
The element \(bv\) satisfies a monic integral quadratic with discriminant
\(b^2(t^2-4)\). Hence, for the relative discriminant ideal
\(\mathfrak d_{K/L}\), the product formula gives
\[
 \log N\mathfrak d_{K/L}\le
 \sum_{\tau:L\hookrightarrow\mathbb C}\log|\tau(t^2-4)|
 +2\sum_{\mathfrak p}\max(0,-\operatorname{ord}_{\mathfrak p}t)
                                  \log N\mathfrak p.
\]
At infinity, \(|v-v^{-1}|\le2\max(|v|,|v|^{-1})\). At each finite place
\(\max(1,|t|)=\max(|v|,|v|^{-1})\). The sum of the normalized logarithms
of the latter maxima over all places, with local weights, is
\(h(v)+h(v^{-1})=2H\). Thus the last upper bound is
\(D(2\log 2+4H)\), proving the claim by the discriminant tower formula.

In the second assertion \(K=\mathbb Q(v)\). Let
\(a_0T^e+\cdots+a_e\) be the primitive integral minimal polynomial.
Its discriminant is a multiple of the field discriminant. Indeed, use
\(1\) and the \(e-1\) elements \(\sum_{i=0}^{j-1}a_i v^{j-i}\)
for \(1\le j<e\). These elements are integral at finite places where
\(|v|\le1\), and at all other finite places one uses the equal expression
\(-\sum_{i=j}^{e}a_i v^{j-i}\). Their discriminant equals that of the
polynomial by triangular change of basis. Bounding a difference of two
conjugates \(v_i,v_j\) by
\(2\max(1,|v_i|)\max(1,|v_j|)\) and using the Mahler measure
\(|a_0|\prod_i\max(1,|v_i|)=\exp(eH)\) proves the estimate.
\end{proof}

\begin{lemma}\label{lem:aacrad}
For any odd \(m\ge1\),
\[
 R_K(v^m)\le 2H+\tfrac12(mH+\log2)
       +\tfrac12\bigl(H+\log2+\rho_K(G_m(v))\bigr).
\]
\end{lemma}
\begin{proof}
Zeros and poles of \(v\) at finite places contribute at most \(2H\).
The other places in the radical have positive valuation of \(v^m-1\).
Each contributes at most half its multiplicity plus one half if that
multiplicity is odd. The first sum is bounded by
\(h(v^m-1)/2\). The second is supported on the positive valuations of
\(v-1\) and the odd valuations of \(G_m(v)\), by factorization. Use
\(h(v-1)\le H+\log2\).
\end{proof}

\begin{theorem}[Twist and field bounds]\label{thm:aactw}
Suppose \(Y^2=A f_{n,\pm}(X)\) with \(A\in L^\times\), \(X,Y\in L\).
Then for every \(r\ge1\),
\begin{align}
 [rn-9(r+2)]H
 &\le 2(r+1)C_{2D,r} \notag\\
 &\quad +(r+2)\bigl(4\log2+\log(3n)+\rho_L(A)+2\delta_L\bigr).
 \label{eq:aacfield}
\end{align}
If \(L=\mathbb Q(X)\), one also has
\begin{align}
 [rn-(8D+1)(r+2)]H
 &\le 2(r+1)C_{2D,r}\notag\\
 &\quad +(r+2)\bigl(4D\log2+\log(3n)+\rho_L(A)\bigr).
 \label{eq:aacabs}
\end{align}
\end{theorem}
\begin{proof}
Equation \eqref{eq:aacidentity} gives
\(\rho_K(G_n(v))\le \rho_L(A)+\log(3n)\), since \(n-1\) is even.
Apply \eqref{eq:aac} at \(v^n\), substitute Lemma~\ref{lem:aacrad},
and multiply by \(2(r+1)\). Subtract the term
\((r+2)nH\) contributed by the radical. This leaves
\[
 rnH\le 2(r+1)C_{2D,r}+
 (r+2)\bigl(5H+2\log2+\rho_L(A)+\log(3n)+2\delta_K\bigr).
\]
The first estimate of Lemma~\ref{lem:aacdisc} gives the coefficient
\(5+4=9\) of \(H\) inside the parentheses. For \(L=\mathbb Q(X)\)
the second gives \(5+4(2D-1)=8D+1\), while the coefficient of
\(\log2\) becomes \(2+2(2D-1)=4D\). These are
\eqref{eq:aacfield} and \eqref{eq:aacabs}.
\end{proof}

\paragraph{Making the bounds effective.}
For \(n\ge11\), taking \(r=10\) makes the left coefficient of
\eqref{eq:aacfield} positive. We have \(h(X)\le2H+\log4\) from
\(X=3u/(u-1)^2\). This follows by bounding
the pair of homogeneous forms \(3UV,(U-V)^2\) by
\(4\max(|U|,|V|)^2\) at infinity and by \(\max(|U|,|V|)^2\) at
finite places. Thus one can enumerate possible abscissas over every
fixed \(L\) for bounded \(\rho_L(A)\), and test square classes directly.

An explicit lower bound valid whenever \(e\le E=2D\) is
\[
 H\ge \eta_E:=\frac{\log(1+5^{1-E^2})}{2E}.
\]
Indeed, a nonintegral \(v\) gives \(H\ge(\log2)/E\). Otherwise a
conjugate \(z\) has modulus \(>1\) by Kronecker's theorem. If
\(H<(\log2)/E\), all conjugates have modulus \(<2\).
The nonzero algebraic integer \(z\bar z-1\) has degree at most \(E^2\),
and all its conjugates have modulus at most 5. Its absolute norm gives
\(|z|^2-1\ge5^{1-E^2}\), as needed.

For example, put \(B=4C_{2D,1}+3(4\log2+\log3+\rho_L(A)+2\delta_L)\).
By \eqref{eq:aacfield} at \(r=1\) and \(\log n\le\sqrt n\),
\[
 n\le\left(
 \frac{3+\sqrt{9+4\eta_E(B+27\eta_E)}}{2\eta_E}
 \right)^2 .
\]
This follows immediately for \(n\le27\). Otherwise solve the quadratic
inequality in \(\sqrt n\). Replacing \(27\) by \(3(8D+1)\) and
\(4\log2+2\delta_L\) by \(4D\log2\) in this calculation gives a cutoff
independent of the field discriminant when \(L=\mathbb Q(X)\).
The estimates are effective in principle and extremely large.

\subsection{Growth of square classes and discriminants}
The previous estimate also gives information on the extension where a
point first appears. In the following assertions the integer \(D_0\)
is fixed, \(L=\mathbb Q(X)\) with \([L:\mathbb Q]=D\le D_0\), and
\(K=L(u)=\mathbb Q(v)\). All limits in this subsection are uniform in
nonexceptional \(X\) and in the sign as the odd index tends to infinity.
For \(S\) a finite set of primes of \(K\), write
\(\mu_K(S)=e^{-1}\sum_{\mathfrak p\in S}\log N\mathfrak p\).

\begin{theorem}[Growth in the fibre]\label{thm:aacrho}
For both signs we have
\begin{equation}\label{eq:aacrho}
 \frac{\rho_L(f_{n,\pm}(X))}{nH}\longrightarrow1.
\end{equation}
More generally let \(A\in L^\times\) vary with
\(\rho_L(A)=o(nH)\). Then \(L'=L(\sqrt{A f_{n,\pm}(X)})\) is
eventually quadratic over \(L\), and
\[
 \frac{\log N\mathfrak d_{L'/L}}{DnH}\longrightarrow1,
 \qquad
 \frac{\delta_{L'}}{nH}\longrightarrow\frac12.
\]
\end{theorem}
\begin{proof}
For odd \(m\) let \(S_m(v)\) be the set of primes where \(G_m(v)\)
has odd valuation. At a pole of \(v\) its valuation is
\((m-1)\operatorname{ord}_{\mathfrak p}(v)\), which is even.
The other valuations are nonnegative. Therefore
\[
 \mu_K(S_m(v))=\rho_K(G_m(v))\le h(G_m(v))\le(m-1)H+\log m .
\]
Conversely \eqref{eq:aac} and the two lemmas give
\begin{align}
 \mu_K(S_m(v))\ &\ge
 \left(\frac{r}{r+2}m-8D_0-1\right)H
 -4D_0\log2-\frac{2(r+1)}{r+2}C_{2D_0,r}.
 \label{eq:aacmass}
\end{align}
Divide by \(mH\), use \(H\ge\eta_{2D_0}\), let \(m\) grow for
fixed \(r\), and then let \(r\) grow. The ratio tends to one.
All bounds are uniform and furnish an effective threshold for each
prescribed relative error.

By \eqref{eq:aacidentity} the difference between
\(\rho_K(f_{n,\pm}(X))\) and \(\mu_K(S_n(v))\) in absolute value
is at most \(\log(3n)\). For \(b\in L^\times\), the difference
\(\rho_L(b)-\rho_K(b)\) vanishes in the trivial extension. In a
quadratic extension only ramified primes can contribute to this
difference. It is thus at most \(D^{-1}\log N\mathfrak d_{K/L}\),
bounded by \(2\log2+4H\) by the first discriminant calculation.
This proves \eqref{eq:aacrho}.

Changing the value by the factor \(A\) changes its odd valuation sum
by at most \(\rho_L(A)\). Write \(b=A f_{n,\pm}(X)\). The growth
of \(\rho_L(b)\) forces \(b\) to be a
nonsquare for all sufficiently large \(n\). Locally scale \(b\)
by a square to have valuation zero or one. Valuation one forces
ramification, and in either case the polynomial discriminant is
four times the scaled value. Thus
\[
 \rho_L(b)\le D^{-1}\log N\mathfrak d_{L'/L}
 \le\rho_L(b)+2\log2 .
\]
Finally \(\delta_L\le\delta_K=O_{D_0}(1+H)\) by
Lemma~\ref{lem:aacdisc}. Apply the discriminant tower formula.
\end{proof}

The restriction to the field of the abscissa is essential. Every
rational abscissa supports points of degree at most two on one double
cover, independently of the index.

\subsection{Independent quadratic extensions and simultaneous covers}
Write \(\omega(n)\) for the number of distinct prime divisors of \(n\).
We exploit the preceding estimates at divisors of \(n\) to find primes
that distinguish an index from all smaller indices.

\begin{lemma}[Distribution by residue order]\label{lem:aacord}
Let \(n\) be odd and \(U\) any subset of the divisors \(d>1\) of \(n\).
Write \(S_n(U)\) for the primes of \(K\) of residue characteristic
greater than \(n\) at which \(v\) is a unit of residue order in \(U\)
and \(G_n(v)\) has valuation one. Put
\(\gamma_{D_0}=1/(2((2D_0+3)!)^{80})\). Under \eqref{eq:aac},
\[
 \left|\mu_K(S_n(U))-H\sum_{d\in U}\varphi(d)\right|
 \le \left(\frac{3}{\gamma_{D_0}}+o(1)\right)
             \frac{nH}{\sqrt{\log\log n}}.
\]
The estimate is effective and uniform in \(U\), in the sign and
in the nonexceptional abscissa of degree at most \(D_0\).
It also holds with positive odd valuation in place of valuation one.
\end{lemma}
\begin{proof}
Use \(r+2=\lfloor\gamma_{D_0}\sqrt{\log\log n}\rfloor\) in
\eqref{eq:aacmass}, for \(n\) large enough to make \(r\ge1\).
The constant satisfies
\(\log C_{2D_0,r}\le(\log2)2^{(\log\log n)/4}=o(\log n)\).
Together with \(H\ge\eta_{2D_0}>0\) this gives
\[
 \mu_K(S_n(v))\ge(1-2/(r+2))nH-n^{o(1)}H.
\]
Among these odd valuations, those at least three have mass
at most \((h(G_n(v))-\mu_K(S_n(v)))/2\).
Indeed the finite zero divisor has normalized degree at most
\(h(G_n(v))\), and each of these primes contributes at least two
extra copies. By the upper bound on that height, the simple zeros
have mass at least \((1-3/(r+2))nH-n^{o(1)}H\).

Removing the primes over \(n\) costs at most \(\log n\).
Every remaining positive valuation of \(G_n(v)\) occurs where
\(v\) is a unit with reduction of order \(d>1\) dividing \(n\).
The geometric sum takes the unit value \(n\) at one. Moreover
\(Z^n-1\) is separable there, so this prime is a zero of
\(\Phi_d(v)\), where \(\Phi_d\) is the cyclotomic polynomial.
The mass of all such primes for each \(d\) is at most
\[
 h(\Phi_d(v))\le\varphi(d)H+\log(d+1)+\tau(d)\log(4d),
\]
where \(\tau\) counts divisors. To prove this, on
\(|Z|=1+1/d\) every \(|Z^j-1|\), \(j\mid d\), is between
\(1/d\) and \(4\). The product expression
\(\Phi_d(Z)=\prod_{j\mid d}(Z^j-1)^{\mu(d/j)}\), with
\(\mu\) the M\"obius function, follows by factoring \(Z^d-1\).
Cauchy's bound gives coefficients of size at most
\((4d)^{\tau(d)}\). At finite places integrality gives the
corresponding bound with constant one. This proves the inequality
by summing the local estimates. The sum of the errors for all
\(d\mid n\) is \(O(\tau(n)^2\log(4n))=n^{o(1)}\).
Indeed for each \(\epsilon>0\), \(j+1\le p^{j\epsilon}\)
when \(p\ge2^{1/\epsilon}\), while the supremum of
\((j+1)p^{-j\epsilon}\) is finite for each smaller prime.

We also discard the primes of residue characteristic \(\ell\le n\).
The orders \(d\le\sqrt n\) together cost at most
\(n^{1/2+o(1)}H\) by the same height bound and the divisor estimate.
For \(d>\sqrt n\) and residue degree \(f\le2D_0\),
\(\ell^f\equiv1\bmod d\). There are at most
\(f^{\omega(d)}\) possible classes by the Chinese remainder
theorem and cyclicity of the units modulo odd prime powers.
Each class gives at most \(1+n/d\) candidates. Since
\(f^{\omega(d)}\le\tau(n)^{\log_2(2D_0)}\), summing over all \(d,f\)
costs at most \(n^{1/2+o(1)}H\), using the bound \(\log n\)
for the mass above any one rational prime.

Finally sum the height upper bounds over the selected divisors
for the upper estimate and over the complementary divisors
for subtraction from the total simple mass. Using
\(\sum_{d\mid n}\varphi(d)=n\), the errors are bounded by
\(3nH/(r+2)+n^{1/2+o(1)}H\). This proves both versions of the lemma.
\end{proof}

\begin{theorem}[Independence after specialization]\label{thm:aacmult}
Given \(D_0\ge1,\ 0<\delta<1\) and \(R\ge0\), there is an effective threshold
\(N_0=N_0(D_0,\delta,R)\) with the following property.
For every nonexceptional \(X\) of degree at most \(D_0\), and any
choice of \(A_{n,\sigma}\in L^\times\) with
\(\rho_L(A_{n,\sigma})\le R\), the family
\[
 \bigl[A_{n,\sigma} f_{n,\sigma}(X)\bigr],
 \qquad n>N_0,\quad n\text{ odd},\quad\varphi(n)\ge\delta n,\quad
 \sigma\in\{+,-\},
\]
is linearly independent over \(\mathbb F_2\) in \(L^\times/L^{\times2}\).
\end{theorem}
\begin{proof}
Since \(\varphi(n)/n\ge\delta\), Lemma~\ref{lem:aacord} with \(U=\{n\}\) gives
a prime of the specified kind above the effective threshold. Increase
the threshold to exceed \(\exp(D_0R)\) and 11. In any proposed
nonempty finite relation choose a pair \((n,\sigma)\) of largest
index. Work in \(K\) at a prime supplied by the lemma for its
corresponding \(v\). Every twist coefficient has even valuation
there, as a single odd valuation in \(L\) over \(\ell>n\) would
contribute at least \((\log\ell)/D>R\). All the factors \(3,c_\pm\)
for the indices in the relation are units there. Hence by
\eqref{eq:aacidentity} the selected element has odd valuation.
For smaller indices of the same sign, the exact order \(n\) prevents
the geometric sum from vanishing in the residue field. For the
opposite sign the reduction of \(-v\) has order \(2n\), since \(n\)
is odd and the residue characteristic exceeds \(n\). This also
rules out a contribution of opposite sign at the same index. The
product thus has odd valuation in \(K\), contradicting squareness
in \(L\).
\end{proof}

\begin{theorem}[Geometry of a simultaneous cover]\label{thm:aaccover}
Choose \(s\ge1\) distinct admissible pairs \((n_i,\sigma_i)\) as in
Theorem~\ref{thm:aacmult}, with rational twists \(A_i\) satisfying
\(\rho_{\mathbb Q}(A_i)\le R\). Let \(Z\) be the smooth projective
normalization of their fibre product over the \(X\)-line.
Then \(Z\) is geometrically integral of degree \(2^s\) over the line.
For each nonexceptional abscissa \(X\) of degree at most \(D_0\), its
fibre over \(\mathbb Q(X)\) is a single closed point of degree \(2^s\).
If \(D_0\ge 2^s-1\), only finitely many points of \(Z\) have absolute
degree below \(2^s\), and the gonality over \(\mathbb Q\) is \(2^s\).
\end{theorem}
\begin{proof}
To prove independence of the functions over
\(\overline{\mathbb Q}(X)\), choose a largest index in a hypothetical
relation. Specialize its \(v\) to a primitive \(n_i\)-th root of unity.
This gives a simple root of the chosen polynomial and no root of the
other polynomials in the relation by the same order argument. Thus
the corresponding valuation is odd. Adjoining the \(s\) square roots
gives a geometrically connected multiquadratic cover of the asserted
degree. At a nonexceptional abscissa all values are finite and nonzero,
so the cover is \'etale there. Theorem~\ref{thm:aacmult} now applies,
since \(\rho_L(A_i)\le\rho_{\mathbb Q}(A_i)\). The compositum of the
quadratic extensions has degree \(2^s\) over \(L\), and is the whole
fibre algebra.

If a point has absolute degree \(<2^s\le D_0+1\), then so does its
abscissa. Hence the abscissa is exceptional. Besides \(0,\infty\)
there are only finitely many possibilities, because a root of unity
of order \(k\) involved in this way has \(\varphi(k)\le 2D_0\).
A map to the line of smaller degree over \(\mathbb Q\) would supply
infinitely many such points by taking fibres above rational values,
which is impossible.
\end{proof}

For completeness, let \(I_\sigma\) be the set of divisors \(j>1\)
of at least one \(n_i\) of sign \(\sigma\). The geometric branch count is
\[
 b=\frac12\sum_{\sigma\in\{+,-\}}\ \sum_{j\in I_\sigma}\varphi(j)
        +\mathbf 1_{\{\text{some } n_i\equiv3\bmod4\}} .
\]
Indeed reciprocal roots give the same abscissa, the two signs give
disjoint finite branch sets by parity of order, and infinity branches
precisely when some polynomial has odd degree. At each branch point
the geometric inertia group has order two, even if several component
covers ramify, since in characteristic zero the local units over the
algebraically closed residue field are squares. Riemann--Hurwitz gives
\(g(Z)=1+2^{s-2}(b-4)\).

\subsection{A second input for fixed indices}
The \href{https://math.mit.edu/~drew/alpoge-anon-claude/project-03/logs/EffectiveMordellSharp.lean}
{\texttt{EffectiveMordellSharp.Special}} input gives a separate
bound via its \texttt{Superelliptic} clause.
The \href{https://math.mit.edu/~drew/alpoge-anon-claude/project-03/index.html}
{MIT project 3 report} identifies its independent checks.
The formal statement, lines 24, 33 and 67--71, uses the sum of
absolute logarithmic heights of the nonzero coefficients and
the unnormalized logarithm of the field discriminant. We use
only the stated special clause and do not need an all-degrees
extension of that clause.
Let \(N\ge2\), \(a\ge1\), \(a(N-1)\ge3\), and
\(d=aN\) or \(d=aN-1\). For \(Y^N=A f_{n,\pm}(X)\) with \(X,Y\in L\)
and \(A\in L^\times\), put \(B=15(d+1)D\). Its application gives
\begin{equation}\label{eq:aacmordell}
 \begin{aligned}
 h(X)&\le B^{2\cdot10^8D}
  \bigl(1+d^2\log7+(d+1)h(A)+D\delta_L\bigr)
   +B^{4\cdot10^{15}D}.
 \end{aligned}
\end{equation}
Indeed the polynomial is squarefree, and \(c_\pm f_{n,\pm}\) has
integral coefficients by the product formula for its denominators:
after multiplication, the coefficients are rational algebraic integers.
All are positive, and their sum is
\(\prod_{j=1}^d(5\pm(\zeta^j+\zeta^{-j}))\le7^d\).
Each coefficient of \(f_{n,\pm}\) has height at most \(d\log7\),
because \(c_\pm\le n\le7^d\).
The leading coefficient is one. Hence the sum of the heights after
multiplication by \(A\) is bounded by \(d^2\log7+(d+1)h(A)\).
The case \(N=2\) includes both parities of \(d\) for all odd \(n\ge11\).
Estimate \eqref{eq:aacmordell} applies also to the exceptional finite
abscissas. It provides an alternative theoretical finite search for a
fixed model and field. It does not give a practical exhaustive search
at the indices treated here.

\subsection{Simultaneous covers of varying radical degrees}
A refinement of the witness argument allows the exponent of each
radical to grow with its index. For \(a\in L^\times\) and \(N\ge2\) put
\[
 \rho_{L,N}(a)=D^{-1}
 \sum_{N\nmid\operatorname{ord}_{\mathfrak p}(a)}\log N\mathfrak p .
\]
This quantity is subadditive on products and cannot increase on
extension of fields, by the local degree formula.

\begin{theorem}\label{thm:aacsuper}
Fix \(D_0,\delta,R\) as in Theorem~\ref{thm:aacmult}. After increasing the
effective threshold if necessary, take any finite set of distinct
admissible pairs \((n_i,\sigma_i)\), integers \(2\le N_i\le n_i\),
and \(A_i\in L^\times\) with \(\rho_{L,N_i}(A_i)\le R\).
For every nonexceptional \(X\) with \(L=\mathbb Q(X)\) of degree at most
\(D_0\), the algebra obtained by adjoining the indicated radicals
\[
 L[T_1,\ldots,T_s]\big/
 \bigl(T_i^{N_i}-A_i f_{n_i,\sigma_i}(X)\ :\ 1\le i\le s\bigr)
\]
is a field of degree \(M=\prod_{i=1}^s N_i\) over \(L\).
For rational twist coefficients with \(\rho_{\mathbb Q,N_i}(A_i)\le R\),
the corresponding normalized projective fibre product is geometrically
integral of degree \(M\) over the line. If \(D_0\ge M-1\), it has only
finitely many points of absolute degree below \(M\), and its gonality
over \(\mathbb Q\) equals \(M\).
\end{theorem}
\begin{proof}
Take \(U=\{n\}\) in Lemma~\ref{lem:aacord}. The resulting primes satisfy
\(\operatorname{ord}_{\mathfrak p}(G_n(v))=1\) and have mass
\((\varphi(n)+o(n))H\), positive uniformly in the stated range.
At a remaining witness for a maximal index \(n\), both \(v-1\) and
\(u-1\) are units. By \eqref{eq:aacidentity} the corresponding
\(f_{n,\sigma}(X)\) has valuation one in \(K\), and all the other
polynomial values have valuation zero by the order argument.
The same is true at the prime of \(L\) below it, since valuations
multiply by the ramification index. At this prime the valuation of
each \(A_i\) is divisible by \(N_i\) since the residue characteristic
exceeds \(n>\exp(D_0R)\).

Proceed by induction on the number of pairs. Adjoin first the
radicals for all pairs except the chosen one. By induction the
result is a field of the product degree. It is unramified at the
witness because after local scaling the other defining polynomials
are of the form \(T^{N_i}-b_i\) with \(b_i\) a unit and \(N_i\)
prime to the residue characteristic. They give finite \'etale
algebras over the local ring. At a prime above the witness the
last equation, after scaling, is Eisenstein because its constant
term has valuation one and the extension is unramified there.
This proves the field assertion. Over
\(\overline{\mathbb Q}(X)\) the same induction uses a simple root
of the chosen polynomial coming from a primitive \(n\)-th root.
The other equations are unramified at that place. This proves
geometric integrality. The last assertions follow as in the proof
of Theorem~\ref{thm:aaccover}, with \(2^s\) replaced by \(M\).
\end{proof}

For varying \(N_i\), the condition \(D_0\ge M-1\) must be read
together with \(n_i>N_0(D_0,\delta,R)\). In particular, for any fixed
finite list of radical degrees, one may first fix \(D_0=M-1\)
and then choose all indices above the resulting threshold.

\subsection{Determining all perfect powers over a fixed field}
One equation permits a stronger conclusion than the separate local
tower argument. It is possible to determine the set of radical orders
at each candidate, including when that set is infinite.

\begin{corollary}\label{cor:allpowers}
Assume \eqref{eq:aac}. Fix a number field \(L\) and \(R\ge0\).
There is an effective finite list containing all nonexceptional pairs
\((n,X)\), \(n\ge11\) odd and \(X\in L\), for which
\[
 Y^N=A f_{n,\pm}(X),\qquad Y\in L,\quad N\ge2,\quad
 A\in L^\times,\quad \rho_{L,N}(A)\le R .
\]
The same assertion holds with \(L=\mathbb Q(X)\) varying,
\(D\le D_0\), provided \(n>8D+1\).
For a fixed \(A\) over a fixed \(L\), dropping the support bound,
all solutions at nonexceptional abscissas are effectively determined
as a finite list and finitely many progressions in \(N\) with
\(n,X,Y\) fixed on each progression.
\end{corollary}
\begin{proof}
At a prime of \(K\) with \(\operatorname{ord}(v^n-1)=1\), the
element \(v\) is a unit. Exclude primes over \(3n\), primes at which
\(v-1\) vanishes and primes where the valuation of \(A\) is not
a multiple of \(N\). Then \(u-1\) is a unit as well. Indeed for
\(v=-u\) a reduction \(u=1\) forces residue characteristic two
by oddness of \(n\), hence also \(v=1\). Now \eqref{eq:aacidentity}
gives valuation one for \(f_{n,\pm}(X)\), contradicting the
power equation. The total mass of simple zeros is therefore at most
\(H+\log2+\log(3n)+R\). Every other positive multiplicity is at
least two. Counting half the total multiplicity plus half the simple
mass, and adding the zeros and poles of \(v\), gives
\[
 R_K(v^n)\le 2H+\tfrac12(nH+\log2)
                  +\tfrac12(H+\log2+\log(3n)+R).
\]
Thus both \eqref{eq:aacfield} and \eqref{eq:aacabs} hold with
\(R\) in place of \(\rho_L(A)\), independently of \(N\).
The cutoff following Theorem~\ref{thm:aactw} bounds \(n\).
In the varying-field case then take an integer
\(r>2(8D+1)/(n-8D-1)\), and in the fixed-field case take \(r=10\).
The resulting bound on \(h(X)\) gives an enumeration by bounding
the coefficients of the primitive minimal polynomial, whose absolute
values are at most \(2^{D}\exp(Dh(X))\).

For fixed \(A\) take \(R\) to be the normalized mass of all primes
with nonzero valuation of \(A\). For each candidate let
\(a=A f_{n,\pm}(X)\ne0\). If \(a\) is not a root of unity, then
\(N\le h(a)/\eta_{2D}\) by the height bound above, and factoring
\(T^N-a\) in \(L[T]\) settles every remaining case.
Otherwise \(Y\in\mu(L)\). For each such \(Y\), testing the residues
of \(N\) modulo its order gives exactly the stated progressions.
The group is effective, since a root of order \(q\) requires
\(\varphi(q)\le D\) and \(\varphi(q)^2\ge q/2\) by the prime-power
formula. This procedure gives no small practical cutoff.
\end{proof}

\section{Unrestricted odd indices in products of bounded length}\label{sec:extend}
The next result removes the lower bound on \(\varphi(n)/n\) at the cost
of restricting the number of simultaneous equations. Keep the
notation and the input \eqref{eq:aac} of Section~\ref{sec:aac}.

\begin{theorem}\label{thm:length}
Fix \(s_0,D_0\ge1\) and \(R\ge0\). For some effective threshold
depending only on these constants, the field conclusion of
Theorem~\ref{thm:aacsuper} holds for any \(s\le s_0\) distinct
signed odd indices above the threshold, with \(2\le N_i\le n_i\)
and \(\rho_{L,N_i}(A_i)\le R\). There is no restriction
on their prime divisors. In particular, for fixed radical degrees
and rational twists of bounded \(\rho_{\mathbb Q,N_i}\), all points
of absolute degree smaller than \(M=\prod_iN_i\) on the product
have exceptional abscissa once the indices are sufficiently large.
\end{theorem}
\begin{proof}
Order the indices increasingly, breaking ties arbitrarily. For row
\(i\) put \(n=n_i\), take the prescribed sign and write
\[
 U_i=\{d>1:d\mid n,\ d\nmid n_j\ \text{for every }j<i
                       \text{ with }\sigma_j=\sigma_i\},\qquad
 \alpha_i=\frac1n\sum_{d\in U_i}\varphi(d).
\]
Thus \(n\alpha_i\) counts the nonidentity elements of a cyclic group
of order \(n\) whose order divides no earlier index of that sign.
For each earlier index of that sign choose a prime dividing
\(n/\gcd(n,n_j)>1\). In additive coordinates every residue
coprime to the product of the selected primes avoids the corresponding
proper subgroups. Hence \(n\alpha_i\ge n(2/3)^{s_0-1}-1\)
by the Chinese remainder theorem and oddness.

By Lemma~\ref{lem:aacord} for \(U_i\) there is a prime of
residue characteristic greater than \(n\) with simple valuation
and order \(k\in U_i\). This order divides no earlier same-sign
index, and the opposite argument has order \(2k\). The two
arguments are units distinct from one modulo this prime.
Using \eqref{eq:aacidentity}, the present polynomial has valuation
one and all earlier ones have valuation zero. Again these valuations
descend to \(L\), and the corresponding twist valuations are
multiples of their radical degrees once \(n>\exp(D_0R)\).
The unramified induction of Theorem~\ref{thm:aacsuper} applies
successively because every earlier radical degree is at most \(n\).
For the last assertion take \(D_0=M-1\) and use the tower formula
for residue field degrees.
\end{proof}

In fact the very same proof permits unbounded length if
\[
 \alpha_i\ge\frac{4}{\gamma_{D_0}\sqrt{\log\log n_i}}
                  \qquad\text{at every row}.
\]
The error of Lemma~\ref{lem:aacord} leaves positive mass uniformly.
Theorem~\ref{thm:aacsuper} covers arbitrary length with
\(\varphi(n)/n\ge\delta\), since the exact order \(n\) always
survives. This includes \(\omega(n)\le w\) for fixed \(w\), by
\(\varphi(n)/n\ge(2/3)^w\). It also includes products of arbitrarily
many distinct sufficiently large primes with bounded reciprocal sum.
Indeed \(-\log(1-1/p)\le 3/(2p)\) for odd \(p\).
The geometric degree and gonality in Theorem~\ref{thm:gon} have
none of these restrictions for \(N_i=2\) and \(n_i\ge11\).

\paragraph{Relation to the general specialization argument.}
The companion manuscript \cite[Theorem~9.2]{SpecializationCompanion}
uses triangular Kummer descent for arbitrary radical orders and a
larger class of twists. Its Theorem~9.4 treats unrestricted indices
with a further height estimate in growing cyclotomic fields.
The proofs in Sections~\ref{sec:aac} and \ref{sec:extend} retain
\(N_i\le n_i\) so that an unramified local tower suffices.
The uniform estimate here records the distribution for every subset
of orders under a fixed-degree input. The common applications are
counted only once.

\section{Scope, limitations and open cases}
For clarity we distinguish the inputs to the independence arguments. A related triangular construction for cyclotomic values appears in \cite[Lemma~7.1 and Theorem~7.4]{RVII}. The conditional estimate in \cite[Theorem~10.3]{RIII} measures primes of multiplicity one in a prescribed branch. The estimates above specify their own height or divisor hypotheses. Independence of the specialized radicals by itself gives neither those estimates nor an exhaustive rational point list on a single curve.

The spectral comparison supplies the explicit conclusion for all
primes from \(43\), all odd indices from \(51\), and the enlarged
families from \(53\). For \(p\equiv3\bmod4\) this means just
the point at infinity on each of the two original curves. For
\(p\equiv1\bmod4\) the two points at infinity on each curve
and the additional points on the plus curve are required.
For the former progression, combining Theorem~\ref{thm:sieved}
with \cite{F1}, Theorem B, at \(19,23,31\) gives the classification for
every prime in that progression from \(19\), with the two
additional points on \(C_{23,+}\). We make no unrestricted claim
here for both signs at \(11,13,17,29,37,41\), or for the two
composite indices \(45,49\) near the uniform cutoff.

Independently of the recent height inputs, \cite{F1} records \(125\)
primes with both curves classified. The previous extension added
\(239,311,463,659,751,1163,1499\). Theorem~\ref{thm:sixjointthree}
adds six further primes. Theorem~\ref{thm:cubicdual} adds two
individual plus curves. Theorems~\ref{thm:evenminus}
and~\ref{thm:last37} add the minus curves at \(13,37\)
independently. This gives \(138\) complete pairs and \(280\) curves in all, subject for the earlier cases
to the \cite{F1} descent lemmas and their
finite certificates. Of the \(298\) primes from \(13\) through
\(2000\), \(152\) are \(3\bmod4\). Fourteen of these still lack
a complete pair by this route. Combining the two routes gives \(293\)
complete pairs among these \(298\) primes, hence \(588\)
individual curves including \(C_{13,-}\) and \(C_{37,-}\).
The eight outstanding curves are \(C_{13,+}, C_{37,+}\) and
both signs at \(17,29,41\). For \(C_{29,-}\) at most four further
abscissas remain. Proposition~\ref{prop:remainder} gives necessary
conditions for all three remaining minus curves. The two minus curves at \(991,1543\) illustrate
the difference between the two routes. Their nonintegral dyadic
discs remain open to the finite descent here and are excluded by
the spectral result.

The exponent \(93=3\cdot31\) and the equation of exponent \(31\)
with unrestricted base are separate questions. \cite{F1}, Theorem C(i),
gives the forward implication for the primes \(13\le p\le2000\),
\(p\equiv3\bmod4\), from a new primitive solution at \(3p\)
to an affine point with \(v_2(X)<0\) and \(3+4X\) square. Thus
the six new pairs also extend the arithmetic list in that range.
As another application, \cite{F1}, Theorem A, at \(31\) gives
\((\mathcal H_{31})\) by taking \((x,y,z)=(L,-V,w)\). This is an
alternative to Hotta for the examples of genera \(61,121,245\).
No step computes the outstanding Selmer dimensions of the six
comparison elliptic curves of the separate exponent-\(31\) problem.

\begin{corollary}[Transfer along multiples]\label{cor:transfer}
Let \(\mathscr S\) consist of \(3,5,7\) and the primes flagged
\texttt{both\_finite} in \texttt{coverage.csv}. Equivalently the
latter primes are the five disjoint sets of \cite[Theorem~A]{F1},
the seven primes of the subsequent note and the six of
Theorem~\ref{thm:sixjointthree}. Using these finite descents,
\[
 |\mathscr S|=141,\qquad
 (\exists p\in\mathscr S:\ p\mid n)
 \ \Longrightarrow\ (\mathcal H_n).
\]
For odd \(n\) in this range the common lift of Theorem~\ref{main:lift}
has exactly eight rational points without either recent height input.
\end{corollary}
\begin{proof}
Section~\ref{sec:old} treats the first three primes. For each
other listed prime \(p\) the two curves are exhausted by their
infinite points, apart from the two points at \(X=-2\) when
\(p=23\). All listed primes here satisfy \(p\equiv3\bmod4\) and
\(13\le p\le2000\). The necessary condition of
\cite[Theorem~C(i)]{F1} excludes a new primitive solution because
\(3+4(-2)=-5\) is not a square. For \(p\mid n\) apply the
classification at exponent \(3p\) to \((L,-V,w^{n/p})\).
Coprimality of \(V,w\) ensures primitivity. Hence \(w^n=1\),
\(V=2\) and \(L=\pm3\), which gives \eqref{eq:cv-h} even when
\(n\) is even. The cardinality is \(3+125+7+6\).
\end{proof}

\section{Code and reproducibility}
The \href{https://github.com/openai/math/blob/main/lean/docs/385.md}{scope note for OpenAI's Lean project 385} distinguishes its proof of Beal's conjecture from the spectral paper. In particular this formalization gives no verification of our specialization of the height comparison or of the scalar estimate.

The earlier exponent-\(93\) record \cite{PM93} has DOI
\href{https://doi.org/10.5281/zenodo.25225258}{10.5281/zenodo.25225258}.
The expanded computations belong to the computational companion
\cite{CodeV5}, \href{https://doi.org/10.5281/zenodo.25401193}{doi:10.5281/zenodo.25401193}, called the archive below.

The archive contains the complete source, the previous \cite{F1} and
seven-prime package, the new CPU and GPU programs and their
output logs, exact rational interval checks, and \(927\) local
certificates. The two primary runs on an NVIDIA GeForce RTX 3050
6 GB Laptop GPU with CuPy 14.2.0 tested \(52\,270\,747\,148\)
signed index--fraction combinations. The independently generated
CPU masks have identical SHA-256 digests and give
the same surviving set. The large boxes, twists and direct integer
tests are additional runs. See the archive README for commands
and for the distinction between checking stored output and
repeating a computation.

The file \texttt{even\_minus.py} uses only the Python standard
library. It verifies the five trace residues, the combined unit ranks,
the equations modulo eight, the unit conditions and the three
binary ranks of Theorem~\ref{thm:evenminus}. It also verifies
the dyadic residues, sign tests and interpolation matrices in
Proposition~\ref{prop:poleminus}, and the trace vectors and binary
elimination in Theorem~\ref{thm:last37}, and the three odd-prime
norm tests of Proposition~\ref{prop:remainder}. It checks the
tangent and kernel computations of Corollary~\ref{cor:kernel29}.
The earlier
\texttt{coverage.csv} concerns the odd-degree descent only.

\subsection{A common finite box without a height input}
To make the scope of the computation explicit, consider all odd \(n\) with \(43\le n\le57\), both signs \(\varepsilon\), and \(d=(n-1)/2\). For every coprime pair \(1\le b\le32768,\ |a|\le65536\) with \(a/b\notin\{-2,-1,0,1,2\}\), neither of the integers
\[
          R_\varepsilon(a,b),\qquad
          [3(a-2b)]^{d\bmod2} R_\varepsilon(a,b)
\]
is a square times a signed squarefree integer supported on \(6n\). This statement includes the indices \(45,49\) and uses no height comparison.

Here are details for reproducing the finite check. For each odd prime \(q\equiv1\pmod4\) used in a screen, require every prime dividing \(6n\) to be a nonzero square modulo \(q\). All allowed multipliers, including the sign, are then squares. Evaluate the recurrence in the proof of Theorem~\ref{thm:sieved} and the ensuing sieve in homogeneous coordinates as above, retaining zeros. When the degree is odd, account for the square class of \(b\) if \(q\nmid b\), and omit this screen for \(q\mid b\). For each survivor evaluate the integer by the recurrence with arbitrary precision. Keep zero, and otherwise divide the absolute value by all powers of every prime dividing \(6n\). The remaining positive integer is a square exactly in the required case. The symmetry
\(R_-(a,b)=(-1)^d R_+(-a,b)\)
allows one sign for the first test and also for the second in even degree. In odd degree the two tests with the linear factor are separate.

The programs in \texttt{cpu/logs} use this procedure with 64-bit mask words and GMP for the final integer tests. The recorded runs of \texttt{uniform.cpp} cover \(43,47,53,55\), those of \texttt{extra\_twists.cpp} cover \(45,49,51\), and \texttt{twist\_audit.cpp} includes \(57\) through \(H=85000\) with the same support. Each of the indicated tests returned zero hits. A positive control at \(n=23\) with \(H=2048\) and support at \(23\) returned \((a,b)=(1,2)\) for the positive curve sign. The binomial expansion check in \texttt{check\_masks.cpp} separately tested \(2\,455\,413\) mask entries. This finite statement alone imposes no bound on points outside the box.

\section{Provenance statement}
The manuscript and its revision used ChatGPT and OpenAI Codex
for mathematical exploration, programming, editing and consistency
checks. The four GPU sieve programs were rerun on a GeForce RTX 3050
Laptop GPU using Python 3.14.4 and CuPy 14.2.0, with widened
atomic counters. The canonical masks and survivor results agreed
with the archived computations. A separate CPU implementation
cross-checked the large twist boxes. The new local determinant and
simple-divisor arguments need no computational input. The finite certificates concern the indicated calculations.
Anthropic Claude added the citation of the archived code and the explanatory comments in its programs. No formal verification of the complete argument or independent
human review of this revision is asserted.

\end{document}